\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{8b1eaa9701d293459bdf6a2ccc304c804faccde5596cc8e566a1fb97d84fd8d5}
\newcommand{\revB}{f71b91988ee864e98d7092dd43b9dd3234d7cfe294cdc802722ace7e410a8211}
\newcommand{\revC}{ef7e649d4e9f09163e7adfef1fc422137b171234d1f0dcfb23862730886a8947}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\D}[1]{D_{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\ind}[1]{\mathbf 1[#1]}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\xor}{\oplus}
\newcommand{\logt}{\log_2}
\newcommand{\nml}{\psi}
\newcommand{\fsum}{\sum\nolimits^{\mathrm f}}
\newcommand{\Sym}[1]{\mathfrak S(#1)}
\newcommand{\Mat}[2]{M_{#1}(#2)}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\adj}{^{*}}
\newcommand{\Ort}[2]{\mathrm O_{#1}(#2)}
\newcommand{\Un}[1]{\mathrm U_{#1}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\newcommand{\rkM}[1]{r_M(#1)}
\newcommand{\nb}[1]{N(#1)}
\newcommand{\mnr}[3]{\Delta_{#2,#3}(#1)}
\newcommand{\mc}[1]{m(#1)}
\newcommand{\Emb}[1]{\operatorname{Hom}(#1,\C)}
\newcommand{\Fpl}[1]{V^{\mathrm f}_{#1}}
\newcommand{\Ok}[1]{\mathcal O_{#1}}
\newcommand{\Mv}[2]{M_{#1}(#2)}
\newcommand{\hfin}[1]{H_{\mathrm f}(#1)}
\newcommand{\lgr}[1]{\mathcal L(#1)}
\newcommand{\hgt}[1]{h(#1)}
\newcommand{\dfc}[1]{\Theta(#1)}
\newcommand{\fro}[1]{\lvert #1\rvert_{F}}
\newcommand{\hs}[1]{\lVert #1\rVert_2}
\newcommand{\lat}[1]{\Lambda_{#1}}
\newcommand{\idx}[1]{\iota(#1)}

\newcommand{\Wd}[2]{W_{#1,#2}}
\newcommand{\Om}[1]{\Omega_{#1}}
\newcommand{\ent}[1]{H(#1)}
\newcommand{\cent}[2]{H(#1\mid #2)}
\newcommand{\vi}[2]{d(#1,#2)}
\newcommand{\emin}[1]{e(#1)}
\newcommand{\hsig}[1]{h_{#1}}
\newcommand{\Zs}[1]{Z^{#1}}
\newcommand{\Tab}[2]{\mathfrak S(D_{#1})^{D_{#2}}}
\newcommand{\mm}[2]{M_{#1,#2}}
\newcommand{\loss}[2]{L(#1,#2)}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\kc}[2]{#1#2}
\newcommand{\klaw}[1]{\lambda_{#1}}
\newcommand{\kd}[2]{\delta(#1,#2)}
\newcommand{\Tp}[1]{T_{#1}}
\newcommand{\Pd}[1]{P_{#1}}

\title{Rigidity of coordinate systems with few bases or small information defect}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Rigidity of coordinate systems}

\hypersetup{
  pdftitle={Rigidity of coordinate systems with few bases or small information defect},
  pdfauthor={Yifeng Li},
  pdfsubject={We prove that a matroid covered by two disjoint bases of size n, with N bases in total, admits a pairing of the two bases for which every union of k pairs has rank at most k + 312(log2 N - n). Consequently a square matrix with nearly full rank and 2\string^(n + o(n)) nonzero minors is within rank o(n) of a monomial matrix, and conversely. Over a fixed number field, near-minimal graph height and nearly full rank characterise approximation in graph height and in rank by monomial matrices whose nonzero entries are roots of unity. We also obtain a quantitative approximation by signed permutation matrices for rational orthogonal matrices of small lattice index. An entropy analogue of the pairing theorem produces, for two coupled uniform words of small information defect, one alignment of their positions and a law on tables of letter permutations with controlled logarithmic loss. These results yield characterisations of soficity by rank models with few nonzero minors or near-minimal graph height, by rational orthogonal models of small lattice index and by doubly stochastic kernel models of small information defect. The results are formalised in Lean 4.},
  pdfkeywords={matroid bases, nonzero minors, monomial matrices, heights, number fields, orthogonal matrices, variation of information, couplings, sofic groups, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We prove that a matroid covered by two disjoint bases of size $n$, with $N$ bases in total, admits
a pairing of the two bases for which every union of $k$ pairs has rank at most
$k+312(\logt N-n)$. Consequently a square matrix with nearly full rank and $2^{n+o(n)}$ nonzero
minors is within rank $o(n)$ of a monomial matrix, and conversely. Over a fixed number field,
near-minimal graph height and nearly full rank characterise approximation in graph height and in
rank by monomial matrices whose nonzero entries are roots of unity. We also obtain a quantitative
approximation by signed permutation matrices for rational orthogonal matrices of small lattice
index. An entropy analogue of the pairing theorem produces, for two coupled uniform words of
small information defect, one alignment of their positions and a law on tables of letter
permutations with controlled logarithmic loss. These results yield characterisations of soficity
by rank models with few nonzero minors or near-minimal graph height, by rational orthogonal models
of small lattice index and by doubly stochastic kernel models of small information defect. The
results are formalised in Lean~4.
\end{abstract}

\keywords{matroid bases, nonzero minors, monomial matrices, heights, number fields, orthogonal
matrices, variation of information, couplings, sofic groups, formal verification}

\section{Introduction}\label{sec:intro}

\subsection{Two coordinate systems and one pairing}\label{sec:intro-question}

Many finite structures come with two coordinate systems of the same size $n$: a matroid whose
ground set is the union of two disjoint bases $b_1,\dots,b_n$ and $c_1,\dots,c_n$, an invertible
$n\times n$ matrix, whose rows and the coordinate vectors form two bases of the same space, and two
random words of length $n$, whose letters are two families of observations of one random
experiment. Each structure has a measure of complexity with a lower bound: the number $N$ of bases
of the matroid is at least $2^n$, the number $\mc A$ of nonzero minors of an invertible matrix $A$
is at least $2^n$ and, over a number field, its height defect $\dfc A$ is at least $0$, and the
mean minimal variation of information $\emin P$ between sets of letters of the two words is at
least $0$. Equality characterises, respectively, the existence of a permutation $\sigma$ of $\D n$ with
$\rkM{b(I)\cup c(\sigma(J))}=\card{I\cup J}$ for all $I,J\subseteq\D n$, a monomial matrix, a
monomial matrix whose nonzero entries are roots of unity, and, over an alphabet of at least two
letters, a permutation of the positions followed by fixed permutations of the letters.
% Lean: thm_pairing, thm_minors (P0031/Theorems.lean), cor_two_pow_iff (P0031/Matroid.lean), cor_monomial_iff, eq_zero_of_rank_eq_zero, logb_two_pow (P0031/Minors.lean), rank_of_isMonomial (B0034/Basic/Monomial.lean), thm_near_minimal_height (P0031Rigidity/Theorems.lean), cor_theta_eq_zero_iff (P0031Rigidity/Height.lean), theta_nonneg (B0092/Rigidity/Converse.lean), nonneg_meanMinVariationOfInformation, cor_zero_defect (P0031Entropy/Coupling.lean)

This paper studies the case of near equality: when the complexity is close to its lower bound,
one global pairing of the two coordinate systems explains the structure up to an error controlled
by the excess of the complexity over the bound.

For matroids, the multiple exchange property, as recalled by Oki and Schwarcz
\cite[Theorem~1.1, p.~2]{OkiSchwarcz2026}, who credit it to Brylawski, Greene and Woodall, states
that for two bases $A$ and $B$ and every $X\subseteq A\setminus B$ there is
$Y\subseteq B\setminus A$ such that $(A\setminus X)\cup Y$ and $(B\setminus Y)\cup X$ are both
bases; Oki and Schwarcz prove that if $\card{A\setminus B}\ge2^k-1$ there are $k$ nonempty
exchange pairs $(U_i,V_i)$, $U_i\subseteq A\setminus B$, $V_i\subseteq B\setminus A$, each of
which can be exchanged in both bases, that are pairwise disjoint with
$\card{U_i}=\card{V_i}\le2^{i-1}$, and, possibly with different exchange pairs, such pairs that
form two strictly increasing chains with $\card{U_i}=\card{V_i}\le2^i-1$
\cite[Corollary~3.4, p.~17]{OkiSchwarcz2026}. In \cref{thm:pairing} the two bases cover the
ground set, the exchanges are not given, and a single permutation $\sigma$ of the indices bounds
the rank of the union of every set of pairs $\{b_i,c_{\sigma(i)}\}$ by the number of pairs plus
$312$ times the excess $\logt N-n$.

For matrices, the rows of an invertible matrix $A$ and the coordinate vectors define a rank
function of the same kind, and its bases correspond to the nonzero minors of $A$
(\cref{lem:cuts}). The pairing becomes a permutation of the columns, and after permuting the
columns, the excess of the rank of a set of pairs over the number of pairs is the rank of the
corresponding cut, the submatrix on a set of rows and the complementary set of columns. Nguyen
and Oum study the cut-rank of a graph, the rank over $\mathbb F_2$ of the adjacency matrix
restricted to a vertex set and its complement, and prove that its maximum over all vertex sets is
at most four times its mean \cite[Lemma~5.2, p.~9]{NguyenOum2020}, crediting Alex Scott with the
idea of the proof. Over a number field we replace the number of nonzero minors by the logarithmic
height of the vector of all minors (\cref{def:height}); this is the second of the two heights that
Fukshansky defines on $K^N$, with the $\ell_2$ norm at the archimedean places and the maximum norm
at the finite places \cite[(7)--(8), p.~3]{Fukshansky2006}, which he uses to define the height of
a subspace as that of the vector of maximal minors of a basis matrix
\cite[p.~4]{Fukshansky2006}.

For random words, let $X$ and $Y$ be uniform random words of length $n$ over an alphabet with $q$
letters, jointly distributed in an arbitrary way. A set $I$ of positions of $X$ is reproduced by a
set $J$ of positions of $Y$ when the variation of information
$\vi{X_I}{Y_J}=\cent{X_I}{Y_J}+\cent{Y_J}{X_I}$ is small; the term is that of Meil\u{a}, who
defines this quantity for two clusterings of one set \cite[equations (19)--(22), pp.~13--14 of
the author's preprint]{Meila2006VI}. The mean minimal variation of information $\emin P$ of the
joint law $P$, which we call its information defect, lets every set $I$ choose its own best
counterpart $J$ and averages the resulting error over all $2^n$ sets $I$ (\cref{def:coupling}).
\Cref{thm:couplings} shows that a single coordinate permutation $\pi$ serves for all $I$ at once,
with error $312\,\emin P$, and that the letters of $Y$ are predicted from those of $X$ along one
permutation by one law on tables of letter permutations.

The second half of the paper applies these results to the approximation of groups. A group is
sofic if its finite subsets are approximated, up to a small proportion of points, by permutations
of finite sets (\cref{def:sofic}). By \cref{thm:minors,thm:height}, a matrix of nearly full rank
with nearly as few nonzero minors as a monomial matrix, or nearly as small a height, is close in
rank to a monomial matrix. Through these rank estimates we obtain characterisations of soficity by
rank models with few minors or near-minimal height (\cref{thm:rankmodels}); through the signed
rounding of \cref{thm:signed}, by rational orthogonal models whose lattice index is small
(\cref{thm:orthmodels}); and through the entropy argument of \cref{thm:couplings}, by doubly
stochastic kernels on bit strings whose information defect $\emin K$ is small
(\cref{thm:kernels}).

The objects in the statements below are defined where they are first used: the rank $\rkM X$ and
the number $\nb M$ of bases of a matroid in \cref{def:matroid-rank}, minors, the minor count
$\mc A$, monomial, torsion monomial and signed permutation matrices in
\cref{def:minor,def:monomial}, the graph height $\hgt A$ and the height defect $\dfc A$ in
\cref{def:height}, the norm $\hs X$ and the lattice index $\idx A$ in
\cref{def:norms,def:lattice}, sofic and hyperlinear groups in \cref{def:sofic,def:hyperlinear},
entropy, uniform couplings and $\emin P$ in \cref{def:entropy,def:coupling}, the quantities
$\hsig\sigma$ and $\Zs\sigma$ in \cref{def:alignment}, tables, match masses and the loss in
\cref{def:tables}, kernels and the kernel distance $\kd KL$ in \cref{def:kernels}, and the three
kinds of models of a group in \cref{def:rank-model,def:orth-model,def:kernel-model}. Throughout,
$a=(\log2)/2$, logarithms are natural except $\logt$ (\cref{sec:conventions}), and for functions
$f,g\colon\N\to\R$ we write $f=o(g)$ if for every real $c>0$ there is $i_0$ with
$\abs{f(i)}\le c\abs{g(i)}$ for all $i\ge i_0$.

\subsection{Matroids and matrices}\label{sec:intro-matrices}

\begin{theorem}\label{thm:pairing}
Let $\alpha$ be a set, $n\in\N$, $M$ a matroid on $\alpha$ and $b,c\colon\D n\to\alpha$ injective
maps with $b_i\ne c_j$ for all $i,j\in\D n$, such that the ground set of $M$ is
$b(\D n)\cup c(\D n)$ and $b(\D n)$ and $c(\D n)$ are bases of $M$. Then $2^n\le\nb M$, and there
is $\sigma\in\Sym{\D n}$ with
\[
\rkM{b(I)\cup c(\sigma(I))}\le\card I+312\,(\logt\nb M-n)\qquad(I\subseteq\D n).
\]
\end{theorem}
% Lean: Statements.TwoBasesPairing (B0034/Statements/Main.lean), two_bases_pairing (B0034/Main.lean), R0076 (B0034/Verify.lean), thm_pairing (P0031/Theorems.lean)

For a matrix the number of bases is replaced by the number of nonzero minors, counted as pairs of
row and column sets, the empty minor included (\cref{def:minor}), and the pairing by a monomial
matrix.

\begin{theorem}\label{thm:minors}
Let $k$ be a field, $n\in\N$ and $A\in\Mat nk$, and put $r=\rk A$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $2^r\le\mc A$.
\item There is a monomial matrix $P\in\Mat nk$ with
  $\rk(A-P)\le1560\,(\logt\mc A-r)+2\,(n-r)$.
\item For every monomial matrix $P\in\Mat nk$ and every $b\in\N$ with $\rk(A-P)\le b$, we have
  $n\le r+b$, $\mc A\le2^n\sum_{j=0}^{\min(2b,n)}\binom nj$ and
  $\mc A\le\sum_{j=0}^{\min(b,\lfloor n/2\rfloor)}\binom n{2j}\binom{2j}j2^{n-2j}$.
\end{enumerate}
\end{theorem}
% Lean: Statements.FewMinorsNearMonomial (B0034/Statements/Main.lean), few_minors_near_monomial (B0034/Main.lean), R0077 (B0034/Verify.lean), thm_minors (P0031/Theorems.lean), isUnit_submatrix_perm, logb_minorCount_sub_nonneg, exists_monomial_of_isUnit, rank_le_block_add, exists_square_unit, two_pow_rank_le_minorCount, exists_monomial_rank_sub_le (B0034/Matrix/Main.lean), rank_rows_le_of_subset_union, le_rank_add_of_rank_sub_le, card_symmDiff_map_le, minorCount_le_of_rank_sub_le (B0034/Matrix/Converse.lean), one_le_minorCount, minorCount_pos, minor_submatrix_orderEmb, minor_ne_zero_iff, minorCount_submatrix_le (B0034/Basic/Minor.lean), isMonomial_of_perm, exists_perm_of_isMonomial, eq_diagonal_submatrix_of_perm, isUnit_of_isMonomial, rank_of_isMonomial, isMonomial_diagonal_submatrix, orderIsoOfFin_symm_orderEmbOfFin, exists_isMonomial_extend (B0034/Basic/Monomial.lean), rank_sub_le, exists_minor_ne_zero (B0034/Basic/Rank.lean), vecTwoBases_numBases, exists_perm_cutRank_le (B0034/Matrix/VectorRank.lean), exists_diagonal_rank_sub_le (B0034/Matrix/Schur.lean), minorCount_le_sum_choose_pairs (P0031/Bounds.lean), card_pairs_le (P0031/Matroid.lean)

\begin{theorem}\label{thm:height}
Let $K$ be a number field, $n\in\N$ and $A\in\Mat nK$, and put $r=\rk A$. Then
\[
\frac12\log\mc A\le\hgt A,\qquad a\,r\le\frac12\log\mc A,
\]
and there is a monomial matrix $P\in\Mat nK$ with
$\rk(A-P)\le1560\,(2\hgt A/\log2-r)+2\,(n-r)$.
\end{theorem}
% Lean: Statements.HeightNearMonomial (B0034/Statements/Main.lean), height_near_monomial (B0034/Main.lean), R0078 (B0034/Verify.lean), thm_height (P0031/Theorems.lean), log_minorCount_div_two_le_graphHeight (B0034/Height/LowerBound.lean), minor_map, minor_empty, one_le_minorCount, minor_eq_det, minor_eq_zero_of_card_ne (B0034/Basic/Minor.lean), det_mul_eq_sum_fun, det_submatrix_eq_zero_of_not_injective, sum_fiber_image, det_mul_eq_sum, det_one_add_eq_sum, det_submatrix_coe_eq, det_one_add_conjTranspose_mul_self, re_det_one_add_conjTranspose_mul_self (B0034/Height/CauchyBinet.lean), prod_norm_embeddings, sum_log_embeddings, finsum_log_finitePlace, sum_log_embeddings_add_finsum_log (B0034/Height/Basic.lean)

For a point $\xi$ of the torus $(\overline\Q^\times)^N$, Sombra proves that the projective height
of $(1:\xi_1:\dots:\xi_N)$, with the $\ell_2$ norm at the archimedean places and the maximum norm
at the finite places, is at least $\frac12\log(N+1)$, with equality exactly when every $\xi_i$ is a
root of unity \cite[Lemme~2.1, p.~7 of the author's version]{Sombra2005}.

The two-sided form of \cref{thm:pairing} and its converse are \cref{cor:matroid-distance}, the
asymptotic forms of \cref{thm:pairing,thm:minors} are \cref{cor:minimum-count}, and
\cref{prop:shear} gives, for $2t\le n$, a matrix with $5^t2^{n-2t}$ nonzero minors at monomial
rank distance exactly $t$.

\subsection{Arithmetic rigidity}\label{sec:intro-rigidity}

By \cref{thm:height}, $\hgt A\ge a\rk A$ for every square matrix over a number field, so the height
defect $\dfc A=(n-\rk A)+(\hgt A-a\rk A)$ is a sum of two nonnegative terms. The term $n-\rk A$ is
there because a bound on the height alone does not control the rank: if an element $x$ of a
number field satisfies $x^2=2$, the matrix $\left(\begin{smallmatrix}1&x\\0&0\end{smallmatrix}\right)$ has rank $1$ and graph
height $\log2=2a$.
% Lean: cor_example_rank_height, rank_example_eq_one, graphHeight_example_of_sq_eq_two (P0031Rigidity/Height.lean)

The next theorem says that $\dfc A$ is small relative to $n$ exactly when $A$ is close in height
to a monomial matrix whose nonzero entries are roots of unity. Here the height of the difference is
controlled, not only its rank.

\begin{theorem}\label{thm:rigidity}
Let $K$ be a number field. For every real $\eps>0$ there is a real $\delta>0$ such that for every
$n\in\N$ and every $A\in\Mat nK$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\dfc A\ge0$;
\item if $\dfc A\le\delta n$, there is a torsion monomial matrix $P\in\Mat nK$ with
  $\hgt{A-P}\le\eps n$ and $\rk(A-P)\le2\eps n/\log2$;
\item every torsion monomial matrix $P\in\Mat nK$ with $\hgt{A-P}\le\delta n$ satisfies
  $\dfc A\le\eps n$.
\end{enumerate}
\end{theorem}
% Lean: Statements.NearMinimalHeight (B0092/Statements/Main.lean), near_minimal_height (B0092/Rigidity/Main.lean), R0212 (B0092/Verify.lean), thm_near_minimal_height (P0031Rigidity/Theorems.lean)

The case $\dfc A=0$ and the form of \cref{thm:rigidity} for sequences of matrices are
\cref{cor:torsion-equality}, and the number $\delta$ of \cref{thm:rigidity} depends on the field,
already for matrices of size one (\cref{prop:no-uniform-modulus}).

Over $\Q$ the lattice index plays the part of the height. For $A\in\Ort n\Q$ the preimage lattice
$\lat A=\{x\in\Z^n:Ax\in\Z^n\}$ has finite index $\idx A\ge1$ (\cref{lem:lattice-classes}), and
small lattice index forces $A$ to be close to a signed permutation matrix in the normalised
Hilbert--Schmidt norm.

\begin{theorem}\label{thm:signed}
Let $n\in\N$ with $n>0$ and $A\in\Ort n\Q$. There is a signed permutation matrix $P\in\Mat n\Z$
with
\[
\hs{A_\R-P_\R}^2\le128\pi^2\Bigl(\frac{\log\idx A}{2n}\Bigr)^{1/4}.
\]
\end{theorem}
% Lean: Statements.OrthogonalNearSignedPerm, Statements.latticePreimage, Statements.hsNorm (B0092/Statements/Main.lean), orthogonal_near_signed_perm (B0092/Orth/Main.lean), R0214 (B0092/Verify.lean), thm_orthogonal_near_signed_perm (P0031Rigidity/Theorems.lean)

For every $n\in\N$ and every $P\in\Mat n\Z$ the image of $P$ in $\Mat n\Q$ has lattice index $1$,
and for $n>0$ a matrix $A\in\Ort n\Q$ has $\idx A=1$ if and only if it is the image of a signed
permutation matrix in $\Mat n\Z$. If $d_k\in\N$ with $d_k>0$ and $A_k\in\Ort{d_k}\Q$ for
$k\in\N$, and for every $\eps>0$ we have $\log\idx{A_k}\le\eps d_k$ for all large $k$, then
for every $\eps>0$ and all large $k$ some signed permutation matrix $P\in\Mat{d_k}\Z$ satisfies $\hs{(A_k)_\R-P_\R}\le\eps$.
% Lean: latticePreimage_index_map_intCast, cor_index_eq_one_iff, cor_index_sequence (P0031Rigidity/Orthogonal.lean), thm_orthogonal_near_signed_perm (P0031Rigidity/Theorems.lean), mem_latticePreimage (B0092/Orth/Lattice.lean), hsNorm_sq (B0092/Orth/Main.lean)

\subsection{Matrix models of sofic groups}\label{sec:intro-groups}

The rank models, orthogonal models and kernel models of a group $G$ are defined in
\cref{def:rank-model,def:orth-model,def:kernel-model}. In each, a map defined on all of $G$ is
almost multiplicative on a finite set $F$ with error $\eps$, and each $g\in F\setminus\{1\}$ is
separated from the identity by $s_g$; a function $c\colon G\to\R$ with $c_g>0$ for $g\ne1$ is
called a \emph{separation function}. In the theorems below the separation function, when it is
chosen, is chosen before the finite set $F$ and $\eps$, and an existentially chosen field is chosen
after them.

Arzhantseva and Păunescu call a countable group linear sofic if it embeds into a metric
ultraproduct of the groups $\mathrm{GL}_{n_k}(\C)$ with the normalised rank distance
\cite[Definition~4.1, p.~7]{ArzhantsevaPaunescu2017}, and they ask whether every linear sofic
group is sofic \cite[Question~8.5, p.~20]{ArzhantsevaPaunescu2017}. Li proves, for a finitely
generated sofic group $V$ constructed there, that $\mathrm{EL}_4(\Z[V])$ is finitely generated, has
property (T), is linear sofic over every field of characteristic zero and is not sofic, and that
for every prime $\ell$ the group $\mathrm{EL}_4(\mathbb F_\ell[V])$ is finitely generated, has
property (T), is linear sofic over every field of characteristic $\ell$ and is not sofic
\cite[Theorem~1.1, p.~3]{Li2026P0027}; he states that his Theorem~1.1(a) answers Question~8.5 of Arzhantseva
and Păunescu in the negative in the local formulation of their Proposition~4.4
\cite[p.~2]{Li2026P0027}. The present problem is to identify additional restrictions on the
approximating matrices which recover soficity. Li proves that if a group generated by a finite set
$S$ is not sofic, then for every function $c$ positive off the identity there are a finite test
$F$ and $\eta>0$ such that every model in invertible matrices over a field that passes the test
with tolerance $\eta$ and separation $c$ has a generator $s\in S$ whose matrix has at least $2^{(1+\eta)n}$ nonzero
minors \cite[Theorem~1.2(a), p.~3]{Li2026P0027}; his Theorems~1.1(a), 1.1(b) and~1.2 are the results
\texttt{R0131}, \texttt{R0132} and \texttt{R0340} of \cite{clarelab2026math}
\cite[p.~5]{Li2026P0027}. He also gives a criterion for soficity by models in invertible matrices
whose matrices at the elements of $S$ have at most $2^{(1+\eps)n}$ nonzero minors, in which a
sofic group has such models over every field with separation $1/2$ and with exactly $2^n$ nonzero
minors at every group element \cite[Corollary~1.4(b),(d), p.~4]{Li2026P0027}. In the rank models
of \cref{thm:rankmodels} the matrices are arbitrary square matrices with $A_1=I$
(\cref{def:rank-model}).

\begin{theorem}\label{thm:rankmodels}
Let $G$ be a group. Each of the following conditions is equivalent to $G$ being sofic.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every field $k$, every finite $F\subseteq G$ and every real $\eps>0$ there is an
  $(F,\eps,1/4)$-rank model $(n,A)$ of $G$ over $k$ with $\logt\mc{A_g}\le(1+\eps)n$ for every
  $g\in F$.
\item There is a separation function $c$ such that for every finite $F\subseteq G$ and every real
  $\eps>0$ there are a field $k$ and an $(F,\eps,c)$-rank model $(n,A)$ of $G$ over $k$ with
  $\logt\mc{A_g}\le(1+\eps)n$ for every $g\in F$.
\item For every number field $K$, every finite $F\subseteq G$ and every real $\eps>0$ there is an
  $(F,\eps,1/4)$-rank model $(n,A)$ of $G$ over $K$ with $\hgt{A_g}=\frac n2\log2$ for every
  $g\in G$.
\item There is a separation function $c$ such that for every finite $F\subseteq G$ and every real
  $\eps>0$ there are a number field $K$ and an $(F,\eps,c)$-rank model $(n,A)$ of $G$ over $K$ with
  $\hgt{A_g}\le(a+\eps)n$ for every $g\in F$.
\end{enumerate}
\end{theorem}
% Lean: Statements.SoficRankModels, Statements.IsSofic (B0092/Statements/Main.lean), sofic_rank_models (B0092/Main.lean), R0213 (B0092/Verify.lean), thm_sofic_rank_models (P0031Rigidity/Theorems.lean), sofic_iff_few_minors, exists_perm_matrix_models, isSofic_of_rank_models, isMonomial_one, monomialMatrix_eq_one_iff, rank_monomialMatrix_sub_le, card_moved_le_three_mul_rank, minorCount_le_of_isMonomial, logb_minorCount_le_of_isMonomial (B0092/Sofic/Minors.lean), sofic_iff_low_height, minor_map_ringHom, conjTranspose_monomialMatrix_one, graphHeight_monomialMatrix_one, numberField_ulift_rat (B0092/Sofic/Heights.lean)

Arzhantseva and Păunescu prove that sofic groups are linear sofic
\cite[Proposition~4.5, p.~8]{ArzhantsevaPaunescu2017}, and that a countable group $G$ is linear
sofic if and only if there is $\delta\colon G\to[0,1]$ with $\delta(g)=0$ exactly for
$g=1$ such that for every finite $E\subseteq G$ and every $\eps>0$ there are $n$ and
$\phi\colon E\to\mathrm{GL}_n(\C)$ with $\rho(\phi(g)\phi(h)-\phi(gh))<\eps$ whenever
$g,h,gh\in E$ and $\rho(I-\phi(g))>\delta(g)-\eps$ for every $g\in E$, where $\rho$ is the
normalised rank \cite[Proposition~4.4, p.~7]{ArzhantsevaPaunescu2017}.

Each single field and each single number field already suffices in conditions (a) and (c): for a
field $k$, $G$ is sofic if and only if the condition of (a) holds for $k$, and for a number field
$K$, $G$ is sofic if and only if the condition of (c) holds for $K$, and if and only if it holds
for $K$ with $\hgt{A_g}\le(a+\eps)n$ for every $g\in F$ in place of $\hgt{A_g}=\frac n2\log2$ for
every $g\in G$.
% Lean: cor_sofic_iff_minor_models_field, cor_sofic_iff_height_models_numberField, cor_sofic_iff_height_bound_models_numberField (P0031Rigidity/Fields.lean), thm_sofic_rank_models (P0031Rigidity/Theorems.lean)

\begin{theorem}\label{thm:orthmodels}
Let $G$ be a group.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G$ is sofic if and only if for every finite $F\subseteq G$ and every real $\eps>0$ there is
  an $(F,\eps,1)$-orthogonal model $(n,A)$ of $G$ with $A_1=I$ and $\idx{A_g}=1$ for every
  $g\in G$.
\item $G$ is sofic if and only if there is a separation function $c$ such that for every finite
  $F\subseteq G$ and every real $\eps>0$ there is an $(F,\eps,c)$-orthogonal model $(n,A)$ of $G$
  with $\log\idx{A_g}\le\eps n$ for every $g\in F$.
\item If $G$ is hyperlinear, then for every finite $F\subseteq G$ and every real $\eps>0$ there is
  an $(F,\eps,\sqrt2-\eps)$-orthogonal model $(n,A)$ of $G$ with $A_1=I$.
\end{enumerate}
\end{theorem}
% Lean: Statements.SoficRationalOrthogonal, Statements.IsHyperlinear, Statements.latticePreimage, Statements.hsNorm (B0092/Statements/Main.lean), sofic_rational_orthogonal (B0092/Main.lean), R0215 (B0092/Verify.lean), thm_sofic_rational_orthogonal (P0031Rigidity/Theorems.lean), sofic_iff_rational_orthogonal, latticePreimage_monomialMatrix_index, exists_perm_orthogonal_models (B0092/Sofic/Rational.lean), hsNorm_eq_norm_mul, hsNorm_nonneg, hsNorm_add_le, hsNorm_sub_comm, hsNorm_sub_le_sub_add, hsNorm_mul_left, hsNorm_mul_right, hsNorm_mul_sub_mul_le, map_sub_ratCast, map_mul_ratCast, map_one_ratCast, transpose_monomialMatrix, transpose_mul_monomialMatrix, isMonomial_map_intCast, isSofic_of_orthogonal_models, hsNorm_map_sq (B0092/Sofic/Orthogonal.lean), sum_sq_mulVec_of_orthogonal, transpose_mul_self_map_of_mem (B0092/Orth/Lattice.lean), hsNorm_sq (B0092/Orth/Main.lean), householderMatrix, householderMatrix_apply, householderMatrix_map, householderMatrix_transpose, householderMatrix_mul_self, householderMatrix_mem_orthogonalGroup, householderMatrix_mulVec, single_dotProduct', exists_householder_prod_aux, exists_householder_prod, prod_householderMatrix_mem, hsNorm_zero, exists_rat_near_householder, exists_rat_near_prod, exists_rat_orthogonal_near, realification, map_re_mul, map_im_mul, realification_mul, realification_one, realification_sub, realification_conjTranspose, hsNorm_realification, realification_mem_orthogonal, orthogonal_models_of_isHyperlinear (B0092/Sofic/Hyperlinear.lean)

In (b) the condition $A_1=I$ is not required, and in (c) no condition on the index is imposed.

\subsection{Uniform couplings and kernel models}\label{sec:intro-couplings}

Let $P$ be a uniform coupling of two words of length $n$ over $\D q$ (\cref{def:coupling}); the
loss $\loss\pi Q$ is that of \cref{def:tables}, and on bit strings $\Zs\sigma$ is the
coordinatewise sum along $\sigma$ (\cref{def:alignment}).

\begin{theorem}\label{thm:couplings}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $n\in\N$ and let $P$ be a uniform coupling of two bit strings of length $n$. Every
  $\sigma\in\Sym{\D n}$ satisfies
  \[
  \hsig\sigma\le\ent{\Zs\sigma}\le8\,\hsig\sigma,\qquad\emin P\le2\,\ent{\Zs\sigma},
  \]
  and there is $\pi\in\Sym{\D n}$ with $\vi{X_I}{Y_{\pi(I)}}\le312\,\emin P$ for every
  $I\subseteq\D n$ and $\ent{\Zs\pi}\le1872\,\emin P$.
\item Let $n,q\in\N$ with $q\ge2$ and let $P$ be a uniform coupling of two words of length $n$ over
  $\D q$. Every pair $(\pi,Q)$ that is admissible for $P$ satisfies $\emin P/2\le\loss\pi Q$, and
  some pair $(\pi,Q)$ that is admissible for $P$ satisfies $\vi{X_I}{Y_{\pi(I)}}\le312\,\emin P$
  for every $I\subseteq\D n$ and $\loss\pi Q\le1872\,\emin P$.
\item Let $n,q\in\N$ with $q\ge1$, let $P$ be a uniform coupling of two words of length $n$ over
  $\D q$ and let $\sigma\in\Sym{\D n}$. Some probability $Q$ on $\Tab qn$ with $(\sigma,Q)$
  admissible for $P$ satisfies
  \[
  \loss\sigma Q\le8\cdot\frac1{2^n}\sum_{S\subseteq\D n}\cent{Y_{\sigma,S}}{X_S},
  \]
  where $Y_{\sigma,S}=(Y_{\sigma(i)})_{i\in S}$ takes values in $\D q^S$. If $q\ge2$, every
  probability $Q$ on $\Tab qn$ such that $(\sigma,Q)$ is admissible for $P$ satisfies
  $\cent{Y_{\sigma,S}}{X_S}\le\loss\sigma Q$ for every $S\subseteq\D n$.
\end{enumerate}
All entropies are taken under $P$.
\end{theorem}
% Lean: Statements.UniformCouplingsNearPermutations, Statements.IsUniformCoupling, Statements.variationOfInformation, Statements.meanMinVariationOfInformation (B0139/Statements/Main.lean), uniformCouplingBitStrings, uniformCouplingAlphabets (B0139/Coupling/Main.lean), R0337 (B0139/Verify.lean), thm_coupling (P0031Entropy/Theorems.lean), alignmentLoss, cor_alignment_bounds, cor_alignment_joint (P0031Entropy/Coupling.lean), condEntropyExcess_le_neg_log_matchMass, sum_condEntropyExcess_le_of_perm (B0139/Coupling/Main.lean), entropy_xor_le_eight, cor_alignment_bound_eight (P0031Entropy/Blocks.lean)

For $n=2$, let $P(x,y)=1/4$ if $y=(x_0+x_1,x_1)$ and $P(x,y)=0$ otherwise. Then $P$ is a uniform
coupling of two bit strings with $\emin P=1/4$, $\hsig1=1/4$ and $\ent{\Zs1}=1$.
% Lean: shearMap, shearCoupling, shear_example (P0031Entropy/Shear.lean)

Small information defect need not imply small Hamming distance from any unweighted coordinate
permutation: for $n>0$ the kernel $x\mapsto x+\mathbf1$, which changes every bit, has information
defect $0$ and kernel distance $0$ from the identity kernel, while its output differs from the word
$\Tp\sigma x$ with letters $(\Tp\sigma x)_j=x_{\sigma^{-1}(j)}$ in $(n+\card{\{j:\sigma(j)=j\}})/2$ positions on average over $x$, for every
$\sigma\in\Sym{\D n}$ (see the example after \cref{cor:zero-defect}).
% Lean: cor_flip (P0031Entropy/Kernels.lean)

A doubly stochastic kernel $K$ on $\Om n$ defines the uniform coupling $\klaw K$ of an input and an
output, and its information defect is $\emin K=\emin{\klaw K}$ (\cref{def:kernels}). Kernel models
measure multiplicativity and separation with the kernel distance $\kd KL$, the infimum over all
couplings of two kernels $K$ and $L$ of the entropy of the coordinatewise sum of two outputs drawn
at the same uniform input, divided by $n$.

\begin{theorem}\label{thm:kernels}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A group $G$ is sofic if and only if for every finite $F\subseteq G$ and every real $\eps>0$
  there is an $(F,\eps,1/4)$-kernel model $(n,K)$ of $G$ with $\emin{K_g}=0$ for every $g\in G$.
\item A group $G$ is sofic if and only if there is a separation function $c$ such that for every
  finite $F\subseteq G$ and every real $\eps>0$ there is an $(F,\eps,c)$-kernel model $(n,K)$ of
  $G$ with $\emin{K_g}\le\eps n$ for every $g\in F$.
\item Let $G$ be a group and $S\subseteq G$ a finite set that generates $G$ as a monoid. Then $G$
  is sofic if and only if there is a separation function $c$ such that for every finite
  $F\subseteq G$ and every real $\eps>0$ there is an $(F,\eps,c)$-kernel model $(n,K)$ of $G$ with
  $\emin{K_s}\le\eps n$ for every $s\in S$.
\end{enumerate}
\end{theorem}
% Lean: Statements.SoficIffDoublyStochasticKernelModels, Statements.kernelDistance, Statements.kernelLaw, Statements.meanMinVariationOfInformation (B0139/Statements/Main.lean), Statements.IsSofic (batches/B0139/B0062/Statements/Main.lean), soficIffDoublyStochasticKernels, soficIffDoublyStochasticKernelsGenerators (B0139/Sofic/Main.lean), R0341 (B0139/Verify.lean), thm_kernels (P0031Entropy/Theorems.lean)

For countable groups the finite tests can be replaced by one sequence of models, a finite set that
generates $G$ as a group can be used in (c) after its inverses are added, and neither of the groups
$\mathrm{EL}_4(\Z[V])$ and $\mathrm{EL}_4(\mathbb F_\ell[V])$, $\ell$ prime, of Li recalled above
admits families of kernel models satisfying any of the three approximation conditions of
\cref{thm:kernels} (\cref{sec:kernels-two,sec:kernels-generators}).
% Lean: cor_countable, cor_group_generators, cor_no_kernel_models_int, cor_no_kernel_models_zmod (P0031Entropy/Sofic.lean)

For $n=0$ the ground set in \cref{thm:pairing}, the matrices in
\cref{thm:minors,thm:height,thm:rigidity} and the words in \cref{thm:couplings} are empty, and
these theorems hold trivially.
% Lean: R0076, R0077, R0078 (B0034/Verify.lean), R0212 (B0092/Verify.lean), R0337 (B0139/Verify.lean), minorCount_le_sum_choose_pairs (P0031/Bounds.lean), cor_alignment_bounds, cor_alignment_joint (P0031Entropy/Coupling.lean), entropy_xor_le_eight, cor_alignment_bound_eight (P0031Entropy/Blocks.lean)

\subsection{Earlier work}\label{sec:intro-earlier}

\paragraph{Exchange and linearity testing.} The exchange property recalled above produces, for
each set of elements of one basis, a set of the other basis that can replace it. The proof of
\cref{thm:pairing} chooses a one-sided completion for each subset (\cref{lem:exchanges}). A
linearity test then produces a family of parities. Bellare, Coppersmith, Håstad, Kiwi and Sudan
prove that for $f\colon\mathbb F_2^n\to\mathbb F_2$ the least proportion of points at which $f$
differs from a linear form is at most the probability that $f(u)+f(v)\ne f(u+v)$ for independent
uniform $u$ and $v$ \cite[Theorem~1.2, p.~1783]{BellareEtAl1996}, by an argument with the largest
Fourier coefficient \cite[proof, p.~1787]{BellareEtAl1996}; \cref{lem:linear-map} is this
inequality for functions on the subsets of $\D n$, proved with the largest Walsh coefficient. The
biased counting argument of \cref{prop:matching} shows that all but a controlled number of input
coordinates occur as singleton parities, and an injection on these coordinates extends to a
permutation. \Cref{prop:one-permutation} carries out the same argument for every pairing
distance.

\paragraph{Cuts and diagonal corrections.} Karam proves that for every matrix over a field the largest rank of a
submatrix on disjoint sets of rows and columns is at least one third of the least rank that can be
reached by changing the diagonal entries \cite[Proposition~4.1, pp.~13--14]{Karam2026}, and credits
Lisa Sauermann with the sketch of the proof. The diagonal correction of \cref{lem:diagonal} uses a
maximal block on disjoint row and column sets in the same way, and for an invertible matrix whose
cuts have rank at most $k$ it gives a correction whose diagonal entries are all nonzero, at rank
cost $4k$.

\paragraph{Rational orthogonal matrices.} Zou defines the index $\Sigma_L(Y)=[L:L\cap YL]$ of a
coincidence isometry $Y$ of a lattice $L$ \cite[\S2, p.~3]{Zou2006}; for $L=\Z^n$ and
$Y=Z/q\in\Ort n\Q$, with $q$ a positive integer and $Z$ integral of content one (so that $q$ is
the reduced positive denominator) \cite[(2.3), p.~3]{Zou2006}, he proves $\Sigma(Y)=q^m/\delta_m$,
where $m=\lfloor n/2\rfloor$ and $\delta_m$ is the greatest common divisor of the minors of order
$m$ of $Z$ \cite[Theorem~3.1, p.~5]{Zou2006}, and he computes the index of reflections
\cite[Theorem~3.2, p.~7]{Zou2006}. For $L=\Z^n$ and $Y=A^{-1}$ the lattice $L\cap YL$ is $\lat A$,
so $\idx A$ is Zou's index of $A^{-1}$. Aaronson and Nguyen ask whether an orthogonal matrix that
maps a non-negligible fraction of the sign vectors into $\{-1,1\}^n$ is essentially a signed
permutation matrix \cite[Question~1.3, p.~2]{AaronsonNguyen2016}, and prove that for fixed $C>0$
and $0<\eps<1$, if this fraction is at least $n^{-C}$, then all but $O(n^{1-\eps})$ rows have a
unique entry of absolute value at least $1-O(n^{-1+\eps})$ \cite[Theorem~1.4,
p.~2]{AaronsonNguyen2016}.

\paragraph{Contributions.} The main contributions are a quantitative pairing theorem for two
coordinate systems, its consequences for rank approximation by monomial matrices, arithmetic
stability near the minimum graph height, and an entropy bound for prediction by random tables of
letter permutations. We apply these results to matrix and kernel models of sofic groups.

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} fixes the conventions. \Cref{sec:matroids} proves, for a pairing distance on the
subsets of $\D n$ (\cref{def:pairing-distance}), that one permutation serves all sets up to a
constant factor (\cref{prop:one-permutation}), and carries out the same argument for the rank
function of two bases: completions (\cref{lem:exchanges}), near commutation with symmetric
differences (\cref{lem:symmdiff}), the linearity estimate (\cref{lem:linear-map}) and biased
weights on the cube (\cref{prop:matching}) give \cref{thm:pairing}. \Cref{sec:cuts} applies it to
the rows of an invertible matrix and corrects the diagonal (\cref{lem:cuts,lem:diagonal}), and
\cref{sec:minors} proves \cref{thm:minors,thm:height}. \Cref{sec:residual} bounds the residual of
the polar factors at the complex embeddings by the height defect (\cref{prop:defect}),
\cref{sec:rigidity} proves \cref{thm:rigidity} from this bound (\cref{prop:rigidity}), and
\cref{sec:lattice} runs the same scheme over $\Q$ with the lattice index to prove
\cref{thm:signed}. \Cref{sec:couplings} shows that the entropy of sets of coordinates is a pairing
distance (\cref{lem:entropy-distance}) and constructs the law on tables
(\cref{lem:letter-perm,lem:mixture,lem:tables}), with the Birkhoff--von Neumann theorem in the
form proved in Mathlib by Mehta \cite{MehtaMathlibBirkhoff}, which proves \cref{thm:couplings}. In
\cref{sec:groupmodels,sec:orthmodels,sec:kernels} weighted permutation matrices are compared in
rank and in norm and a fixed proportion of moved points is amplified to a sofic approximation
(\cref{lem:weighted-perms}); with \cref{thm:minors,thm:height} this gives \cref{thm:rankmodels},
with \cref{thm:signed} it gives \cref{thm:orthmodels}, and with \cref{thm:couplings} and the
replacement of a kernel of small information defect by a coordinate permutation
(\cref{lem:kernel-perm}) it gives \cref{thm:kernels}.

\paragraph{Formal verification.} Every statement of the paper is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0034}{\texttt{B0034}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}),
\href{https://github.com/clareLab/math/tree/\revB/batches/B0092}{\texttt{B0092}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revC/batches/B0139}{\texttt{B0139}} (commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}) of the repository
\cite{clarelab2026math}, where \cref{thm:pairing,thm:height} are the results \texttt{R0076} and
\texttt{R0078}, \cref{thm:minors} contains \texttt{R0077},
\cref{thm:rigidity,thm:rankmodels,thm:signed,thm:orthmodels} are \texttt{R0212}, \texttt{R0213},
\texttt{R0214} and \texttt{R0215}, \cref{thm:couplings} contains \texttt{R0337}, and
\cref{thm:kernels} is \texttt{R0341}, and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0031/lean}{\texttt{papers/P0031/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0031/lean-rigidity}{\texttt{papers/P0031/lean-rigidity}}
and \href{https://github.com/yifen9/math/tree/main/papers/P0031/lean-entropy}{\texttt{papers/P0031/lean-entropy}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every statement.

\section{Conventions}\label{sec:defs}

\label{sec:conventions}This section fixes the conventions of the paper; every object is defined where it is
first used.

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\D n=\{0,1,\dots,n-1\}$; all subsets
of $\D n$ are finite, and a subset $I\subseteq\D n$ has cardinality $\card I$. For a set $X$,
$\Sym X$ is the group of permutations of $X$ with product $(\sigma\tau)(x)=\sigma(\tau(x))$ and
identity $1$, and for a map $f$ and a set $I$, $f(I)$ is the image of $I$. For a commutative ring
$R$, $\Mat nR$ is the ring of $n\times n$ matrices over $R$ with rows and columns indexed by $\D n$,
$I$ is its identity matrix, $X\tr$ is the transpose and, for a complex matrix, $X\adj$ the conjugate
transpose. For a ring homomorphism $\phi\colon R\to S$ and $A\in\Mat nR$, $A^\phi$ has the entries
$\phi(A_{ij})$, and $A_\R$ is $A^\phi$ for the inclusion $\phi$ of $\Z$ or $\Q$ in $\R$. The rank
$\rk A$ of a matrix over a field is the dimension of the span of its columns, and
$\Ort n\Q=\{A\in\Mat n\Q:A\tr A=AA\tr=I\}$ and $\Un n=\{X\in\Mat n\C:X\adj X=XX\adj=I\}$.

For real $t\ne0$, $\log t$ is the natural logarithm of $\abs t$, and $\log0=0$; for real $b$ and $t$,
$\log_bt=\log t/\log b$, and $\nml(t)=-t\log t$, so that $\nml(0)=0$. Throughout, $a=(\log2)/2$. A
quotient by $0$ is $0$, $\sqrt t$ is the nonnegative square root for $t\ge0$ and $0$ for $t<0$, and
the infimum of a set of real numbers that is empty or not bounded below is $0$. A sum
$\fsum_{v\in V}x_v$ is the sum of the finitely many nonzero terms if only finitely many terms are
nonzero, and $0$ otherwise. Ranks and cardinalities are natural numbers; in an inequality between
real numbers they are read as real numbers, so that a difference such as $n-r$ is the real
difference. For $q=0<n$ every function on $\Wd0n\times\Wd0n$ is a uniform coupling over $\D0$
(\cref{def:coupling}) and none is a probability, so all uses of a uniform coupling over $\D q$ as a
probability assume $q\ge1$.
% Lean: empty_alphabet_coupling (P0031Entropy/Blocks.lean), Statements.IsUniformCoupling, Statements.IsProbability (B0139/Statements/Main.lean)

In the definitions of models of a group $G$, a finite test consists of a finite set $F\subseteq G$,
a real number $\eps$ and a function $s\colon G\to\R$, a real constant $s$ standing for the constant
function. The approximating maps are defined on all of $G$, and the conditions on products concern
all pairs in $F\times F$, also those whose product does not lie in $F$.

\section{Pairing distances and two bases of a matroid}\label{sec:matroids}

This section proves \cref{thm:pairing}. The argument uses of the matroid only its rank function
on two tagged copies of $\D n$, each of full rank $n$, and the step that turns a nearly additive
choice of completions into one permutation uses only six inequalities between the sets of the two
copies. These are isolated first as a pairing distance (\cref{def:pairing-distance}), for which
\cref{prop:one-permutation} gives one permutation; \cref{sec:couplings} applies it to entropy. For
rank functions, \cref{lem:exchanges} bounds the average cost $e(I)$ of completing each set $I$ of
the first copy to a basis by the excess $s=\logt N-n$ of the number of bases, \cref{lem:symmdiff}
shows that the completions are nearly additive, \cref{lem:linear-map} replaces them by parities,
and \cref{prop:matching} reads off a permutation. \Cref{sec:matroids-proof} transfers the result
to matroids, and \cref{cor:matroid-distance} controls the rank of every set $b(I)\cup c(\sigma(J))$.

For a finite set $E$ and $X\subseteq E$ we write $E\setminus X$ for the complement, for
$I\subseteq\D n$ we write $I^c=\D n\setminus I$, and $X\sd Y$ is the symmetric difference.

\subsection{Pairing distances}

\begin{definition}\label{def:pairing-distance}
Let $n\in\N$. A \emph{pairing distance} on $\D n$ is a function $d$ that assigns a real number
$d(I,J)$ to every pair of subsets $I,J\subseteq\D n$ such that for all $I,I',J,J'\subseteq\D n$
\begin{enumerate}[label=(P\arabic*)]
\item $\bigl|\card I-\card J\bigr|\le d(I,J)$;
\item $d(\varnothing,\varnothing)=0$;
\item $d(I\cap I',J\cap J')+d(I\cup I',J\cup J')\le d(I,J)+d(I',J')$;
\item $d(I,J')\le d(I,J)+\card{J\sd J'}$;
\item $\card{J\sd J'}\le d(I,J)+d(I,J')$;
\item $\card{I\sd I'}\le d(I,J)+\card{J\sd J'}+d(I',J')$.
\end{enumerate}
\end{definition}
% Lean: PairingDistance (B0139/Coupling/PairingDistance.lean)

\begin{proposition}\label{prop:one-permutation}
Let $n\in\N$ and let $d$ be a pairing distance on $\D n$. Then $d\ge0$, and there is
$\pi\in\Sym{\D n}$ with
\[
d(K,\pi(K))\le312\cdot\frac1{2^n}\sum_{I\subseteq\D n}\min_{J\subseteq\D n}d(I,J)
\qquad(K\subseteq\D n).
\]
\end{proposition}
% Lean: PairingDistance.nonneg, PairingDistance.nearest, PairingDistance.minDist, PairingDistance.minDist_eq_inf', PairingDistance.card_compl_symmDiff_le, PairingDistance.d_compl_le, PairingDistance.d_symmDiff_le, PairingDistance.sum_d_translate_le, PairingDistance.sum_defect_le, PairingDistance.exists_parityMap_close, PairingDistance.d_parityMap_le, PairingDistance.exists_perm (B0139/Coupling/PairingDistance.lean), exists_parity_approx (B0034/Comb/Walsh.lean), exists_perm_near_parityMap (B0034/Comb/Parity.lean)

The proof, given after \cref{prop:matching}, is the argument of
\cref{lem:symmdiff,lem:linear-map,prop:matching} with the minimal distance in place of the
completion count of \cref{lem:exchanges}.

\subsection{Rank functions}\label{sec:matroids-rank}

\begin{definition}\label{def:matroid-rank}
Let $M$ be a matroid on a set $\alpha$, which need not be finite, with ground set $E(M)$. For
$X\subseteq\alpha$ let $\rkM X\in\N$ be the rank of $X\cap E(M)$ in $M$ when that rank is finite,
and $0$ otherwise. The number $\nb M$ of bases of $M$ is the cardinality of the set of bases of $M$
if this set is finite and $0$ otherwise.
\end{definition}
% Lean: Statements.TwoBasesPairing (B0034/Statements/Main.lean)

\begin{definition}\label{def:rankfn}
Let $E$ be a finite set. A \emph{rank function} on $E$ is a map $r$ from the set of subsets of
$E$ to $\N$ such that for all $X,Y\subseteq E$
\[
r(X)\le\card X,\qquad r(X)\le r(Y)\ \text{if}\ X\subseteq Y,\qquad
r(X\cap Y)+r(X\cup Y)\le r(X)+r(Y).
\]
A set $X\subseteq E$ is \emph{independent} if $r(X)=\card X$, and it is a \emph{basis} if it is
independent and $r(X)=r(E)$. The \emph{distance} of $X,Y\subseteq E$ is the integer
\[
D(X,Y)=2r(X\cup Y)-r(X)-r(Y).
\]
\end{definition}
% Lean: RankFn, RankFn.Indep, RankFn.IsBase, RankFn.dist (B0034/Comb/RankFn.lean)

\begin{lemma}[extension and distance]\label{lem:extension}
Let $r$ be a rank function on a finite set $E$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A subset of an independent set is independent. If $Y$ is independent and $X\subseteq E$,
  there is $Z\subseteq X\setminus Y$ such that $Y\cup Z$ is independent and $r(Y\cup Z)=r(Y\cup X)$.
  If $Y$ is independent and $S\subseteq E$ satisfies $r(S)=r(E)$, there is $Z\subseteq S\setminus Y$
  such that $Y\cup Z$ is a basis.
\item For all $X,Y,Z\subseteq E$, $D(X,Y)=D(Y,X)$ and $D(X,Z)\le D(X,Y)+D(Y,Z)$. If $X\cup Y$ is
  independent, then $D(X,Y)=\card{X\sd Y}$.
\end{enumerate}
\end{lemma}
% Lean: RankFn.r_union_le, RankFn.r_insert_le, RankFn.Indep.mono, RankFn.exists_indep_extension, RankFn.exists_isBase_extension, RankFn.dist_comm, RankFn.dist_triangle, RankFn.dist_of_indep, card_symmDiff_add_card_inter (B0034/Comb/RankFn.lean)

\begin{proof}
(a) These are the standard augmentation facts for rank functions. The first follows from
$\card Y=r(Y)\le r(X)+\card{Y\setminus X}$ for $X\subseteq Y$. The second follows by induction on
$\card X$: an element $x$ is added to $Z$ when $r(Y\cup Z\cup\{x\})=r(Y\cup Z)+1$, and otherwise $Z$
is kept, by submodularity for $Y\cup X$ and $Y\cup Z\cup\{x\}$. The third is the second for $X=S$,
since $r(E)=r(S)\le r(Y\cup S)=r(Y\cup Z)$.

(b) Symmetry is clear. Submodularity for $X\cup Y$ and $Y\cup Z$, whose intersection contains $Y$
and whose union contains $X\cup Z$, gives $r(Y)+r(X\cup Z)\le r(X\cup Y)+r(Y\cup Z)$, which is
the triangle inequality after doubling and subtracting $r(X)+r(Z)+2r(Y)$. If $X\cup Y$ is
independent, so are $X$ and $Y$, and
$D(X,Y)=2\card{X\cup Y}-\card X-\card Y=\card{X\sd Y}$.
\end{proof}

\subsection{Two bases and exchanges}\label{sec:matroids-exchanges}

\begin{definition}\label{def:twobases}
Let $n\in\N$ and let $E_n=\D n\sqcup\D n$ be the disjoint union of a left and a right copy of
$\D n$. For $I,J\subseteq\D n$ let $I\sqcup J\subseteq E_n$ be the union of the left copy of $I$ and
the right copy of $J$; every subset of $E_n$ is $I\sqcup J$ for exactly one pair $(I,J)$. A
\emph{two-base structure} of size $n$ is a rank function $r$ on $E_n$ such that
\[
r(\D n\sqcup\varnothing)=r(\varnothing\sqcup\D n)=r(E_n)=n .
\]
For such $r$ and $I,J\subseteq\D n$ put
\[
\rho(I,J)=r(I\sqcup J),\qquad d(I,J)=2\rho(I,J)-\card I-\card J\in\Z,
\]
let $N$ be the number of bases of $r$, let $s=\logt N-n$, and let $N_I$ be the number of sets
$J\subseteq\D n$ such that $I\sqcup J^c$ is a basis. For every $I\subseteq\D n$ we fix a set
$f(I)\subseteq\D n$ such that $I\sqcup f(I)^c$ is a basis, which exists by
\cref{lem:exchanges}(b), and we put $e(I)=d(I,f(I))$.
\end{definition}
% Lean: TwoBases, TwoBases.ρ, TwoBases.d, TwoBases.numBases, TwoBases.s, TwoBases.b, TwoBases.exchange, TwoBases.isBase_exchange, TwoBases.e (B0034/Comb/TwoBases.lean)

\begin{lemma}[counting exchanges]\label{lem:exchanges}
Let $r$ be a two-base structure of size $n$, with $\rho$, $d$, $N$, $s$, $N_I$, $f$ and $e$ as in
\cref{def:twobases}, and let $I,J\subseteq\D n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sets $I\sqcup\varnothing$ and $\varnothing\sqcup J$ are independent,
  $\rho(I,\varnothing)=\card I$, $\rho(\varnothing,J)=\card J$, $\card I\le\rho(I,J)$,
  $\card J\le\rho(I,J)$, $\abs{\card I-\card J}\le d(I,J)$, $d(I,J)\ge0$ and
  $d(\varnothing,\varnothing)=0$.
\item There is a set $J'\subseteq\D n$ such that $I\sqcup J'^c$ is a basis. If $I\sqcup J^c$ is a
  basis, then $\card J=\card I$. In particular $\card{f(I)}=\card I$ and
  $e(I)=2(\rho(I,f(I))-\card I)$.
\item $N=\sum_{I\subseteq\D n}N_I$ and $2^{\rho(I,f(I))-\card I}\le N_I$.
\item $2^n\le N$, $N>0$, $n\le\logt N$ and $s\ge0$.
\item $\sum_{I\subseteq\D n}e(I)\le2^n\cdot2s$.
\end{enumerate}
\end{lemma}
% Lean: TwoBases.indep_inl, TwoBases.indep_inr, TwoBases.ρ_inl, TwoBases.ρ_inr, TwoBases.card_le_ρ_left, TwoBases.card_le_ρ_right, TwoBases.abs_card_sub_le_d, TwoBases.d_nonneg, TwoBases.d_empty, TwoBases.exists_isBase_disjSum_compl, TwoBases.card_eq_of_isBase, TwoBases.card_exchange, TwoBases.e_eq, TwoBases.numBases_eq_card, TwoBases.numBases_eq_sum_b, TwoBases.two_pow_le_b, TwoBases.two_pow_le_numBases, TwoBases.numBases_pos, TwoBases.n_le_logb, TwoBases.s_nonneg, TwoBases.sum_e_le (B0034/Comb/TwoBases.lean)

\begin{proof}
(a) The set $\D n\sqcup\varnothing$ has rank $n$ and $n$ elements, so it and its subset
$I\sqcup\varnothing$ are independent (\cref{lem:extension}(a)), and $\rho(I,\varnothing)=\card I$;
the right copy is treated in the same way. Monotonicity gives $\card I\le\rho(I,J)$ and
$\card J\le\rho(I,J)$, which together are $\abs{\card I-\card J}\le d(I,J)$; and
$d(\varnothing,\varnothing)=2r(\varnothing)=0$.

(b) The last assertion of \cref{lem:extension}(a) for $Y=I\sqcup\varnothing$ and
$S=\varnothing\sqcup\D n$ gives $Z'\subseteq\D n$ with $I\sqcup Z'$ a basis; take $J'=Z'^c$. A
basis $I\sqcup J^c$ is independent of rank $n$, so $\card I+n-\card J=n$. Applied to $J=f(I)$ this
gives the rest.

(c) As $X=I\sqcup J^c$ runs over the subsets of $E_n$, $(I,J)$ runs once over the pairs of subsets
of $\D n$, so $N=\sum_IN_I$. By \cref{lem:extension}(a) for $Y=I\sqcup\varnothing$ and
$X=\varnothing\sqcup f(I)$ there is $Z'\subseteq f(I)$ with $I\sqcup Z'$ independent of rank
$\rho(I,f(I))$, so $\card{Z'}=\rho(I,f(I))-\card I$. For $U\subseteq Z'$ the set $I\sqcup U$ is
independent, and the last assertion of \cref{lem:extension}(a), with $S$ the basis
$I\sqcup f(I)^c$, gives $W\subseteq f(I)^c$ with $I\sqcup(U\cup W)$ a basis. Then
$J_U=(U\cup W)^c$ is counted by $N_I$, and $J_U^c\cap f(I)=U$, so $U\mapsto J_U$ is injective on
the $2^{\card{Z'}}$ subsets of $Z'$.

(d) By (c), $N\ge\sum_I1=2^n$.

(e) By (b) and (c), $e(I)/2\le\logt N_I$ with $N_I>0$. Concavity of $\log$ with the weights
$2^{-n}$ gives $2^{-n}\sum_I\log N_I\le\log(2^{-n}\sum_IN_I)=\log N-n\log2$; hence
$\frac12\sum_Ie(I)\le\sum_I\logt N_I\le2^ns$.
\end{proof}

\begin{lemma}\label{lem:rank-pairing}
Let $r$ be a two-base structure of size $n$ with distance $D$ (\cref{def:rankfn}). The function
$(I,J)\mapsto D(I\sqcup\varnothing,\varnothing\sqcup J)$ is a pairing distance on $\D n$, and it equals
the function $d$ of \cref{def:twobases}.
\end{lemma}
% Lean: exists_pairingDistance_of_twoBases (P0031Entropy/RankPairing.lean), RankFn.dist_comm, RankFn.dist_triangle, RankFn.dist_of_indep, RankFn.r_union_le, card_symmDiff_add_card_inter (B0034/Comb/RankFn.lean), TwoBases.indep_inl, TwoBases.indep_inr, TwoBases.ρ_inl, TwoBases.ρ_inr, TwoBases.dist_inl_inr (B0034/Comb/TwoBases.lean), PairingDistance (B0139/Coupling/PairingDistance.lean)

\begin{proof}
By \cref{lem:exchanges}(a), $D(I\sqcup\varnothing,\varnothing\sqcup J)=2\rho(I,J)-\card I-\card J=d(I,J)$,
and (P1), (P2) hold. (P3) is submodularity of $r$ at $I\sqcup J$ and $I'\sqcup J'$. As
$\varnothing\sqcup(J\cup J')$ and $(I\cup I')\sqcup\varnothing$ are independent,
\cref{lem:extension}(b) gives $D(\varnothing\sqcup J,\varnothing\sqcup J')=\card{J\sd J'}$ and
$D(I\sqcup\varnothing,I'\sqcup\varnothing)=\card{I\sd I'}$, and (P4), (P5), (P6) are triangle
inequalities of \cref{lem:extension}(b).
\end{proof}

\subsection{Symmetric differences}\label{sec:matroids-symmdiff}

\begin{lemma}[symmetric differences]\label{lem:symmdiff}
Let $r$ be a two-base structure of size $n$, with $\rho$, $d$, $s$, $f$ and $e$ as in
\cref{def:twobases}, and let $D$ be the distance of $r$. Let $I,I',J,J',K\subseteq\D n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $d(I\cap I',J\cap J')+d(I\cup I',J\cup J')\le d(I,J)+d(I',J')$.
\item $D(I\sqcup\varnothing,\varnothing\sqcup J)=d(I,J)$,
  $D(\varnothing\sqcup J,\varnothing\sqcup J')=\card{J\sd J'}$ and
  $D(I\sqcup\varnothing,I'\sqcup\varnothing)=\card{I\sd I'}$. Consequently
  \[
  d(I,J')\le d(I,J)+\card{J\sd J'},\qquad\card{J\sd J'}\le d(I,J)+d(I,J'),\qquad
  \card{I\sd I'}\le d(I,J)+\card{J\sd J'}+d(I',J').
  \]
\item $\card{f(I)^c\sd f(I^c)}\le e(I)+e(I^c)$ and $d(I^c,f(I)^c)\le e(I)+2e(I^c)$.
\item $d(I\sd J,f(I)\sd f(J))\le2\bigl(e(I)+e(I^c)+e(J)+e(J^c)\bigr)$.
\item $\sum_{I\subseteq\D n}d\bigl(K,f(I)\sd f(I\sd K)\bigr)\le2^n\cdot16s$.
\item $\sum_{I\subseteq\D n}\sum_{J\subseteq\D n}\card{f(I\sd J)\sd(f(I)\sd f(J))}\le4^n\cdot18s$.
\end{enumerate}
\end{lemma}
% Lean: TwoBases.d_inter_add_d_union, TwoBases.dist_inl_inr, TwoBases.dist_inr_inr, TwoBases.dist_inl_inl, TwoBases.d_le_d_add_card, TwoBases.card_le_d_add_d, TwoBases.card_le_d_add_card_add_d, disjSum_inter_disjSum, disjSum_union_disjSum, disjSum_symmDiff_disjSum (B0034/Comb/TwoBases.lean), TwoBases.compl_symmDiff_eq, TwoBases.card_compl_symmDiff_le, TwoBases.d_compl_le, TwoBases.symmDiff_eq_union_inter, TwoBases.d_symmDiff_le, TwoBases.sum_e_compl, TwoBases.sum_e_symmDiff, TwoBases.sum_e_symmDiff_compl, TwoBases.sum_d_translate_le, TwoBases.sum_defect_le (B0034/Comb/Symm.lean), sum_compl_eq, sum_symmDiff_eq, sum_const_finset (B0034/Comb/Sums.lean)

\begin{proof}
(a) The intersection and the union of $I\sqcup J$ and $I'\sqcup J'$ are $(I\cap I')\sqcup(J\cap J')$
and $(I\cup I')\sqcup(J\cup J')$; apply submodularity and
$\card{I\cap I'}+\card{I\cup I'}=\card I+\card{I'}$, and likewise for $J,J'$.

(b) The first identity is the definition with \cref{lem:exchanges}(a). The sets
$\varnothing\sqcup(J\cup J')$ and $(I\cup I')\sqcup\varnothing$ are independent by
\cref{lem:exchanges}(a), so \cref{lem:extension}(b) gives the other two. The three inequalities are
the triangle inequality and symmetry of $D$ (\cref{lem:extension}(b)) for the paths
$I\sqcup\varnothing\to\varnothing\sqcup J\to\varnothing\sqcup J'$,
$\varnothing\sqcup J\to I\sqcup\varnothing\to\varnothing\sqcup J'$ and
$I\sqcup\varnothing\to\varnothing\sqcup J\to\varnothing\sqcup J'\to I'\sqcup\varnothing$.

(c) The third inequality of (b) with $I'=I^c$, $J=f(I)$ and $J'=f(I^c)$ gives
$n\le e(I)+\card{f(I)\sd f(I^c)}+e(I^c)$, and $f(I)^c\sd f(I^c)$ is the complement of
$f(I)\sd f(I^c)$, which gives the first inequality. The first inequality of (b) then gives
$d(I^c,f(I)^c)\le e(I^c)+\card{f(I^c)\sd f(I)^c}\le e(I)+2e(I^c)$.

(d) Write $F=f(I)$ and $G=f(J)$. By (a) for $(I,F)$ and $(J^c,G^c)$, dropping the nonnegative
term of the unions (\cref{lem:exchanges}(a)), and by (c) for $J$,
$d(I\cap J^c,F\cap G^c)\le e(I)+e(J)+2e(J^c)$; in the same way
$d(I^c\cap J,F^c\cap G)\le e(I)+2e(I^c)+e(J)$. These two pairs have intersection
$(\varnothing,\varnothing)$, where $d$ vanishes, and union $(I\sd J,F\sd G)$, so a third
application of (a) adds the two bounds.

(e) Apply (d) to $I$ and $I\sd K$ and sum over $I$. Since $I\mapsto I^c$, $I\mapsto I\sd K$ and
$I\mapsto(I\sd K)^c$ permute the subsets of $\D n$, each of the four sums of $e$ equals
$\sum_Ie(I)\le2^n\cdot2s$ (\cref{lem:exchanges}(e)).

(f) By the second inequality of (b) and by (d), the summand is at most
$e(I\sd J)+2e(I)+2e(I^c)+2e(J)+2e(J^c)$. Summed over $I$ and $J$, each term gives its coefficient
times $2^n\sum_Ie(I)$, so the total is at most $9\cdot2^n\cdot2^n\cdot2s$.
\end{proof}

\subsection{Recovering a linear map}\label{sec:matroids-linear}

\begin{definition}\label{def:walsh}
Let $n\in\N$. For $S,X\subseteq\D n$ the \emph{Walsh character} is
$\chi_S(X)=(-1)^{\card{S\cap X}}$, and for a function $g$ from the subsets of $\D n$ to $\R$ the
\emph{Walsh coefficient} of $g$ at $S$ is
\[
\widehat g(S)=\sum_{X\subseteq\D n}g(X)\chi_S(X).
\]
For a family $S=(S_\ell)_{\ell\in\D n}$ of subsets of $\D n$ the \emph{parity map} of $S$ sends
$X\subseteq\D n$ to
\[
p_S(X)=\{\ell\in\D n:\card{S_\ell\cap X}\text{ is odd}\}.
\]
\end{definition}
% Lean: walsh, fhat (B0034/Comb/Walsh.lean), parityMap (B0034/Comb/Parity.lean)

The parity map is additive, $p_S(X\sd Y)=p_S(X)\sd p_S(Y)$.

\begin{lemma}[recovering a linear map]\label{lem:linear-map}
Let $n\in\N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every function $\phi$ from the subsets of $\D n$ to $\{0,1\}$ there is a set
  $S\subseteq\D n$ such that
  \[
  2^n\cdot\card{\{X:\phi(X)\ne\ind{\card{S\cap X}\text{ odd}}\}}
  \le\card{\{(X,Y):\phi(X\sd Y)\ne\phi(X)+\phi(Y)\bmod2\}},
  \]
  where $X$ and $Y$ run over the subsets of $\D n$.
\item Let $r$ be a two-base structure of size $n$, with $d$, $s$ and $f$ as in
  \cref{def:twobases}. There is a family $S=(S_\ell)_{\ell\in\D n}$ of subsets of $\D n$ such that
  \[
  \sum_{I\subseteq\D n}\card{f(I)\sd p_S(I)}\le2^n\cdot18s .
  \]
\item In the situation of (b), every family $S$ of subsets of $\D n$ that satisfies the inequality
  of (b) satisfies $d(K,p_S(K))\le52s$ for every $K\subseteq\D n$.
\end{enumerate}
\end{lemma}
% Lean: exists_parity_approx, walsh_symmDiff, walsh_comm, walsh_empty, sum_walsh, sum_walsh_mul_walsh, inversion, parseval, triple, neg_one_pow_eq_sgn, walsh_eq_sgn, sgn_mul_sgn, sgn_mul_sgn_mul_sgn, sgn_sq (B0034/Comb/Walsh.lean), card_symmDiff_add_two_mul, card_symmDiff_le (B0034/Comb/RankFn.lean), inter_symmDiff_eq (B0034/Comb/Sums.lean), parityMap_symmDiff, mem_parityMap, even_card_symmDiff_iff (B0034/Comb/Parity.lean), TwoBases.exists_parityMap_close, TwoBases.d_parityMap_le, sum_card_eq_sum_card_filter, mem_symmDiff_symmDiff_iff (B0034/Comb/Main.lean)

\begin{proof}
Since $S\cap(X\sd Y)=(S\cap X)\sd(S\cap Y)$ and $\card{P\sd Q}+2\card{P\cap Q}=\card P+\card Q$,
we have $\chi_S(X\sd Y)=\chi_S(X)\chi_S(Y)$, and $\chi_S(X)=\chi_X(S)$. For $u\in U$ the map
$X\mapsto X\sd\{u\}$ permutes the subsets and changes the sign of $\chi_U$, so $\sum_X\chi_U(X)$ is
$2^n$ for $U=\varnothing$ and $0$ otherwise; hence $\sum_S\chi_S(X)\chi_S(Y)=2^n\ind{X=Y}$. For
every real $g$ on the subsets this gives, by expanding $\widehat g$ and summing over $S$ first,
\[
\sum_S\widehat g(S)\chi_S(Y)=2^ng(Y),\qquad\sum_S\widehat g(S)^2=2^n\sum_Xg(X)^2,\qquad
2^n\sum_X\sum_Yg(X)g(Y)g(X\sd Y)=\sum_S\widehat g(S)^3 ,
\]
the third after replacing $2^ng(X\sd Y)$ by $\sum_S\widehat g(S)\chi_S(X)\chi_S(Y)$.

(a) Put $g(X)=(-1)^{\phi(X)}$, choose $S$ with $\widehat g(S)$ maximal, and let $A$ and $B$ be the
two cardinalities of the claim. Since $(-1)^\alpha(-1)^\beta=1-2\ind{\alpha\ne\beta}$ and
$(-1)^{\alpha+\beta+\gamma}=1-2\ind{\gamma\ne\alpha+\beta\bmod2}$ for bits,
$\widehat g(S)=2^n-2A$, $\sum_Xg(X)^2=2^n$ and $\sum_{X,Y}g(X)g(Y)g(X\sd Y)=4^n-2B$. As
$\widehat g(S')^3\le\widehat g(S)\widehat g(S')^2$ for every $S'$, the identities give
$2^n(4^n-2B)\le(2^n-2A)\,4^n$, that is $2^nA\le B$.

(b) For $\ell\in\D n$ apply (a) to $\phi_\ell(X)=\ind{\ell\in f(X)}$, giving $S_\ell$ and the
cardinalities $A_\ell\le2^{-n}B_\ell$. Counting by $\ell$, $\sum_I\card{f(I)\sd p_S(I)}=\sum_\ell
A_\ell$, and since $\ell\in f(I\sd J)\sd(f(I)\sd f(J))$ exactly when
$\phi_\ell(I\sd J)\ne\phi_\ell(I)+\phi_\ell(J)\bmod2$, $\sum_\ell B_\ell$ is the double sum of
\cref{lem:symmdiff}(f), which is at most $4^n\cdot18s$.

(c) Fix $K$ and let $I\subseteq\D n$. By additivity, $p_S(K)=p_S(I)\sd p_S(I\sd K)$, so the set
$(f(I)\sd f(I\sd K))\sd p_S(K)$ lies in the union of $f(I)\sd p_S(I)$ and
$f(I\sd K)\sd p_S(I\sd K)$, and the first inequality of \cref{lem:symmdiff}(b) gives
\[
d(K,p_S(K))\le d\bigl(K,f(I)\sd f(I\sd K)\bigr)+\card{f(I)\sd p_S(I)}
+\card{f(I\sd K)\sd p_S(I\sd K)} .
\]
Summing over $I$, the first terms contribute at most $2^n\cdot16s$ by \cref{lem:symmdiff}(e), and
each of the other two at most $2^n\cdot18s$, the last after the change of variable
$I\mapsto I\sd K$. Hence $2^nd(K,p_S(K))\le2^n\cdot52s$.
\end{proof}

\subsection{Recovering the matching}\label{sec:matroids-matching}

\begin{proposition}[recovering the matching]\label{prop:matching}
Let $n\in\N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $S=(S_\ell)_{\ell\in\D n}$ be a family of subsets of $\D n$ and $c\in\R$, and assume
  $\abs{\card{p_S(K)}-\card K}\le c$ for every $K\subseteq\D n$. Then there is
  $\sigma\in\Sym{\D n}$ such that $\card{p_S(K)\sd\sigma(K)}\le11c$ for every $K\subseteq\D n$.
\item Let $r$ be a two-base structure of size $n$, with $\rho$, $N$ and $s$ as in
  \cref{def:twobases}. Then $2^n\le N$, and there is $\sigma\in\Sym{\D n}$ such that
  \[
  \rho(I,\sigma(I))\le\card I+312s\qquad(I\subseteq\D n).
  \]
\end{enumerate}
\end{proposition}
% Lean: exists_perm_near_parityMap, bias, bias_pos, sum_bias_walsh, sum_bias, ite_odd_eq, sum_bias_odd, sum_bias_mul_card, odd_card_singleton_inter, mem_parityMap (B0034/Comb/Parity.lean), TwoBases.exists_perm (B0034/Comb/Main.lean)

\begin{proof}
(a) For $K\subseteq\D n$ put $\beta(K)=(1/4)^{\card K}(3/4)^{n-\card K}>0$, the probability of $K$
when every element of $\D n$ is chosen independently with probability $1/4$. Expanding the product
$\prod_i(\frac34+\frac14(-1)^{\ind{i\in U}})$ gives $\sum_K\beta(K)\chi_U(K)=2^{-\card U}$ for
$U\subseteq\D n$, and $\sum_K\beta(K)=1$. Since $\ind{k\text{ odd}}=(1-(-1)^k)/2$, it follows that
$\sum_K\beta(K)\ind{\card{U\cap K}\text{ odd}}=(1-2^{-\card U})/2$, and with $U=\{i\}$ that
$\sum_K\beta(K)\card K=n/4$.

Let $m_0$ be the number of $\ell$ with $S_\ell=\varnothing$ and $n_2$ the number of $\ell$ with
$\card{S_\ell}\ge2$. Only nonempty $S_\ell$ can meet $\D n$ in an odd number of elements, so
$\card{p_S(\D n)}\le n-m_0$, and the hypothesis for $K=\D n$ gives $m_0\le c$. As
$\card{p_S(K)}=\sum_\ell\ind{\card{S_\ell\cap K}\text{ odd}}$,
\[
\sum_\ell\frac{1-2^{-\card{S_\ell}}}2=\sum_K\beta(K)\card{p_S(K)}\le\sum_K\beta(K)(\card K+c)
=\frac n4+c .
\]
For every $k\in\N$, $(1-2^{-k})/2\ge\frac14+\frac18\ind{k\ge2}-\frac14\ind{k=0}$ (both sides are
$0$ for $k=0$ and $\frac14$ for $k=1$, and the left side is at least $\frac38$ for $k\ge2$), so
$\frac n4+\frac{n_2}8-\frac{m_0}4\le\frac n4+c$ and $n_2\le2m_0+8c$.

Let $K_0$ be the set of $i\in\D n$ such that $S_\ell\ne\{i\}$ for every $\ell$. If
$\ell\in p_S(K_0)$, then $\card{S_\ell\cap K_0}$ is odd, so $S_\ell\ne\varnothing$, and $S_\ell=\{i\}$
would give $i\in K_0$, contrary to the definition of $K_0$; so $\card{p_S(K_0)}\le n_2$, and the hypothesis for $K=K_0$
gives $\card{K_0}\le n_2+c\le2m_0+9c\le11c$. For $i\notin K_0$ choose $\tau(i)$ with
$S_{\tau(i)}=\{i\}$; then $\tau$ is injective on $\D n\setminus K_0$, and we extend it to a
permutation $\sigma$ of $\D n$. For $\ell\notin\sigma(K_0)$ and $i=\sigma^{-1}(\ell)$ we have
$S_\ell=\{i\}$, so $\ell\in p_S(K)$ exactly when $\ell\in\sigma(K)$. Hence
$p_S(K)\sd\sigma(K)\subseteq\sigma(K_0)$ and $\card{p_S(K)\sd\sigma(K)}\le11c$.

(b) The inequality $2^n\le N$ is \cref{lem:exchanges}(d). Let $S$ be the family of
\cref{lem:linear-map}(b). By \cref{lem:exchanges}(a) and \cref{lem:linear-map}(c),
$\abs{\card{p_S(K)}-\card K}\le d(K,p_S(K))\le52s$, so (a) with $c=52s$ gives $\sigma$ with
$\card{p_S(I)\sd\sigma(I)}\le572s$. By the first inequality of \cref{lem:symmdiff}(b),
$d(I,\sigma(I))\le52s+572s=624s$, and $d(I,\sigma(I))=2\rho(I,\sigma(I))-2\card I$ because
$\card{\sigma(I)}=\card I$.
\end{proof}

\begin{proof}[Proof of \cref{prop:one-permutation}]
By (P1), $d\ge0$. For each $I\subseteq\D n$ choose $f(I)$ with $d(I,f(I))=\min_Jd(I,J)=:b_I$, and
put $m=\sum_Ib_I$. The maps $I\mapsto I^c$ and $I\mapsto I\sd K$ permute the subsets of $\D n$, so
\[
\sum_Ib_{I^c}=\sum_Ib_{I\sd K}=\sum_Ib_{(I\sd K)^c}=m\qquad(K\subseteq\D n).
\tag{$\ast$}
\]
The proofs of \cref{lem:symmdiff}(c)--(f) and \cref{lem:linear-map}(b),(c) use of $d$ and $f$
only the inequalities of \cref{lem:symmdiff}(a),(b), which are (P3)--(P6), the nonnegativity of
$d$, $d(\varnothing,\varnothing)=0$ and $e(I)=d(I,f(I))$, and they use the bound
$\sum_Ie(I)\le2^n\cdot2s$ of \cref{lem:exchanges}(e) only as an upper bound for the sums in
\textup{($\ast$)}. Carried out with $b_I$ in place of $e(I)$ and $m$ in place of $2^n\cdot2s$,
they give a family $S$ of subsets of $\D n$ with
\[
\sum_{X\subseteq\D n}\card{f(X)\sd p_S(X)}\le9m,\qquad
2^n\,d(K,p_S(K))\le26m\qquad(K\subseteq\D n).
\]
Put $c=26m/2^n$. By (P1), $\abs{\card{p_S(K)}-\card K}\le d(K,p_S(K))\le c$ for every $K$, so
\cref{prop:matching}(a) gives $\pi$ with $\card{p_S(K)\sd\pi(K)}\le11c$, and (P4) gives
$d(K,\pi(K))\le d(K,p_S(K))+\card{p_S(K)\sd\pi(K)}\le12c=312\,m/2^n$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:pairing}}{the pairing theorem}}\label{sec:matroids-proof}

Let $\alpha$, $n$, $M$, $b$ and $c$ be as in \cref{thm:pairing}, let $\beta\colon E_n\to\alpha$ be
$b$ on the left copy and $c$ on the right copy of $\D n$, which is injective, and put
$r(X)=\rkM{\beta(X)}$ for $X\subseteq E_n$. As $\beta(X)$ is a finite subset of the ground set,
$r(X)$ is its rank in $M$, and $r(X)\le\card{\beta(X)}=\card X$. Monotonicity and submodularity of
the matroid rank, with $\beta(X\cap Y)=\beta(X)\cap\beta(Y)$ and
$\beta(X\cup Y)=\beta(X)\cup\beta(Y)$, make $r$ a rank function, and since $b(\D n)$ and $c(\D n)$
are bases of $n$ elements whose union is the ground set, $r$ is a two-base structure of size $n$
with $\rho(I,J)=\rkM{b(I)\cup c(J)}$. A set $X$ is a basis of $r$ if and only if $\beta(X)$ is a
basis of $M$: both mean that $\beta(X)$ is independent with $n=\card X$ elements, since an
independent set lies in a basis and all bases of $M$ have $n$ elements. Every basis of $M$ lies in $\beta(E_n)$, so $X\mapsto\beta(X)$ is a bijection
between the bases, $N=\nb M$ and $s=\logt\nb M-n$. \Cref{prop:matching}(b) now gives $2^n\le\nb M$
and $\sigma\in\Sym{\D n}$ with
$\rkM{b(I)\cup c(\sigma(I))}=\rho(I,\sigma(I))\le\card I+312(\logt\nb M-n)$ for all $I$, which is
\cref{thm:pairing}.

The pairing controls the rank of every set $b(I)\cup c(\sigma(J))$, also for $I\ne J$, in both
directions, and its existence characterises the matroids with few bases.

\begin{corollary}\label{cor:matroid-distance}
Let $\alpha$, $n$, $M$, $b$ and $c$ be as in \cref{thm:pairing} and put $N=\nb M$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $\sigma\in\Sym{\D n}$ with
  $\abs{\rkM{b(I)\cup c(\sigma(J))}-\card{I\cup J}}\le312\,(\logt N-n)$ for all
  $I,J\subseteq\D n$.
\item Let $\sigma\in\Sym{\D n}$ and $k\in\N$. If $\rkM{b(I)\cup c(\sigma(J))}\le\card{I\cup J}+k$
  for all $I,J\subseteq\D n$, and in particular if
  $\abs{\rkM{b(I)\cup c(\sigma(J))}-\card{I\cup J}}\le k$ for all $I,J\subseteq\D n$, then
  \[
  N\le\sum_{j=0}^{\min(k,\lfloor n/2\rfloor)}\binom n{2j}\binom{2j}j2^{n-2j}.
  \]
\item $N=2^n$ if and only if there is $\sigma\in\Sym{\D n}$ with
  $\rkM{b(I)\cup c(\sigma(J))}=\card{I\cup J}$ for all $I,J\subseteq\D n$.
\end{enumerate}
\end{corollary}
% Lean: cor_rank_distance, ncard_isBase_le_of_rank_le, cor_rank_distance_converse, cor_two_pow_iff, card_pairs_le, rank_pairs_eq (P0031/Matroid.lean), thm_pairing (P0031/Theorems.lean), matroidTwoBases, matroidTwoBases_ρ, matroidTwoBases_numBases (B0034/Matroid.lean), TwoBases.card_le_ρ_left, TwoBases.card_le_ρ_right, TwoBases.numBases_eq_card (B0034/Comb/TwoBases.lean)

\begin{proof}
Let $r$ be the two-base structure above, with $\rho(I,J)=\rkM{b(I)\cup c(J)}$ and $N$ bases. By
\cref{lem:exchanges}(a), $\card I\le\rho(I,J)$ and $\card J\le\rho(I,J)$.

(a) Let $\sigma$ be given by \cref{thm:pairing}, let $I,J\subseteq\D n$ and $L=I\cup J$. By
monotonicity $\rho(I,\sigma(J))\le\rho(L,\sigma(L))\le\card L+312(\logt N-n)$. Submodularity for
$I\sqcup\sigma(J)$ and $J\sqcup\sigma(J)$ gives
$\rho(I\cap J,\sigma(J))+\rho(L,\sigma(J))\le\rho(I,\sigma(J))+\rho(J,\sigma(J))$; here
$\rho(I\cap J,\sigma(J))\ge\card J$, $\rho(L,\sigma(J))\ge\card L$ and
$\rho(J,\sigma(J))\le\card J+312(\logt N-n)$, so $\rho(I,\sigma(J))\ge\card L-312(\logt N-n)$.

(b) Every subset of $E_n$ is $I\sqcup\sigma(J)$ for exactly one pair $(I,J)$. If it is a basis,
then $\rho(I,\sigma(J))=\card I+\card J=n$, and the hypothesis gives
$\card I+\card J\le\card{I\cup J}+k$, that is $\card{I\cap J}\le k$. So $N$ is at most the number
of pairs $(I,J)$ with $\card I+\card J=n$ and $\card{I\cap J}\le k$. For such a pair let
$j=\card{I\cap J}$; then $\card{I\cup J}=n-j$, the set $W=(I\cap J)\cup(\D n\setminus(I\cup J))$
has $2j$ elements, so $j\le\lfloor n/2\rfloor$, and every element outside $W$ lies in exactly one
of $I$ and $J$. The pair is therefore determined by $(j,W,I\cap J,I\setminus W)$, with $W$ a
$2j$-subset of $\D n$, $I\cap J$ a $j$-subset of $W$ and $I\setminus W$ a subset of
$\D n\setminus W$, which gives the bound. The two-sided hypothesis implies the one-sided one.

(c) If $N=2^n$, then $\logt N-n=0$ and (a) gives the equalities. Conversely, (b) with $k=0$ gives
$N\le2^n$, and $N\ge2^n$ by \cref{thm:pairing}.
\end{proof}

\section{Cuts of a matrix and a diagonal correction}\label{sec:cuts}

This section applies \cref{prop:matching} to an invertible matrix and turns the resulting bound
on cuts into a diagonal correction of small rank. For an invertible $A\in\Mat nK$ over a field $K$ the rows of $A$
and the coordinate vectors form two bases of $K^n$, and their rank function is a two-base
structure whose bases correspond to the nonzero minors of $A$ (\cref{lem:cuts}). After a
permutation of the columns every cut of $A$ then has rank at most $312(\logt\mc A-n)$, and
\cref{lem:diagonal} shows that an invertible matrix all of whose cuts have rank at most $k$ differs
from a diagonal matrix with nonzero diagonal entries by a matrix of rank at most $4k$. Together they
give \cref{thm:minors}(b) for invertible matrices.

Throughout, $K$ denotes a field. For $A\in\Mat nK$ and $I,J\subseteq\D n$,
$A_{I,J}=(A_{ij})_{i\in I,\,j\in J}$ is the submatrix of $A$ with rows $I$ and columns $J$; its rank
does not depend on the orderings of $I$ and $J$, and the rank of a matrix is also the dimension of
the span of its rows. We write $e_j\in K^n$ for the $j$-th coordinate vector, and $E_n$ and
$I\sqcup J$ are as in \cref{def:twobases}.

\subsection{From minors to cuts}\label{sec:cuts-minors}

\begin{definition}\label{def:minor}
Let $R$ be a commutative ring, $n\in\N$, $A\in\Mat nR$ and $I,J\subseteq\D n$. If $\card I=\card J=k$,
let $i_0<\dots<i_{k-1}$ and $j_0<\dots<j_{k-1}$ be the elements of $I$ and of $J$; the \emph{minor}
$\mnr AIJ$ is the determinant of the $k\times k$ matrix $(A_{i_s,j_t})_{s,t\in\D k}$, and
$\mnr A\varnothing\varnothing=1$. If $\card I\ne\card J$, then $\mnr AIJ=0$. For a field $K$ and
$A\in\Mat nK$, the \emph{minor count} $\mc A$ is the number of ordered pairs $(I,J)$ of subsets of
$\D n$ with $\mnr AIJ\ne0$.
\end{definition}
% Lean: Statements.minor, Statements.minorCount (B0034/Statements/Main.lean)

\begin{definition}\label{def:monomial}
Let $R$ be a ring and $n\in\N$. A matrix $P\in\Mat nR$ is \emph{monomial} if every row and every
column of $P$ contains exactly one nonzero entry. A monomial matrix $P$ over a field is a
\emph{torsion monomial} matrix if for all $i,j$ with $P_{ij}\ne0$ there is an integer $k>0$ with
$P_{ij}^k=1$; the integer $k$ may depend on $(i,j)$. A \emph{signed permutation matrix} is a
monomial matrix $P\in\Mat n\Z$ all of whose entries lie in $\{0,1,-1\}$.
\end{definition}
% Lean: Statements.IsMonomial (B0034/Statements/Main.lean), Statements.NearMinimalHeight, Statements.OrthogonalNearSignedPerm (B0092/Statements/Main.lean)

\begin{lemma}[from minors to cuts]\label{lem:cuts}
Let $n\in\N$ and $A\in\Mat nK$. Assign to the element $i$ of the left copy of $\D n$ in $E_n$ the
row $A_{i,*}\in K^n$ and to the element $j$ of the right copy the vector $e_j$, and let $r_A(X)$,
the \emph{vector rank} of $X\subseteq E_n$, be the dimension of the span of the vectors assigned
to the elements of $X$. For $k\in\N$, $A$ has \emph{cut rank at most $k$} if
$\rk A_{I,I^c}\le k$ for every $I\subseteq\D n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The vector rank $r_A$ is a rank function on $E_n$.
\item For $I,J\subseteq\D n$, $r_A(I\sqcup J)=\card J+\rk A_{I,J^c}$.
\item For $I,J\subseteq\D n$, $\mnr AIJ\ne0$ if and only if $\card I=\card J$ and
  $\rk A_{I,J}=\card I$.
\item If $A$ is invertible, then $r_A$ is a two-base structure of size $n$; for
  $I,J\subseteq\D n$ the set $I\sqcup J^c$ is a basis of $r_A$ if and only if $\mnr AIJ\ne0$, and the
  number of bases of $r_A$ is $\mc A$.
\item If $A$ is invertible, there is $\sigma\in\Sym{\D n}$ such that the matrix
  $B\in\Mat nK$ with $B_{ij}=A_{i,\sigma(j)}$ satisfies
  \[
  \rk B_{I,I^c}\le312(\logt\mc A-n)\qquad(I\subseteq\D n).
  \]
\end{enumerate}
\end{lemma}
% Lean: vecFamily, vecRank, vecRank_le_card, vecRank_mono, vecRank_submod, vecRankFn, finrank_map_add_finrank_inf_ker, vecRank_disjSum, rank_submatrix_univ, vecTwoBases, vecTwoBases_isBase_iff, vecTwoBases_numBases, exists_perm_cutRank_le (B0034/Matrix/VectorRank.lean), CutRankLE (B0034/Matrix/Schur.lean), minor_eq_det, minor_eq_zero_of_card_ne, submatrix_orderEmbOfFin, det_ne_zero_iff_rank_eq, rank_submatrix_orderEmbOfFin, minor_ne_zero_iff (B0034/Basic/Minor.lean), TwoBases.numBases_eq_card (B0034/Comb/TwoBases.lean)

\begin{proof}
For $X\subseteq E_n$ let $V_X$ be the span of the vectors assigned to $X$, so $r_A(X)=\dim V_X$. (a) follows from
$V_{X\cup Y}=V_X+V_Y$, $V_{X\cap Y}\subseteq V_X\cap V_Y$ and the dimension formula. (b) Restricting
vectors to the coordinates in $J^c$ maps $V_{I\sqcup J}$ onto the row space of $A_{I,J^c}$, with
kernel the span of the $e_j$, $j\in J$, which has dimension $\card J$. (c) If $\card I=\card J$,
then $\mnr AIJ$ is the determinant of $A_{I,J}$ with rows and columns in increasing order, and a
square matrix over a field has nonzero determinant exactly when its rank equals its size; otherwise
$\mnr AIJ=0$ by \cref{def:minor}.

(d) By (b), $r_A(\D n\sqcup\varnothing)=\rk A=n$, $r_A(\varnothing\sqcup\D n)=n$ and
$r_A(E_n)=n$, a matrix without rows or without columns having rank $0$; with (a), $r_A$ is a
two-base structure of size $n$. By (b),
$r_A(I\sqcup J^c)=\card{J^c}+\rk A_{I,J}=n-\card J+\rk A_{I,J}$. Thus $I\sqcup J^c$ is a basis,
that is $r_A(I\sqcup J^c)=\card I+n-\card J$ and $r_A(I\sqcup J^c)=n$, if and only if
$\card I=\card J$ and $\rk A_{I,J}=\card I$, which is $\mnr AIJ\ne0$ by (c). Since
$X\mapsto(I,J)$ with $X=I\sqcup J^c$ is a bijection from the subsets of $E_n$ to the pairs of
subsets of $\D n$, the number of bases of $r_A$ is the number of pairs $(I,J)$ with
$\mnr AIJ\ne0$, which is $\mc A$.

(e) By (d) and \cref{prop:matching}(b) applied to $r_A$, whose excess is $s=\logt\mc A-n$, there is
$\sigma\in\Sym{\D n}$ with $r_A(I\sqcup\sigma(I))\le\card I+312(\logt\mc A-n)$ for every $I$. By
(b), $r_A(I\sqcup\sigma(I))=\card{\sigma(I)}+\rk A_{I,\sigma(I)^c}$, where
$\card{\sigma(I)}=\card I$ and $\sigma(I)^c=\sigma(I^c)$. The matrix $A_{I,\sigma(I^c)}$ becomes
$B_{I,I^c}$ when its column $\sigma(j)$ is renamed $j$, and renaming columns does not change the
rank. Hence $\rk B_{I,I^c}\le312(\logt\mc A-n)$.
\end{proof}

\subsection{The diagonal correction}\label{sec:cuts-diagonal}

\begin{lemma}[the diagonal correction]\label{lem:diagonal}
Let $n,k\in\N$ and let $A\in\Mat nK$ be invertible with cut rank at most $k$ (\cref{lem:cuts}). Then there
is $w\in K^n$ with $w_i\ne0$ for every $i\in\D n$ such that
\[
\rk\bigl(A-\operatorname{diag}(w)\bigr)\le4k .
\]
\end{lemma}
% Lean: exists_diagonal_rank_sub_le_four (P0031/Diagonal.lean), CutRankLE, rank_le_of_support, schur_row_eq, schur_col_eq, rank_schur_le, schur_offDiag (B0034/Matrix/Schur.lean), rank_add_le, rank_le_of_zero_rows, rank_le_of_zero_cols, rank_le_cols, exists_rows_indep, exists_cols_indep, exists_minor_ne_zero, rank_rows_of_isUnit (B0034/Basic/Rank.lean), minor_eq_det, minor_ne_zero_iff (B0034/Basic/Minor.lean)

\begin{proof}
Step 1, a maximal block. Choose $I_0\subseteq\D n$ for which $l=\rk A_{I_0,I_0^c}$ is
largest. Then $A$ has cut rank at most $l$, and $l\le k$. Choose a set $R\subseteq I_0$ of $l$ rows
such that the rows of $A_{R,I_0^c}$ are linearly independent; then $\rk A_{R,I_0^c}=l$, and we
choose a set $S\subseteq I_0^c$ of $l$ columns such that the columns of $A_{R,S}$ are linearly
independent. So $\card R=\card S=l$ and $\rk A_{R,S}=l$, and by \cref{lem:cuts}(c)
$\mnr ARS\ne0$. Let $G\in\Mat lK$ be $A_{R,S}$ with rows and columns in increasing order; then
$\det G=\mnr ARS\ne0$, and $R\cap S=\varnothing$.

Step 2, a matrix of rank at most $l$. Let $A_{*,S}$ be the $n\times l$ matrix of the columns
of $A$ in $S$ and $A_{R,*}$ the $l\times n$ matrix of the rows of $A$ in $R$, both in increasing
order, and put $B=A_{*,S}G^{-1}A_{R,*}\in\Mat nK$. Then $\rk B\le l$, as $B$ factors through $K^l$.
The rows of $B$ in $R$ form $GG^{-1}A_{R,*}=A_{R,*}$ and its columns in $S$ form
$A_{*,S}G^{-1}G=A_{*,S}$, so
\[
B_{ij}=A_{ij}\qquad\text{if } i\in R\text{ or } j\in S .
\]

Step 3, agreement off the diagonal. Let $i\notin S$, $j\notin R$ and $i\ne j$. We show
$A_{ij}=B_{ij}$. Consider the $(l+1)\times(l+1)$ matrix
\[
H=\begin{pmatrix}G&A_{R,j}\\A_{i,S}&A_{ij}\end{pmatrix},
\]
whose rows are the rows of $A$ in $R$ followed by row $i$ and whose columns are the columns of $A$
in $S$ followed by column $j$. Every row index lies in $I'=R\cup\{i\}$, and every column index lies
in $I'^c$, because $S\cap R=\varnothing$, $i\notin S$, $j\notin R$ and $j\ne i$. So $H$ is obtained
from $A_{I',I'^c}$ by selecting rows and columns, possibly with repetitions, and
$\rk H\le\rk A_{I',I'^c}\le l<l+1$; hence $\det H=0$. The Schur complement formula gives
$\det H=\det G\cdot(A_{ij}-A_{i,S}G^{-1}A_{R,j})=\det G\cdot(A_{ij}-B_{ij})$, and $\det G\ne0$.

Step 4, the diagonal positions where $A$ and $B$ agree. Let $Z$ be the set of
$i\notin R\cup S$ with $A_{ii}=B_{ii}$. For $i\in Z$ the row $i$ of $A-B$ vanishes outside the
columns in $R$: in the columns in $S$ by Step 2, in column $i$ by the definition of $Z$, and in the
other columns $j\notin R$ by Step 3, since $i\notin S$. The rows of $A-B$ in $R$ vanish by Step 2.
So the rows of $A-B$ in $R\cup Z$ span a space of dimension at most $\card R=l$, the remaining
$n-l-\card Z$ rows add at most their number, and as $A$ is invertible,
\[
n=\rk A\le\rk B+\rk(A-B)\le l+l+(n-l-\card Z),\qquad\text{that is}\qquad\card Z\le l .
\]

Step 5, the correction. Define $w\in K^n$ by $w_i=A_{ii}-B_{ii}$ if $i\notin R$,
$i\notin S$ and $A_{ii}\ne B_{ii}$, and $w_i=1$ otherwise; then $w_i\ne0$ for every $i$. Let
$Y=A-B-\operatorname{diag}(w)$. If $Y_{ij}\ne0$, then $i\in S$ or $j\in R$ or $i\in Z$. Indeed,
let $i\notin S$, $j\notin R$ and $i\notin Z$. If $i\in R$, then $B_{ij}=A_{ij}$ by Step 2 and
$i\ne j$, so $Y_{ij}=0$; if $j\in S$, then $B_{ij}=A_{ij}$ and $i\ne j$ again. Otherwise $i\notin R$
and $j\notin S$. If $i=j$, then $A_{ii}\ne B_{ii}$ because $i\notin Z$, so $w_i=A_{ii}-B_{ii}$ and
$Y_{ii}=0$; if $i\ne j$, then $Y_{ij}=A_{ij}-B_{ij}=0$ by Step 3.

Step 6, counting the rank. Write $Y=Y_1+Y_2+Y_3$, where $Y_1$ keeps the rows of $Y$ in $S$,
$Y_2$ keeps the entries in rows outside $S$ and columns in $R$, and $Y_3$ keeps the remaining
entries, all other entries being replaced by $0$. By Step 5 the matrix $Y_3$ vanishes outside the
rows in $Z$. A matrix whose nonzero entries lie in a set of $m$ rows, or of $m$ columns, has rank
at most $m$, and rank is subadditive, so $\rk Y\le\card S+\card R+\card Z\le3l$. Finally
$A-\operatorname{diag}(w)=B+Y$ has rank at most $l+3l=4l\le4k$.
\end{proof}

\section{Few minors and graph height}\label{sec:minors}

This section proves \cref{thm:minors,thm:height}. For \cref{thm:minors} an invertible square block
whose size is the rank is extracted, the pairing of \cref{sec:cuts} is applied to it, and the
resulting monomial matrix is extended to the whole matrix; the converse counts nonzero minors near
a monomial matrix. In \cref{sec:minors-height} the graph height is identified with the height of
the vector of all minors, which bounds the minor count. The section ends with the asymptotic forms
of \cref{thm:minors,thm:pairing} (\cref{cor:minimum-count}) and with examples
(\cref{prop:shear,prop:unit-block,prop:ternary}).

\subsection{Few minors}\label{sec:minors-few}

\begin{proof}[Proof of \cref{thm:minors}]
For $R,S\subseteq\D n$ and $Y\in\Mat nk$, $Y_{R,S}$ is the submatrix with rows in $R$ and columns
in $S$; when $\card R=\card S=s$ we index it by $\D s\times\D s$ through the increasing
enumerations $e_R,e_S\colon\D s\to\D n$. Reindexing does not change the rank, and by
\cref{lem:cuts}(c), $\mnr YIJ\ne0$ if and only if $\card I=\card J$ and $\rk Y_{I,J}=\card I$.

Step 1: the invertible case. Let $G\in\Mat sk$ be invertible. By \cref{lem:cuts}(d) and
\cref{lem:exchanges}(d), $\logt\mc G-s\ge0$, and by \cref{lem:cuts}(e) there is
$\sigma\in\Sym{\D s}$ such that every cut of $G'=(G_{i,\sigma(j)})_{i,j}$ has rank at most
$312(\logt\mc G-s)$, hence, ranks being integers, at most $k_0=\lfloor312(\logt\mc G-s)\rfloor$.
As $\det G'=\pm\det G\ne0$, \cref{lem:diagonal} gives $w\colon\D s\to k$ with all $w_i\ne0$ and
$\rk(G'-\operatorname{diag}(w))\le4k_0$. The matrix $P_0$ with $(P_0)_{ij}=w_i\ind{j=\sigma(i)}$ is
monomial, and $(G-P_0)_{i,\sigma(j)}=(G'-\operatorname{diag}(w))_{ij}$, so $G-P_0$ is
$G'-\operatorname{diag}(w)$ with permuted columns and $\rk(G-P_0)\le4k_0\le1560(\logt\mc G-s)$.

Step 2: an invertible block of size $r$. The rows of $A$ span a space of dimension $r$, so there
are $r$ linearly independent rows $R\subseteq\D n$, and $A_{R,\D n}$ has $r$ linearly independent
columns $S\subseteq\D n$. Then $\mnr ARS\ne0$ and $G=A_{R,S}\in\Mat rk$ is invertible.

Step 3: part (a). For strictly increasing $e_1,e_2\colon\D s\to\D n$ and
$B=(A_{e_1(i),e_2(j)})_{i,j}$, the increasing enumeration of $e_1(I)$ is $e_1$ composed with that of
$I$, so $\mnr BIJ=\mnr A{e_1(I)}{e_2(J)}$ for all $I,J\subseteq\D s$, and the injective map
$(I,J)\mapsto(e_1(I),e_2(J))$ gives $\mc B\le\mc A$. With $B=G$ and Step 1, $2^r\le\mc G\le\mc A$.

Step 4: part (b). Let $P_0$ be the matrix of Step 1 for $G$; as $1\le\mc G\le\mc A$,
$\rk(G-P_0)\le1560(\logt\mc A-r)$. Write $(P_0)_{ab}=w^0_a\ind{b=\sigma_0(a)}$ with
$\sigma_0\in\Sym{\D r}$ and $w^0_a\ne0$ (Step 5 shows that every monomial matrix has this form).
The bijection $e_R(a)\mapsto e_S(\sigma_0(a))$ from $R$ to $S$ extends to a permutation $\sigma$ of
$\D n$ mapping $\D n\setminus R$ onto $\D n\setminus S$. Put $w_i=w^0_{e_R^{-1}(i)}$ for $i\in R$,
$w_i=1$ otherwise, and $P_{ij}=w_i\ind{j=\sigma(i)}$. Then $P$ is monomial and $(A-P)_{R,S}=G-P_0$,
since $e_S$ is injective. Splitting the rows of $Y\in\Mat nk$ into $R$ and $\D n\setminus R$ and
the columns of $Y_{R,\D n}$ into $S$ and $\D n\setminus S$, subadditivity of rank and the bound of a
rank by the number of rows or columns give
$\rk Y\le\rk Y_{R,S}+\card{\D n\setminus R}+\card{\D n\setminus S}$. For $Y=A-P$ this is
$\rk(A-P)\le1560(\logt\mc A-r)+2(n-r)$.

Step 5: part (c). Let $P\in\Mat nk$ be monomial and let $\sigma(i)$ be the column of the nonzero
entry of row $i$. If $\sigma(i)=\sigma(i')$, that column has nonzero entries in rows $i$ and $i'$,
so $i=i'$; thus $\sigma\in\Sym{\D n}$, $P_{ij}=w_i\ind{j=\sigma(i)}$ with $w_i\ne0$,
$\det P=\pm\prod_iw_i\ne0$ and $\rk P=n$. If $\rk(A-P)\le b$, subadditivity gives
$n=\rk P\le\rk A+\rk(A-P)\le r+b$.

Let $\mnr AIJ\ne0$, so that $\card I=\card J=\rk A_{I,J}$, and put $J'=\sigma^{-1}(J)$. For
$i\in I\setminus J'$ and $j\in J$ we have $P_{ij}=0$, so the rows of $A_{I\setminus J',J}$ are
rows of $(A-P)_{\D n,J}$ and have rank at most $b$, while $\rk A_{I\cap J',J}\le\card{I\cap J'}$.
The row space of $A_{I,J}$ is the sum of these two row spaces, so $\card I\le b+\card{I\cap J'}$,
that is $\card{I\setminus J'}\le b$. As $\card{J'}=\card I$, also $\card{J'\setminus I}\le b$, and
$\card{I\sd J'}\le\min(2b,n)$. The map $(I,J)\mapsto(I,I\sd\sigma^{-1}(J))$ is injective, since
$I\sd(I\sd\sigma^{-1}(J))=\sigma^{-1}(J)$, and sends the pairs with nonzero minor into the
$2^n\sum_{j=0}^{\min(2b,n)}\binom nj$ pairs $(I,T)$ with $\card T\le\min(2b,n)$. For the second
bound, $\card{I\setminus J'}=\card{J'\setminus I}=j$ with $j\le b$ and $2j\le n$, and the pair
$(I,J')$ is determined by $I\sd J'$, a set of size $2j$, by $I\setminus J'$, a subset of it of
size $j$, and by $I\cap J'$, a subset of the complement of $I\sd J'$; there are
$\binom n{2j}\binom{2j}j2^{n-2j}$ such pairs, and $(I,J)\mapsto(I,J')$ is injective.
\end{proof}

\subsection{Graph height}\label{sec:minors-height}

\begin{definition}\label{def:height}
Let $K$ be a number field of degree $d=[K:\Q]$, with ring of integers $\Ok K$, and let $\Emb K$
be the set of all ring homomorphisms $K\to\C$; both members of a pair of complex conjugate
embeddings belong to it. The set $\Fpl K$ of \emph{finite places} of $K$ consists of the absolute
values $\abs{\cdot}_{\mathfrak p}$, one for each nonzero prime ideal $\mathfrak p$ of $\Ok K$,
given by $\abs x_{\mathfrak p}=N(\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(x)}$ for
$x\ne0$ and $\abs0_{\mathfrak p}=0$, where $N(\mathfrak p)=\card{\Ok K/\mathfrak p}$. Let
$n\in\N$ and $A\in\Mat nK$. For $v\in\Fpl K$ put
\[
\Mv vA=\max_{I,J\subseteq\D n}v(\mnr AIJ),\qquad \hfin A=\fsum_{v\in\Fpl K}\log\Mv vA,
\]
the maximum running over all pairs of subsets, and for $X\in\Mat n\C$ put
$\lgr X=\log\re\det(I+X\adj X)$. The \emph{graph height} of $A$ is
\[
\hgt A=\frac1d\Bigl(\frac12\sum_{\sigma\in\Emb K}\lgr{A^\sigma}+\hfin A\Bigr),
\]
and the \emph{height defect} of $A$ is $\dfc A=(n-\rk A)+(\hgt A-a\rk A)$.
\end{definition}
% Lean: Statements.graphHeight (B0034/Statements/Main.lean), maxMinorAbs, finiteHeight (B0092/Rigidity/Integral.lean), Statements.NearMinimalHeight (B0092/Statements/Main.lean)

\begin{proof}[Proof of \cref{thm:height}]
Let $\mathcal P$ be the set of pairs $(I,J)$ of subsets of $\D n$ with $\mnr AIJ\ne0$, write
$\Delta_p=\mnr AIJ$ for $p=(I,J)$, and let $m=\mc A=\card{\mathcal P}$; then $m\ge1$, since
$(\varnothing,\varnothing)\in\mathcal P$. The set $\Emb K$ has $d=[K:\Q]$ elements.

Step 1: one embedding. Let $\sigma\in\Emb K$. By the Cauchy--Binet formula,
$\det(I+X\adj X)=\sum_{I,J\subseteq\D n}\abs{\mnr XIJ}^2$ for $X\in\Mat n\C$, and minors commute with
ring homomorphisms, so
\[
\re\det\bigl(I+(A^\sigma)\adj A^\sigma\bigr)=\sum_{p\in\mathcal P}\abs{\sigma(\Delta_p)}^2 ,
\]
the omitted minors being $0$. Thus $\frac12\lgr{A^\sigma}$ is the logarithm of the Euclidean norm of
the vector $(\sigma(\mnr AIJ))_{I,J}$, and $\hgt A$ is the height of the vector of all minors of
$A$, whose coordinate at $(\varnothing,\varnothing)$ is $1$, with the Euclidean norm at the
archimedean places and the maximum at the finite places. Concavity of $\log$ on $(0,\infty)$, applied
to the $m$ positive numbers $\abs{\sigma(\Delta_p)}^2$ with weights $1/m$, gives
\[
\log m+\frac2m\sum_{p\in\mathcal P}\log\abs{\sigma(\Delta_p)}\le\lgr{A^\sigma}.
\]

Step 2: the finite places. Let $v\in\Fpl K$. For $p\in\mathcal P$, $0<v(\Delta_p)\le\Mv vA$. Only
finitely many $v$ have $v(\Delta_p)\ne1$ for some $p\in\mathcal P$, and for the other $v$ every
minor has value $1$ or $0$ and $\Mv vA=1$; so all the finitely supported sums below are finite
sums over the same set of places, and
\[
\frac1m\sum_{p\in\mathcal P}\ \fsum_{v\in\Fpl K}\log v(\Delta_p)\le\fsum_{v\in\Fpl K}\log\Mv vA=\hfin A .
\]

Step 3: summation. By the product formula, written over all complex embeddings,
$\sum_\sigma\log\abs{\sigma(x)}+\fsum_v\log v(x)=0$ for $x\in K$, $x\ne0$. Summing Step 1 over the
$d$ embeddings and using it for each $\Delta_p$ and Step 2,
\[
d\log m\le\sum_\sigma\lgr{A^\sigma}+\frac2m\sum_{p\in\mathcal P}\ \fsum_v\log v(\Delta_p)
\le\sum_\sigma\lgr{A^\sigma}+2\hfin A=2d\,\hgt A ,
\]
so $\frac12\log\mc A\le\hgt A$.

Step 4: rank. By \cref{thm:minors}(a), $r\log2\le\log\mc A$, which is $a\,r\le\frac12\log\mc A$.
For the monomial $P$ of \cref{thm:minors}(b), Step 3 gives $\logt\mc A\le2\hgt A/\log2$ and
\[
\rk(A-P)\le1560(\logt\mc A-r)+2(n-r)\le1560\Bigl(\frac{2\hgt A}{\log2}-r\Bigr)+2(n-r). \qedhere
\]
\end{proof}

The first inequality of \cref{thm:height} holds for every vector.

\begin{proposition}\label{prop:vector-height}
Let $K$ be a number field of degree $d=[K:\Q]$, $\iota$ a finite nonempty set and
$x\colon\iota\to K$, and put
\[
h(x)=\frac1d\Bigl(\frac12\sum_{\sigma\in\Emb K}\log\sum_{i\in\iota}\abs{\sigma(x_i)}^2
+\fsum_{v\in\Fpl K}\log\max_{i\in\iota}v(x_i)\Bigr).
\]
Then $\frac12\log\card{\{i\in\iota:x_i\ne0\}}\le h(x)$.
\end{proposition}
% Lean: vecHeight, vecHeight_eq_zero, log_card_div_two_le_vecHeight, cor_vecHeight (P0031/VecHeight.lean), prod_norm_embeddings, sum_log_embeddings_add_finsum_log (B0034/Height/Basic.lean)

\begin{proof}
If $x=0$, both sides are $0$, as $\log0=0$. Otherwise Steps 1 to 3 of the proof of
\cref{thm:height}, with the nonzero coordinates $x_i$ in place of the nonzero minors, $\max_iv(x_i)$
in place of $\Mv vA$ and the definition of $h(x)$ in place of the Cauchy--Binet formula, give
$d\log\card{\{i:x_i\ne0\}}\le2d\,h(x)$.
\end{proof}

\subsection{Asymptotic forms and block examples}

The asymptotic forms of \cref{thm:minors,thm:pairing} are as follows.

\begin{corollary}\label{cor:minimum-count}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $i\in\N$ let $k_i$ be a field, $d_i\in\N$ and $A_i\in\Mat{d_i}{k_i}$. There are monomial
  matrices $P_i\in\Mat{d_i}{k_i}$ with $\rk(A_i-P_i)=o(d_i)$ if and only if
  $d_i-\rk A_i=o(d_i)$ and $\logt\mc{A_i}-d_i=o(d_i)$.
\item For $i\in\N$ let $\alpha_i$, $d_i$, $M_i$, $b_i$ and $c_i$ be as $\alpha$, $n$, $M$, $b$ and $c$
  in \cref{thm:pairing}. Then $\logt\nb{M_i}-d_i=o(d_i)$ if and only if there are
  $\sigma_i\in\Sym{\D{d_i}}$ and real numbers $D_i$ with $D_i=o(d_i)$ and
  $\abs{r_{M_i}(b_i(I)\cup c_i(\sigma_i(J)))-\card{I\cup J}}\le D_i$ for all $i\in\N$ and
  $I,J\subseteq\D{d_i}$.
\end{enumerate}
\end{corollary}
% Lean: logb_two_pow, logb_sum_choose_le, isLittleO_logb_sum_choose, cor_near_monomial_iff (P0031/Minors.lean), sum_pairs_le, cor_bases_growth_iff (P0031/Growth.lean), thm_minors, thm_pairing (P0031/Theorems.lean), cor_rank_distance, ncard_isBase_le_of_rank_le (P0031/Matroid.lean), minorCount_pos (B0034/Basic/Minor.lean)

\begin{proof}
For $d,m\in\N$ and $0<t\le1$ the binomial theorem gives
$t^m\sum_{j\le\min(m,d)}\binom dj\le\sum_{j\le d}\binom djt^j=(1+t)^d$, so
\[
0\le\logt\sum_{j=0}^{\min(m,d)}\binom dj\le d\logt(1+t)-m\logt t .\tag{$*$}
\]
If $m_i=o(d_i)$, then $\logt\sum_{j\le\min(m_i,d_i)}\binom{d_i}j=o(d_i)$: for $c>0$ take
$t=\min(1,\frac c2\log2)$, so that $\logt(1+t)\le t/\log2\le c/2$, and use
$m_i(2-2\logt t)\le cd_i$ for large $i$.

(a) Suppose $P_i$ exist and put $b_i=\rk(A_i-P_i)$ and $r_i=\rk A_i$. By \cref{thm:minors}(c)
with $b=b_i$, $0\le d_i-r_i\le b_i$ and
$\logt\mc{A_i}\le d_i+\logt\sum_{j\le\min(2b_i,d_i)}\binom{d_i}j$, and by \cref{thm:minors}(a)
$\logt\mc{A_i}\ge r_i\ge d_i-b_i$; both conditions follow. Conversely, \cref{thm:minors}(b) gives
monomial $P_i$ with $\rk(A_i-P_i)\le1560(\logt\mc{A_i}-d_i)+1562(d_i-r_i)$.

(b) If $\logt\nb{M_i}-d_i=o(d_i)$, take $\sigma_i$ from \cref{cor:matroid-distance}(a) and
$D_i=312(\logt\nb{M_i}-d_i)$. Conversely, $D_i\ge0$ by the case $I=J=\varnothing$, and since ranks
are integers the hypothesis of \cref{cor:matroid-distance}(b) holds with $k_i=\lfloor D_i\rfloor$.
As $\binom{2j}j2^{d-2j}\le2^{2j}2^{d-2j}=2^d$, it gives
$\nb{M_i}\le2^{d_i}\sum_{j\le\min(2k_i,d_i)}\binom{d_i}j$. Thus
$0\le\logt\nb{M_i}-d_i\le\logt\sum_{j\le\min(2k_i,d_i)}\binom{d_i}j$, the first inequality by
\cref{thm:pairing}, and the right side is $o(d_i)$ by $(*)$, since $2k_i\le2D_i$.
\end{proof}

\begin{proposition}\label{prop:shear}
Let $K$ be a field and $t,n\in\N$ with $2t\le n$, and let $S\in\Mat nK$ have the entries
$S_{ii}=1$ for $i\in\D n$, $S_{i,i+1}=1$ for even $i<2t$, and $0$ otherwise, so that $S$ is the
direct sum of $t$ copies of $\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ and the
identity matrix of size $n-2t$. Then $\mc S=5^t2^{n-2t}$, the monomial matrix $I$ satisfies
$\rk(S-I)=t$, and $\rk(S-P)\ge t$ for every monomial matrix $P\in\Mat nK$.
\end{proposition}
% Lean: shear, isMonomial_one, rank_shear_sub_one_le, shear_apply_row, le_rank_shear_sub, cor_shear_rank_distance (P0031/Shear.lean), mask, maskCount, rank_mask, rank_mask_le_left, rank_mask_le_right, minorCount_eq_maskCount, maskCount_submatrix, rank_fromBlocks_zero, maskCount_fromBlocks, minorCount_of_submatrix_eq, shear_succ_submatrix, shear_double_submatrix, minorCount_one_one, minorCount_shear_one_two, minorCount_shear_double, minorCount_shear_add, cor_shear_minorCount (P0031/Count.lean), cor_monomial_iff (P0031/Minors.lean), thm_minors (P0031/Theorems.lean), exists_perm_of_isMonomial (B0034/Basic/Monomial.lean), minor_eq_det, minor_eq_zero_of_card_ne (B0034/Basic/Minor.lean)

\begin{proof}
By \cref{lem:cuts}(c), $\mnr AIJ\ne0$ if and only if $\card I=\card J$ and $\rk A_{I,J}=\card I$.
For a block diagonal matrix $C=\operatorname{diag}(A,B)$ with square blocks, the submatrix of $C$
on a row set and a column set is block diagonal with the corresponding submatrices of $A$ and $B$,
and its rank is the sum of their ranks, each at most the number of its rows and of its columns.
Hence $C_{I,J}$ has rank $\card I=\card J$ if and only if each of the two parts of $(I,J)$ has this
property, and $\mc C=\mc A\,\mc B$. The identity matrix of size $1$ has $2$ nonzero minors. The
matrix $T=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ has determinant $1$, and
of the six pairs $(I,J)$ with $\card I=\card J$ only $(\{1\},\{0\})$ gives a zero minor, the entry
$0$; so $\mc T=5$, and induction on $t$ and on $n-2t$ gives
$\mc S=5^t2^{n-2t}$.

The matrix $S-I$ vanishes outside the $t$ rows $2s$, $s<t$, so $\rk(S-I)\le t$. Let $P$ be
monomial, with $P_{ij}\ne0$ exactly for $j=\pi(i)$, where $\pi\in\Sym{\D n}$. We show that the rows
$2s$, $s<t$, of $S-P$ are linearly independent. Let $g_s\in K$, not all $0$, with
$\sum_{s<t}g_s(S-P)_{2s,*}=0$, and let $Z=\{s<t:g_s\ne0\}$. For $s\in Z$ and $\beta\in\{0,1\}$ the
column $c=2s+\beta$ meets the row $2s'$ of $S$ in a nonzero entry exactly for $s'=s$, so the
coefficient $g_s$ must be cancelled by $P$: some $s'\in Z$ has $\pi(2s')=2s+\beta$. The resulting
map $Z\times\{0,1\}\to Z$, $(s,\beta)\mapsto s'$, is injective, because $\pi(2s')$ determines
$2s+\beta$. This contradicts $\card Z>0$. Hence $\rk(S-P)\ge t$, and with $P=I$ we get
$\rk(S-I)=t$.
\end{proof}

The next two propositions concern the constants of \cref{thm:minors}(b).

\begin{proposition}\label{prop:unit-block}
Let $K$ be a field, $r,s\in\N$, $n=r+s$, and let $A\in\Mat nK$ be the direct sum of the identity
matrix of size $r$ and the zero matrix of size $s$. Then $\mc A=2^r$, $\rk A=r$, and
$\rk(A-P)\ge s$ for every monomial matrix $P\in\Mat nK$.
\end{proposition}
% Lean: unitBlock, unitBlock_submatrix, minorCount_zero, minorCount_unitBlock, rank_unitBlock, le_rank_unitBlock_sub, cor_unit_block (P0031/Bounds.lean), maskCount_fromBlocks, minorCount_of_submatrix_eq, minorCount_eq_maskCount (P0031/Count.lean), cor_monomial_iff (P0031/Minors.lean), rank_of_isMonomial (B0034/Basic/Monomial.lean), rank_sub_le (B0034/Basic/Rank.lean)

\begin{proof}
The zero matrix has only the empty nonzero minor and the identity matrix of size $r$ has $2^r$, so
the product rule of the proof of \cref{prop:shear} gives $\mc A=2^r$; clearly $\rk A=r$. A monomial
$P$ has rank $n$ (Step 5 of the proof of \cref{thm:minors}), so
$n=\rk P\le\rk(A-P)+\rk A=\rk(A-P)+r$.
\end{proof}

\begin{proposition}\label{prop:ternary}
Let $\mathbb F_3=\Z/3\Z$ and
$B=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)\in\Mat2{\mathbb F_3}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mc B=6$, and $B-P$ is invertible for every monomial matrix $P\in\Mat2{\mathbb F_3}$.
\item The direct sum $A\in\Mat4{\mathbb F_3}$ of $B$ and the identity matrix of size $2$ is
  invertible, $\mc A=24$, $\rk(A-P)\ge2$ for every monomial matrix $P\in\Mat4{\mathbb F_3}$, and
  $\rk(A-I)=2$.
\item If $C\in\R$ is such that for every $n\in\N$ and every invertible $A\in\Mat n{\mathbb F_3}$
  there is a monomial matrix $P\in\Mat n{\mathbb F_3}$ with $\rk(A-P)\le C(\logt\mc A-n)$, then
  $C\ge2/\logt(3/2)$.
\end{enumerate}
\end{proposition}
% Lean: ternaryB, ternaryA, det_ternaryB, ternaryB_ne_zero, minor_ternaryB_ne_zero_iff, minorCount_ternaryB, isUnit_ternaryB_sub, ternaryA_submatrix, isUnit_ternaryA, minorCount_ternaryA, le_rank_ternaryA_sub, rank_ternaryA_sub_one, cor_ternary, ternary_constant_le (P0031/Ternary.lean), maskCount_fromBlocks, minorCount_of_submatrix_eq, rank_fromBlocks_zero, minorCount_one_one (P0031/Count.lean), exists_perm_of_isMonomial, rank_of_isMonomial (B0034/Basic/Monomial.lean)

\begin{proof}
(a) All entries of $B$ are nonzero and $\det B=-2=1$, so the six pairs $(I,J)$ with
$\card I=\card J$ give nonzero minors. A monomial $P\in\Mat2{\mathbb F_3}$ is diagonal or
antidiagonal with entries $p,p'\in\{1,-1\}$, and $\det(B-P)$ is $(1-p)(-1-p')-1$ or
$-1-(1-p)(1-p')$; in each of the eight cases it is $1$ or $-1$.

(b) $A$ is invertible as a direct sum of invertible matrices, and by the product rule of the proof
of \cref{prop:shear}, $\mc A=6\cdot4=24$. As $A-I$ is the direct sum of $B-I$, which is invertible
by (a), and a zero matrix, $\rk(A-I)=2$. Let $P$ be monomial, with $P_{ij}\ne0$ exactly for
$j=\pi(i)$. If $\pi$ maps $\{0,1\}$ onto itself, the rows $0,1$ of $A-P$ restricted to the columns
$0,1$ form $B-P'$ for a monomial $P'$, invertible by (a). If $\pi(0),\pi(1)\ge2$, they form $B$.
Otherwise one of the rows, $i$, has $\pi(i)\le1$ and the other, $i'$, has $\pi(i')\ge2$; then row
$i'$ of $A-P$ is nonzero in column $\pi(i')$, where row $i$ vanishes, and row $i$ is nonzero,
since it agrees with row $i$ of $B$ in one of the columns $0,1$. In all cases the rows $0,1$ of $A-P$
are linearly independent.

(c) Take $n=2$ and $A=B$: by (a), $\rk(B-P)=2$ for every monomial $P$, so
$2\le C(\logt6-2)=C\logt(3/2)$.
\end{proof}

\section{Integral perturbations and polar factors}\label{sec:residual}

This section collects the tools for the proof of \cref{thm:rigidity} in \cref{sec:rigidity}. For a
matrix $A$ over a number field, the finite part $\hfin A$ of the graph height does not increase
under integral perturbations (\cref{lem:integral}). At every complex embedding $\sigma$ the matrix
$A^\sigma$ is split into its polar factor and a residual, and the eigenvalues of the Gram matrices
$(A^\sigma)\adj A^\sigma$, the residuals and the finite height are bounded by $\hgt A-a\rk A$, the
second summand of the height defect $\dfc A$ (\cref{prop:defect}).

\subsection{Integral perturbations}\label{sec:residual-integral}

\begin{lemma}\label{lem:integral}
Let $K$ be a number field, let $n\in\N$ and let $A\in\Mat nK$.
\begin{enumerate}[label=(\alph*)]
\item $\Mv vA\ge1$ for every $v\in\Fpl K$, there is a finite set $T\subseteq\Fpl K$ with
$\Mv vA=1$ for every $v\in\Fpl K\setminus T$, and $\hfin A\ge0$.
\item If $Q\in\Mat nK$ has all its entries in $\Ok K$, then $\hfin{A+Q}\le\hfin A$.
\end{enumerate}
\end{lemma}
% Lean: abv_minor_le_maxMinorAbs, one_le_maxMinorAbs, abv_det_submatrix_le, abv_det_add_single_le, maxMinorAbs_add_single_le, maxMinorAbs_add_le, maxMinorAbs_eq_one_of_not_mem, finite_support_log_maxMinorAbs, finiteHeight_nonneg, abv_le_one_of_isIntegral, finiteHeight_add_le (B0092/Rigidity/Integral.lean)

\begin{proof}
Every $v\in\Fpl K$ is multiplicative, satisfies $v(x+y)\le\max(v(x),v(y))$ and $v(-x)=v(x)$, and
has $v(x)\le1$ for $x\in\Ok K$.

(a) The empty minor gives $\Mv vA\ge v(1)=1$. Each of the finitely many nonzero minors of $A$ has
$v$-value $1$ for all $v$ outside a finite set; let $T$ be the union of these sets. For $v\notin T$
every minor has $v$-value $0$ or $1$, so $\Mv vA=1$. Hence $v\mapsto\log\Mv vA$ is nonnegative with
finite support, and $\hfin A\ge0$.

(b) Fix $v$, let $X\in\Mat nK$, $i,j\in\D n$ and $c\in K$ with $v(c)\le1$, and let $E_{ij}$ be the
matrix unit. A minor of $X+cE_{ij}$ at a pair of unequal sizes is $0$, and at a pair $(I,J)$ with
$i\notin I$ or $j\notin J$ it equals the minor of $X$. Otherwise the determinant is linear in the row
of $i$, and expansion gives $\mnr{X+cE_{ij}}IJ=\mnr XIJ\pm c\,\mnr X{I\setminus\{i\}}{J\setminus\{j\}}$.
In every case the $v$-value is at most $\max(\Mv vX,v(c)\Mv vX)=\Mv vX$, so
$\Mv v{X+cE_{ij}}\le\Mv vX$. Adding the terms $Q_{ij}E_{ij}$ of $Q$ one at a time gives
$\Mv v{A+Q}\le\Mv vA$ at every $v$. Both functions $v\mapsto\log\Mv v{A+Q}$ and $v\mapsto\log\Mv vA$
have finite support by (a), so the finitely supported sums compare termwise.
\end{proof}

\subsection{Polar factors and the height defect}\label{sec:residual-defect}

\begin{proposition}\label{prop:defect}
Let $n\in\N$. For every $X\in\Mat n\C$ fix $V_X\in\Un n$ and $\mu^X\colon\D n\to\R$ with
$\mu^X_j\ge0$ for every $j$ and $X\adj X=V_X\operatorname{diag}(\mu^X)V_X\adj$, which exist by the
spectral theorem, put $S_X=\{j\in\D n:\mu^X_j\ne0\}$, and call
\[
U_X=X\,V_X\operatorname{diag}(\beta^X)V_X\adj,\qquad\beta^X_j=\begin{cases}1/\sqrt{\mu^X_j},&j\in S_X,\\
0,&j\notin S_X,\end{cases}
\]
the \emph{polar factor} of $X$ and $X-U_X$ its \emph{residual}. Let $K$ be a number field of degree
$d$. For $z\colon\Emb K\to\C$ put $q(z)=\frac1d\sum_{\sigma\in\Emb K}\abs{z_\sigma}^2$, and for $x\in K$
let $\bar x=(\sigma(x))_{\sigma\in\Emb K}$. Let $A\in\Mat nK$, put $r=\rk A$ and
$\Delta=\hgt A-a\,r$, for $\sigma\in\Emb K$ write $\mu^\sigma=\mu^{A^\sigma}$, $S_\sigma=S_{A^\sigma}$ and
$U_\sigma=U_{A^\sigma}$, and call $u_{ij}=((U_\sigma)_{ij})_{\sigma\in\Emb K}$ for $i,j\in\D n$ the
\emph{polar entries} of $A$.
\begin{enumerate}[label=(\alph*)]
\item $\rk A^\sigma=r$ for every $\sigma\in\Emb K$.
\item $\displaystyle\hfin A+\sum_{\sigma\in\Emb K}\sum_{j\in S_\sigma}\Bigl(\log(1+\mu^\sigma_j)-
\log2-\frac12\log\mu^\sigma_j\Bigr)\le2d\Delta$.
\item $\hfin A\le2d\Delta$ and $\Delta\ge0$.
\item $\displaystyle\sum_{\sigma\in\Emb K}\lgr{A^\sigma-U_\sigma}\le8d\Delta$.
\item For every $P\in\Mat nK$ with all entries in $\Ok K$,
\[
\hgt{A-P}\le8\Delta+\sum_{i,j\in\D n}q\bigl(u_{ij}-\overline{P_{ij}}\bigr).
\]
\item $\sum_jq(u_{ij})\le1$ for every $i$, $\sum_iq(u_{ij})\le1$ for every $j$, and
$\sum_{i,j}q(u_{ij})=r$.
\item For every $X\in\Mat n\C$, with $V=V_X$ and $\mu=\mu^X$: $\card{S_X}=\rk X$,
$U_X\adj U_X=V\operatorname{diag}(\ind{j\in S_X})_jV\adj$, and
$(X-U_X)\adj(X-U_X)=V\operatorname{diag}(\rho^X)V\adj$ with $\rho^X_j=(\sqrt{\mu_j}-1)^2$ for
$j\in S_X$ and $\rho^X_j=0$ otherwise.
\end{enumerate}
\end{proposition}

The bound (b) controls the eigenvalues of the Gram matrices at all embeddings by $\Delta$; (d)
and (e) are its two uses in \cref{sec:rigidity}.

\begin{proof}
We first prove (g) and three facts on a single matrix. Fix $X\in\Mat n\C$ and write $V=V_X$,
$\mu=\mu^X$, $\beta=\beta^X$, $S=S_X$ and $U=U_X$; recall $V\adj V=VV\adj=I$, so that
$\det(I+c\,V\operatorname{diag}(\lambda)V\adj)=\prod_j(1+c\lambda_j)$ for real $c$ and $\lambda$.

(g) The rank of $X$ is that of $X\adj X$, hence that of $\operatorname{diag}(\mu)$, which is
$\card S$. As $\operatorname{diag}(\beta)$ is real, $U\adj U=V\operatorname{diag}(\beta_j^2\mu_j)V\adj$
with $\beta_j^2\mu_j=\ind{j\in S}$. Since $XVV\adj=X$, the residual is
$X-U=XV\operatorname{diag}(1-\beta)V\adj$, so $(X-U)\adj(X-U)=V\operatorname{diag}((1-\beta_j)^2\mu_j)
V\adj$, and $(1-\beta_j)^2\mu_j$ is $(\sqrt{\mu_j}-1)^2$ for $j\in S$ and $0$ otherwise.

First, by (g) and the determinant formula,
\begin{equation*}
\lgr X=\sum_{j\in S}\log(1+\mu_j),\qquad\lgr{X-U}=\sum_{j\in S}\log\bigl(1+(\sqrt{\mu_j}-1)^2\bigr).
\end{equation*}
Second, by the Cauchy--Binet formula $\re\det(I+X\adj X)=\sum_{I,J}\abs{\mnr XIJ}^2$, the sum running
over the pairs of subsets of $\D n$. For real $t>0$ this applied to $\sqrt t\,X$ gives, for
$\card I=\card S$,
$t^{\card S}\abs{\mnr XIJ}^2\le\prod_{j\in S}(1+t\mu_j)=t^{\card S}\prod_{j\in S}(t^{-1}+\mu_j)$,
and letting $t\to\infty$,
\begin{equation*}
\abs{\mnr XIJ}^2\le\prod_{j\in S}\mu_j\qquad(\card I=\card S).
\end{equation*}
Third, for real $\mu>0$ put $p(\mu)=\log(1+\mu)-\log2-\frac12\log\mu$ and $s=\sqrt\mu$. Then
$p(\mu)\ge0$, because $2s\le1+s^2$, and $\log(1+(s-1)^2)\le4p(\mu)$, because
\[
(1+s^2)^4-16s^4\bigl(1+(s-1)^2\bigr)=(s-1)^2\Bigl(s^6+s^3\bigl(2(s-\tfrac94)^2+\tfrac{15}8\bigr)
+7s^2+2s+1\Bigr)\ge0 .
\]
Fourth, for $X,Y\in\Mat n\C$ and $\fro Y^2=\sum_{i,j}\abs{Y_{ij}}^2$,
\begin{equation*}
\lgr{X+Y}\le2\lgr X+2\fro Y^2 .
\end{equation*}
Indeed, by the parallelogram identity $(X+Y)\adj(X+Y)+(X-Y)\adj(X-Y)=2X\adj X+2Y\adj Y$, and
$\det(I+M)$ does not decrease when a positive semidefinite matrix is added to the positive
semidefinite matrix $M$; for positive semidefinite $M$ and $N$, writing
$I+M+N=(I+M)^{1/2}(I+N')(I+M)^{1/2}$ with $N'=(I+M)^{-1/2}N(I+M)^{-1/2}$, whose trace is at most
$\operatorname{tr}N$, and using $1+t\le e^t$ at the eigenvalues of $N'$ gives
$\det(I+M+N)\le\det(I+M)\exp\operatorname{tr}N$; finally $\det(I+2X\adj X)\le\det(I+X\adj X)^2$
because $1+2\mu_j\le(1+\mu_j)^2$. With $M=2X\adj X$, $N=2Y\adj Y$ and
$\operatorname{tr}Y\adj Y=\fro Y^2$ this gives the fourth fact.

We now turn to $A$. The set $\Emb K$ has $d$ elements and, by \cref{def:height},
$d\,\hgt A=\frac12\sum_\sigma\lgr{A^\sigma}+\hfin A$.

(a) A nonzero minor of a matrix over a field has size at most its rank, and a matrix of rank $k$
has a nonzero minor of size $k$. As $\mnr{A^\sigma}IJ=\sigma(\mnr AIJ)$ and $\sigma$ is injective,
$A$ and $A^\sigma$ have the same nonzero minors, hence the same rank.

(b) Choose $I,J$ with $\card I=\card J=r$ and $x=\mnr AIJ\ne0$, and let $\sigma\in\Emb K$. By (g)
and (a), $\card{S_\sigma}=r$, so the second fact for $A^\sigma$ and $\mnr{A^\sigma}IJ=\sigma(x)$
give $2\log\abs{\sigma(x)}\le\sum_{j\in S_\sigma}\log\mu^\sigma_j$. Write $p^\sigma_j=p(\mu^\sigma_j)$ for
$j\in S_\sigma$. By the first fact,
\[
\lgr{A^\sigma}=r\log2+\frac12\sum_{j\in S_\sigma}\log\mu^\sigma_j+\sum_{j\in S_\sigma}p^\sigma_j .
\]
Since $v(x)\le\Mv vA$ for every $v$, and both functions of $v$ have finite support by
\cref{lem:integral}(a), $\fsum_v\log v(x)\le\hfin A$; with the product formula,
$\sum_\sigma\log\abs{\sigma(x)}=-\fsum_v\log v(x)\ge-\hfin A$. Summing over $\sigma$,
\[
2d\,\hgt A=\sum_\sigma\lgr{A^\sigma}+2\hfin A\ge d\,r\log2-\hfin A+\sum_\sigma\sum_{j\in S_\sigma}
p^\sigma_j+2\hfin A ,
\]
and $d\,r\log2=2d\,a\,r$, which is (b).

(c) Each $p^\sigma_j$ is nonnegative, so (b) gives $\hfin A\le2d\Delta$. As $\hfin A\ge0$ by
\cref{lem:integral}(a) and $d>0$, it follows that $\Delta\ge0$.

(d) By the first and the third fact, $\lgr{A^\sigma-U_\sigma}\le4\sum_{j\in S_\sigma}
p^\sigma_j$. Summing over $\sigma$ and using (b) and $\hfin A\ge0$ gives
$\sum_\sigma\lgr{A^\sigma-U_\sigma}\le4(2d\Delta-\hfin A)\le8d\Delta$.

(e) For every $\sigma$, $(A-P)^\sigma=(A^\sigma-U_\sigma)+(U_\sigma-P^\sigma)$, so by the fourth fact
$\lgr{(A-P)^\sigma}\le2\lgr{A^\sigma-U_\sigma}+2\fro{U_\sigma-P^\sigma}^2$. Rearranging entrywise,
$\sum_\sigma\fro{U_\sigma-P^\sigma}^2=d\sum_{i,j}q(u_{ij}-\overline{P_{ij}})$. Summing over $\sigma$ and
using the bound $\sum_\sigma\lgr{A^\sigma-U_\sigma}\le4(2d\Delta-\hfin A)$ of the proof of (d),
$\sum_\sigma\lgr{(A-P)^\sigma}\le8(2d\Delta-\hfin A)+2d\sum_{i,j}q(u_{ij}-\overline{P_{ij}})$. As $-P$
has entries in $\Ok K$, \cref{lem:integral}(b) gives $\hfin{A-P}\le\hfin A$, and $\hfin A\ge0$ by
\cref{lem:integral}(a). Hence
\[
d\,\hgt{A-P}=\frac12\sum_\sigma\lgr{(A-P)^\sigma}+\hfin{A-P}\le8d\Delta-3\hfin A+d\sum_{i,j}
q\bigl(u_{ij}-\overline{P_{ij}}\bigr),
\]
and we divide by $d$.

(f) Let $X\in\Mat n\C$, $U=U_X$ and $\Pi=V_X\operatorname{diag}(\ind{j\in S_X})_jV_X\adj$. By (g),
$U\adj U=\Pi$, and $U\Pi=U$ because $\beta^X_j=0$ for $j\notin S_X$; hence $UU\adj$ and $U\adj U$ are
Hermitian and idempotent. The diagonal entries of a Hermitian idempotent matrix $Q$ satisfy
$Q_{ii}=\sum_k\abs{Q_{ik}}^2\ge\abs{Q_{ii}}^2$, so they lie in $[0,1]$. Therefore
$\sum_j\abs{U_{ij}}^2=(UU\adj)_{ii}\le1$, $\sum_i\abs{U_{ij}}^2=(U\adj U)_{jj}\le1$, and
$\fro U^2=\operatorname{tr}\Pi=\card{S_X}=\rk X$. For $X=A^\sigma$, averaging over $\sigma$ and using
(a) gives (f), since $q(u_{ij})=d^{-1}\sum_\sigma\abs{(U_\sigma)_{ij}}^2$.
\end{proof}

\section{Arithmetic rigidity}\label{sec:rigidity}

This section proves \cref{thm:rigidity} and two consequences. The converse implication compares the
Gram determinants of $A$ and of $A-P$ directly. The forward implication combines the bounds of
\cref{prop:defect} with five facts: labels on the Boolean cube that detect integrality, labels
that control the residuals, a concentration estimate on the cube, a rounding by a character sum over the cube, and
a gap above the value $1$ of the mean square of the nonzero algebraic integers, which recognises roots
of unity. The concentration estimate and the character sum are used again for rational orthogonal
matrices in \cref{sec:lattice}.

Throughout the section $K$ is a number field of degree $d=[K:\Q]$, and $q$, $\bar x$, the polar
factors and the polar entries are as in \cref{prop:defect}. For $n\in\N$, $A\in\Mat nK$ and
$\sigma\in\Emb K$ we write $U_\sigma$ for the polar factor of $A^\sigma$, $R_\sigma=A^\sigma-U_\sigma$
for its residual and $u_{ij}$ for the polar entries of $A$.

The \emph{cube} is the set $\{0,1\}^{\D n}$. A point $x$ of the cube is also read as the vector
with entries $x_j\in\{0,1\}$ in any ring, so that $Ax$, $U_\sigma x$ and $\sum_jx_ju_{ij}$ are
defined; it is fixed by every $\sigma\in\Emb K$, and its entries are algebraic integers. For $x$ in
the cube, $i\in\D n$ and $b\in\{0,1\}$ let $x^{(i,b)}$ be the point that agrees with $x$ off $i$ and
has coordinate $b$ at $i$, and let $d_{\mathrm H}(x,x')=\card{\{j:x_j\ne x'_j\}}$ be the
Hamming distance. For real $t$ let $\lfloor t\rceil=\lfloor t+\frac12\rfloor$ and
$\langle t\rangle=\abs{t-\lfloor t\rceil}$, and for $\theta\in\R^n$ put
$\theta\cdot x=\sum_jx_j\theta_j$.

\begin{proposition}\label{prop:rigidity}
Let $K$ be a number field.
\begin{enumerate}[label=(\alph*)]
\item For every $n\in\N$ and $A\in\Mat nK$, $a\rk A\le\hgt A$ and $\dfc A\ge0$; and if
$\hgt A\le\eps n$ for a real $\eps$, then $\rk A\le2\eps n/\log2$.
\item Let $n\in\N$, $A\in\Mat nK$, let $P\in\Mat nK$ be a torsion monomial matrix, let $\eta>0$ be
real and let $m\in\N$ with $1+1/\eta\le m$. Then
\[
\hgt A\le\frac n2\log(2+\eta)+m\,\hgt{A-P}.
\]
\item For every real $\eps>0$ there is a real $\delta>0$ such that for every $n\in\N$ and every
$A\in\Mat nK$ with $\dfc A\le\delta n$ there is a torsion monomial matrix $P\in\Mat nK$ with
$\hgt{A-P}\le\eps n$ and $\rk(A-P)\le2\eps n/\log2$.
\item For every real $\eps>0$ there is a real $\delta>0$ such that for every $n\in\N$, every
$A\in\Mat nK$ and every torsion monomial matrix $P\in\Mat nK$ with $\hgt{A-P}\le\delta n$ we
have $\dfc A\le\eps n$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $r=\rk A$. By \cref{thm:minors}, $2^r\le\mc A$, and by \cref{thm:height},
$\frac12\log\mc A\le\hgt A$; hence $ar=\frac12\log2^r\le\hgt A$. Since $r\le n$, both summands of
$\dfc A=(n-r)+(\hgt A-ar)$ are nonnegative. If $\hgt A\le\eps n$, then $\frac{\log2}2r\le\eps n$.

(b) We use three facts on complex $n\times n$ matrices: $\re\det(I+X\adj X)\ge1$; the determinant
of $I+M$ does not decrease when a positive semidefinite matrix is added to the positive semidefinite
matrix $M$; and $\det(I+cM)\le\det(I+M)^m$ for positive semidefinite $M$ and $0\le c\le m$, because
$1+c\mu\le1+m\mu\le(1+\mu)^m$ at every eigenvalue $\mu\ge0$ of $M$.

We first show: if $Q,B\in\Mat n\C$ with $QQ\adj=I$, then
\[
\re\det\bigl(I+(Q+B)\adj(Q+B)\bigr)\le(2+\eta)^n\bigl(\re\det(I+B\adj B)\bigr)^m .
\]
Put $u=1/\eta$ and $E=Q-uB$. Since $\det(I+XY)=\det(I+YX)$, the left-hand side equals
$\det(I+(Q+B)(Q+B)\adj)$, which by the second fact is at most the determinant of
\[
I+(Q+B)(Q+B)\adj+\eta EE\adj=(2+\eta)I+(1+u)BB\adj=(2+\eta)\bigl(I+c\,BB\adj\bigr),\qquad
c=\frac{1+u}{2+\eta},
\]
where the cross terms cancel because $\eta u=1$, and $\eta u^2=u$ and $QQ\adj=I$. Since
$0\le c\le1+u\le m$, the third fact and $\det(I+BB\adj)=\det(I+B\adj B)$ give the claim.

Now let $\sigma\in\Emb K$. The matrix $Q=P^\sigma$ satisfies $QQ\adj=I$, because each row and each
column of $P$ has exactly one nonzero entry, a root of unity, whose images have absolute value $1$.
With $B=(A-P)^\sigma$ we have $A^\sigma=Q+B$, and taking logarithms, which is possible by the first
fact,
\[
\lgr{A^\sigma}\le n\log(2+\eta)+m\,\lgr{(A-P)^\sigma}.
\]
The nonzero entries of $P$ are roots of unity, hence roots of monic polynomials $X^k-1$ and
algebraic integers, so \cref{lem:integral}(b) applied to $A=(A-P)+P$ gives $\hfin A\le\hfin{A-P}$,
and $\hfin{A-P}\le m\,\hfin{A-P}$ because $m>1$ and $\hfin{A-P}\ge0$. Summing over the $d$ embeddings
and dividing by $d$ gives (b) by \cref{def:height}.

(c) We use five facts, in which $n>0$ and $A\in\Mat nK$ are arbitrary: labels for integrality (i),
labels for the residuals (ii), concentration on the cube (iii), rounding by a character sum (iv)
and the recognition of roots of unity (v).

(i) There are $N_0\in\N$ with $N_0\le\exp\hfin A$ and a map
$f_0\colon K^n\to\D{N_0}$ such that every entry of $A(y-y')$ lies in $\Ok K$ whenever all entries of
$y,y'\in K^n$ lie in $\Ok K$ and $f_0(y)=f_0(y')$. At each of the finitely many $v\in\Fpl K$ with
$\Mv vA>1$ (\cref{lem:integral}(a)) one labels by induction on the size: an entry $\alpha$ of largest
$v$-value is moved to the corner by permuting rows and columns, the first entry $w$ of the image of
$y$ divided by $\alpha$ has $v(w)\le1$ and is labelled by its class in $\Ok{K,\mathfrak p}/\mathfrak p^k\Ok{K,\mathfrak p}\simeq
\Ok K/\mathfrak p^k$, where $\mathfrak p$ is the prime of $v$, $\Ok{K,\mathfrak p}$ is the localisation of $\Ok K$ at
$\mathfrak p$ and $v(\alpha)=N(\mathfrak p)^k$, and
the Schur complement is labelled by induction; its minors times $\alpha$ are minors of $A$, so the
numbers of labels multiply to at most $\Mv vA$. The product over $v$ is at most $\exp\hfin A$, and an
element of $K$ whose value at every finite place is at most $1$ lies in $\Ok K$.

(ii) Let $0<t\le1$, $c=8\log(8/t^2)/t^2$, and let $R,V\in\Mat n\C$
and $\tau\colon\D n\to\R$ with $VV\adj=I$, $\tau_k\ge0$ and $R\adj R=V\operatorname{diag}(\tau)V\adj$.
There are $N\le\exp(c\sum_k\log(1+\tau_k))$ and a map $f$ from the cube to $\D N$ with
$\sum_i\abs{(R(x-x'))_i}^2\le17t^2n$ whenever $f(x)=f(x')$. Indeed, the real and imaginary parts of
$\sqrt{\tau_k}(V\adj x)_k$ for $\tau_k>t^2$ lie in an ellipsoid with semiaxes $\sqrt{\tau_kn}$; by
comparing the volume of disjoint balls of radius $t\sqrt n$ with that of an enlarged ellipsoid, a
maximal subset of these points at mutual distance at least $2t\sqrt n$ has at most
$\prod_{\tau_k>t^2}(\sqrt2(\sqrt{\tau_k}/t+1))^2\le\exp(c\sum_k\log(1+\tau_k))$ elements, the
last by the elementary inequality $\log(\sqrt2(\sqrt\tau/t+1))\le\frac c2\log(1+\tau)$ for $\tau>t^2$, and labelling
$x$ by a point of this subset at distance less than $2t\sqrt n$ gives the bound $16t^2n$ in these
coordinates and $t^2n$ in the others.

(iii) If $f$ is a real function on the cube with
$\abs{f(x^{(i,b)})-f(x)}\le1$ for all $x,i,b$, $\bar f$ is its mean and $t\ge0$, then
$\card{\{x:f(x)\le\bar f-t\}}\le2^n\exp(-2t^2/n)$. By induction on $n$, splitting off one coordinate
and using $\cosh s\le e^{s^2/2}$, $\sum_x\exp(\mu(f(x)-\bar f))\le2^n\exp(\mu^2n/8)$ for every real
$\mu$; take $\mu=-4t/n$.

(iv) Let $(\omega_l)_{l\in L}$ be a $\Z$-basis of $\Ok K$, put
$D=\card L$ and $b_l=\overline{\omega_l}$, a basis of $\C^{\Emb K}$, let $p_l(z)$ be the coordinates of
$z\in\C^{\Emb K}$ in this basis, $\rho(z)=\sum_l\lfloor\re p_l(z)\rceil\,\omega_l\in\Ok K$ and
$C_3=\sum_lq(b_l)$. There is a real $C>0$ with $\abs{p_l(z)}^2\le C^2q(z)$ for all $l$ and $z$, and if
$u_j,y\in\C^{\Emb K}$, $\lambda(x)\in\Ok K$ and a real $\eta$ satisfy $2\pi^2C^2\eta\le\frac12$ and
$2^{-n}\sum_xq(\sum_jx_ju_j-y-\overline{\lambda(x)})\le\eta$, then
$\sum_jq(u_j-\overline{\rho(u_j)})\le C_3D\cdot4\pi^2C^2\eta$. For fixed $l$ the real numbers
$\theta_j=\re p_l(u_j)$ satisfy $2^{-n}\sum_x(\theta\cdot x-\beta-k(x))^2\le C^2\eta$ with
$\beta=\re p_l(y)$ and the integers $k(x)=p_l(\overline{\lambda(x)})$. Comparing
$\sum_x\cos(2\pi(\theta\cdot x-\beta))\ge2^n(1-2\pi^2C^2\eta)$, which follows from
$\cos s\ge1-s^2/2$, with
$\abs{\sum_x\cos(2\pi(\theta\cdot x-\beta))}\le2^n\prod_j\abs{\cos\pi\theta_j}\le2^n\exp(-2\sum_j
\langle\theta_j\rangle^2)$, and using $\log(1-v)\ge-2v$ for $0\le v\le\frac12$, gives
$\sum_j\langle\theta_j\rangle^2\le2\pi^2C^2\eta$. The imaginary parts, scaled into
$[-\frac12,\frac12]$, are treated in the same way with $k=0$ and give
$\sum_j(\im p_l(u_j))^2\le2\pi^2C^2\eta$. Finally $q(\sum_le_lb_l)\le C_3\sum_l\abs{e_l}^2$ for
$e\in\C^L$, by the Cauchy--Schwarz inequality, and we apply it to $u_j-\overline{\rho(u_j)}=\sum_l
(p_l(u_j)-\lfloor\re p_l(u_j)\rceil)b_l$ and sum over $l$.

(v) A nonzero $x\in\Ok K$ has $q(\bar x)\ge1$, by the inequality of the
arithmetic and geometric means and $\abs{N_{K/\Q}(x)}\ge1$, and a root of unity $x$ has
$q(\bar x)=1$. There is a real $\gamma$ with $0<\gamma\le1$ such that every nonzero $x\in\Ok K$ with
$q(\bar x)<1+\gamma$ is a root of unity, because $K$ has only finitely many algebraic integers with
conjugates of bounded absolute value and an algebraic integer all of whose conjugates have absolute
value $1$ is a root of unity. Consequently, let $u_{ij}\in\C^{\Emb K}$ and $\rho_{ij}\in\Ok K$ for
$i,j\in\D n$ have row and column sums $\sum_jq(u_{ij})\le1$ and $\sum_iq(u_{ij})\le1$, and let
$G\subseteq\D n$ be such that $\sum_jq(u_{ij})\ge\frac12$ and
$\sum_jq(u_{ij}-\overline{\rho_{ij}})\le(\gamma/4)^2$ for $i\in G$. Then there is a torsion monomial
matrix $P\in\Mat nK$ with
\[
\sum_{i,j}q\bigl(u_{ij}-\overline{P_{ij}}\bigr)\le\sum_{i\in G}\sum_jq\bigl(u_{ij}-\overline{\rho_{ij}}
\bigr)+4\card{\D n\setminus G}.
\]
For $i\in G$ put $\tau=\gamma/4$ and $v_j=\overline{\rho_{ij}}$. Then
$q(v_j)\le(1+\tau)q(u_{ij})+(1+1/\tau)q(u_{ij}-v_j)$, and summing this inequality over $j$ and using
$\sum_jq(u_{ij}-v_j)\le\tau^2$ gives $\sum_jq(v_j)\le(1+\tau)^2<2$. So at most one $\rho_{ij}$ is
nonzero, and one is, since $\sum_jq(u_{ij})\ge\frac12>\tau^2$; it is a root of unity because
$(1+\tau)^2<1+\gamma$, and its column $j(i)$ has $q(u_{ij(i)})>\frac12$, since otherwise
$1\le q(v_{j(i)})\le\frac{1+\tau}2+\tau+\tau^2\le\frac{15}{16}$. The column sums make $i\mapsto j(i)$
injective on $G$; extending it to a permutation $\pi$ and putting $P_{i\pi(i)}=\rho_{ij(i)}$ for
$i\in G$ and $P_{i\pi(i)}=1$ otherwise gives $P$, a row outside $G$ costing at most
$2\sum_jq(u_{ij})+2\sum_jq(\overline{P_{ij}})\le4$.

Now let $\eps>0$. Choose $C$ as in (iv) and $\gamma$ as in (v), put $B=C_3D\cdot4\pi^2C^2$,
\[
\eta=\min\Bigl\{\frac1{4\pi^2C^2},\frac{(\gamma/4)^2}{B+1},\frac\eps{4(B+1)}\Bigr\}>0,
\]
so that $2\pi^2C^2\eta\le\frac12$, $B\eta\le(\gamma/4)^2$ and $B\eta\le\eps/4$, let
$t=\min(1,\eps\eta/544)$ and $c=8\log(8/t^2)/t^2\ge0$, and let
$\delta=\min\{\eps/72,(\eps\eta/32)^2/((1+4c)d)\}>0$.

Let $n\in\N$ and $A\in\Mat nK$ with $\dfc A\le\delta n$, and write $r=\rk A$ and
$\Delta=\hgt A-ar$. By \cref{prop:defect}(c), $\Delta\ge0$, so $n-r\le\delta n$ and $\Delta\le\delta n$.
If $n=0$, the empty matrix $P$ is a torsion monomial matrix, and \cref{prop:defect}(e) gives
$\hgt{A-P}\le8\Delta=0$. Let $n>0$.

We first construct a common translate. For $\sigma\in\Emb K$ let $f_\sigma$ be given by (ii) for $R_\sigma$,
$V_{A^\sigma}$ and $\tau=\rho^{A^\sigma}$, which is possible by \cref{prop:defect}(g); by the
determinant formula $\lgr{R_\sigma}=\sum_k\log(1+\tau_k)$. The map
$F(x)=(f_0(x),(f_\sigma(x))_\sigma)$ takes at most $e^M$ values, where
$M=\hfin A+c\sum_\sigma\lgr{R_\sigma}$, so some fibre $G_0$ of $F$ has $\card{G_0}\ge2^ne^{-M}$. For
each $x$ let $g(x)\in G_0$ be a point nearest to $x$ and $Z(x)=d_{\mathrm H}(x,g(x))$, with mean
$\bar Z$. Changing one coordinate of $x$ changes $Z$ by at most $1$, and $Z=0$ on $G_0$, so
$G_0\subseteq\{x:Z(x)\le\bar Z-\bar Z\}$, and (iii) gives $2^ne^{-M}\le2^n\exp(-2\bar Z^2/n)$, that is
$\bar Z\le\sqrt{nM/2}$. Fix $x_0\in G_0$ and put $y_i=((U_\sigma x_0)_i)_\sigma$ and
$\lambda_i(x)=(A(g(x)-x_0))_i$, which lies in $\Ok K$ by (i). Since $\sigma$ fixes the cube and
$A^\sigma=U_\sigma+R_\sigma$, the $\sigma$-coordinate of $\sum_jx_ju_{ij}-y_i-\overline{\lambda_i(x)}$
is $(U_\sigma(x-g(x)))_i-(R_\sigma(g(x)-x_0))_i$. By \cref{prop:defect}(g),
$\sum_i\abs{(U_\sigma w)_i}^2\le\sum_k\abs{w_k}^2$, which is $Z(x)$ for $w=x-g(x)$, and the residual
term has squared norm at most $17t^2n$ by (ii). With $\abs{a-b}^2\le2\abs a^2+2\abs b^2$, averaging
over $\sigma$ and over $x$ gives
\[
\sum_iE_i\le2\bar Z+34t^2n\le2\sqrt{nM/2}+34t^2n,\qquad
E_i=\frac1{2^n}\sum_xq\Bigl(\sum_jx_ju_{ij}-y_i-\overline{\lambda_i(x)}\Bigr).
\]
By \cref{prop:defect}(c),(d), $M\le(2+8c)d\,\delta n$, so $nM/2\le(n\eps\eta/32)^2$, and with
$34t^2\le\eps\eta/16$ we get $\sum_iE_i\le n\eps\eta/8$.

We now round the rows. Let $r_i=\sum_jq(u_{ij})$; by \cref{prop:defect}(f), $r_i\le1$, the column sums are at
most $1$ and $\sum_ir_i=r$. Let $G=\{i:E_i\le\eta,\ r_i\ge\frac12\}$ and $\rho_{ij}=\rho(u_{ij})$. For
$i$ with $E_i\le\eta$, (iv) gives $\sum_jq(u_{ij}-\overline{\rho_{ij}})\le B\eta\le(\gamma/4)^2$, so (v)
gives a torsion monomial matrix $P$ with
$\sum_{i,j}q(u_{ij}-\overline{P_{ij}})\le nB\eta+4\card{\D n\setminus G}$. At most $n\eps/8$ rows have
$E_i>\eta$, and at most $2(n-r)\le2\delta n$ rows have $r_i<\frac12$, since $\sum_i(1-r_i)=n-r$. The
entries of $P$ are algebraic integers, and \cref{prop:defect}(e) gives
\[
\hgt{A-P}\le8\delta n+nB\eta+4\Bigl(\frac{n\eps}8+2\delta n\Bigr)
=16\delta n+nB\eta+\frac{n\eps}2\le\eps n ,
\]
using $\delta\le\eps/72$ and $B\eta\le\eps/4$. In both cases the rank bound follows from (a).

(d) Let $\eps>0$, $m=\lceil1+1/\eps\rceil$, $C'=2/\log2+1+m$ and $\delta=\eps/(2C')$. Let $A$ and $P$
be as in (d) with $\hgt{A-P}\le\delta n$, and $r=\rk A$. By (b) with $\eta=\eps$ and
$\log(2+\eps)-\log2\le\eps/2$, $\hgt A\le an+n\eps/4+m\,\hgt{A-P}$. By (a) for $A-P$,
$\hgt{A-P}\ge0$ and $\rk(A-P)\le(2/\log2)\hgt{A-P}$, and by \cref{thm:minors} with $b=\rk(A-P)$,
$n\le r+\rk(A-P)$. Therefore
\[
\dfc A\le(1+a)(n-r)+\frac{n\eps}4+m\,\hgt{A-P}\le C'\hgt{A-P}+\frac{n\eps}4\le\frac34\eps n ,
\]
since $(1+a)\rk(A-P)\le(2/\log2+1)\hgt{A-P}$, as $a\cdot2/\log2=1$, and
$C'\hgt{A-P}\le C'\delta n=\eps n/2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rigidity}]
Let $\delta_1$ and $\delta_2$ be given by \cref{prop:rigidity}(c) and (d) for $\eps$. Then
$\delta=\min(\delta_1,\delta_2)$ has the three properties of \cref{thm:rigidity}, by
\cref{prop:rigidity}(a), (c) and (d).
\end{proof}
% Lean: near_minimal_height (B0092/Rigidity/Main.lean), R0212 (B0092/Verify.lean), Statements.NearMinimalHeight (B0092/Statements/Main.lean)

\begin{corollary}\label{cor:torsion-equality}
Let $K$ be a number field.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $n\in\N$ and $A\in\Mat nK$. Then $\dfc A=0$ if and only if $A$ is a torsion monomial
  matrix, if and only if $\rk A=n$ and $\hgt A=an$.
\item For $k\in\N$ let $d_k\in\N$ and $A_k\in\Mat{d_k}K$. Then for every $\eps>0$ we have
  $\dfc{A_k}\le\eps d_k$ for all large $k$ if and only if for every $\eps>0$, for all large $k$,
  there is a torsion monomial matrix $P\in\Mat{d_k}K$ with $\hgt{A_k-P}\le\eps d_k$ and
  $\rk(A_k-P)\le\eps d_k$.
\end{enumerate}
\end{corollary}
% Lean: cor_theta_eq_zero_iff, cor_theta_eq_zero_iff_rank_height, cor_torsion_monomial_iff, cor_theta_sequence_iff, matrix_eq_zero_of_rank_eq_zero, le_zero_of_forall_le_mul, maxMinorAbs_zero, finiteHeight_eq_zero_of_isIntegral, graphHeight_zero (P0031Rigidity/Height.lean), thm_near_minimal_height (P0031Rigidity/Theorems.lean), theta_nonneg, log_two_div_two_mul_rank_le, graphHeight_eq (B0092/Rigidity/Converse.lean), one_le_maxMinorAbs, maxMinorAbs_add_le, abv_le_one_of_isIntegral (B0092/Rigidity/Integral.lean)

\begin{proof}
(a) The zero matrix has height $0$, since its only nonzero minor is the empty one and
$\lgr0=0$. If $\dfc A=0$, \cref{thm:rigidity}(b) with $\eps=\log2/(4(n+1))$ gives a torsion monomial
$P$ with $\rk(A-P)<1$, so $A=P$. If $A$ is torsion monomial, \cref{thm:rigidity}(c) with $P=A$ gives
$\dfc A\le\eps n$ for every $\eps>0$, so $\dfc A=0$. As both summands of $\dfc A$ are nonnegative
(\cref{prop:rigidity}(a)), $\dfc A=0$ if and only if $\rk A=n$ and $\hgt A=an$. (b) Apply
\cref{thm:rigidity}(b) with $\eps\log2/2$, which is at most $\eps$, in place of $\eps$ for the
forward implication and
\cref{thm:rigidity}(c) for the converse.
\end{proof}

The number $\delta$ of \cref{thm:rigidity} depends on the field, and this dependence cannot be
removed, already for matrices of size one.

\begin{proposition}\label{prop:no-uniform-modulus}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $K$ be a number field, $l\in\N$ with $l>0$, $x\in K$ with $x^l=2$, $n\in\N$ and
  $A=xI\in\Mat nK$. Then $\dfc A=\frac n2\log\bigl((1+2^{2/l})/2\bigr)$, and every torsion
  monomial matrix $P\in\Mat nK$ satisfies $\rk(A-P)=n$ and $\hgt{A-P}\ge an$.
\item For every real $\delta>0$ there are a number field $K$, an integer $l>0$ and $A\in\Mat1K$
  whose entry $x$ satisfies $x^l=2$, with $\dfc A\le\delta$ and $\hgt{A-P}\ge a$ for every torsion
  monomial matrix $P\in\Mat1K$.
\item It is not true that for every real $\eps>0$ there is a real $\delta>0$ such that for every
  number field $K$, every $n\in\N$ and every $A\in\Mat nK$ with $\dfc A\le\delta n$ there is a
  torsion monomial matrix $P\in\Mat nK$ with $\hgt{A-P}\le\eps n$.
\end{enumerate}
\end{proposition}
% Lean: isIntegral_of_pow_eq_two, norm_sq_embedding_of_pow_eq_two, graphHeight_of_pow_eq_two, rank_eq_one_of_apply_ne_zero, finiteHeight_eq_zero_of_isIntegral, cor_theta_of_pow_eq_two, log_two_div_two_le_graphHeight_sub, exists_numberField_pow_eq_two, cor_root_two_example, cor_no_uniform_modulus (P0031Rigidity/Height.lean), cor_scalar_root_two_family, cor_theta_smul_one_of_pow_eq_two, graphHeight_smul_one_of_pow_eq_two, rank_smul_one_of_pow_eq_two, rank_smul_one_sub_of_pow_eq_two, log_two_div_two_mul_le_graphHeight_smul_one_sub (P0031Rigidity/Scalar.lean), graphHeight_eq, log_two_div_two_mul_rank_le (B0092/Rigidity/Converse.lean)

\begin{proof}
(a) The element $x$ is a root of $X^l-2$, so it is an algebraic integer, and
$0\le\hfin A\le\hfin0=0$ by \cref{lem:integral} and the proof of \cref{cor:torsion-equality}(a). For every embedding $\sigma$,
$\abs{\sigma(x)}^2=2^{2/l}$ and $\det(I+(A^\sigma)\adj A^\sigma)=(1+2^{2/l})^n$, so
$\hgt A=\frac n2\log(1+2^{2/l})$; as $x\ne0$, $\rk A=n$ and $\dfc A=\hgt A-an$. Let $P$ be torsion
monomial, with $P_{ij}\ne0$ exactly for $j=\pi(i)$, $\pi\in\Sym{\D n}$, and let $(A-P)v=0$ with
$v_i\ne0$. Then $xv_k=P_{k\pi(k)}v_{\pi(k)}$ for every $k$, and along the cycle of $\pi$ through $i$, of
length $j$, we get $x^jv_i=\zeta v_i$ with $\zeta$ a product of roots of unity. So $x^{jk}=1$ for some
$k>0$ and $2^{jk}=x^{ljk}=1$, which is impossible. Hence $\rk(A-P)=n$ and $\hgt{A-P}\ge an$ by
\cref{prop:rigidity}(a).

(b) Let $l=\lceil1/\delta\rceil+1$, $x=2^{1/l}\in\R$ and $K=\Q(x)$, a number field. Bernoulli's inequality gives
$(1+4\delta)^l\ge1+4l\delta\ge4$, so $2^{2/l}\le1+4\delta$, and with $\log s\le s-1$ and (a) for $n=1$,
$\dfc A\le\frac12\bigl((1+2^{2/l})/2-1\bigr)\le\delta$.

(c) Otherwise take $\eps=(\log2)/4$, its $\delta$, and $K$, $A$ from (b) for this $\delta$; with $n=1$
we obtain a torsion monomial $P$ with $\hgt{A-P}\le(\log2)/4<a$, contrary to (b).
\end{proof}

\section{Rational orthogonal matrices and the lattice index}\label{sec:lattice}

This section proves \cref{thm:signed}. The argument is the rational and real analogue of the
forward implication of \cref{sec:rigidity}: the classes of the cube modulo the preimage lattice
$\lat A$ play the part of the labels, a concentration estimate on the cube, as in the proof of
\cref{prop:rigidity}, gives a common translate for the rows of $A$, and a character sum over the cube
rounds each row with small error to a vector of integers. Orthogonality then forces this vector to be
a signed coordinate vector, so that no recognition of roots of unity as in the proof of
\cref{prop:rigidity} is needed.

\begin{definition}\label{def:norms}
Let $n\in\N$. For $X\in\Mat n\C$ the squared Frobenius norm is
$\fro X^2=\sum_{i,j\in\D n}\abs{X_{ij}}^2$. The \emph{normalised Hilbert--Schmidt norm} of
$X\in\Mat n\R$ and of $X\in\Mat n\C$ is
\[
\hs X=\sqrt{\frac1n\sum_{i,j\in\D n}\abs{X_{ij}}^2}.
\]
\end{definition}
% Lean: frobeniusNormSq (B0092/Rigidity/Gram.lean), Statements.hsNorm, Statements.hsNormC (B0092/Statements/Main.lean)

\begin{definition}\label{def:lattice}
Let $n\in\N$ and $A\in\Mat n\Q$. The \emph{preimage lattice} of $A$ is the subgroup
$\lat A=\{x\in\Z^n:Ax\in\Z^n\}$ of $\Z^n$, where $\Z^n$ is viewed inside $\Q^n$, and
$\idx A\in\N$ is the index of $\lat A$ in $\Z^n$ if this index is finite and $0$ otherwise.
\end{definition}
% Lean: Statements.latticePreimage, Statements.OrthogonalNearSignedPerm (B0092/Statements/Main.lean)

We use the cube $\{0,1\}^{\D n}$, the points $x^{(i,b)}$, the Hamming distance $d_{\mathrm H}$, the
rounding $\lfloor t\rceil$, the distance $\langle t\rangle$ to the nearest integer and the products
$\theta\cdot x=\sum_j\theta_jx_j$ of \cref{sec:rigidity}.

\begin{lemma}\label{lem:lattice-classes}
\begin{enumerate}[label=(\alph*)]
\item For every $n\in\N$ and $A\in\Mat n\Q$, the subgroup $\lat A$ has finite index in $\Z^n$, so
that $\idx A\ge1$.
\item Let $n\in\N$ with $n>0$ and $A\in\Ort n\Q$. There are $y\in\R^n$ and $\xi(x)\in\R^n$ for
$x$ in the cube such that $\sum_{j\in\D n}A_{ij}x_j-y_i-\xi_i(x)\in\Z$ for all $x$ and all
$i\in\D n$, and
\[
\sum_x\sum_{i\in\D n}\xi_i(x)^2\le2^n\sqrt{\frac{n\log\idx A}2} .
\]
\end{enumerate}
\end{lemma}
% Lean: mem_latticePreimage, latticePreimage_finiteIndex, sum_sq_mulVec_of_orthogonal, transpose_mul_self_map_of_mem, sq_toNat_sub_toNat, exists_class_errors (B0092/Orth/Lattice.lean), sum_cube_succ, sum_exp_le_cube, card_le_cube_lower_tail (B0092/Orth/Cube.lean), Statements.latticePreimage (B0092/Statements/Main.lean)

\begin{proof}
(a) If $D$ is a positive common denominator of the entries of $A$, then $A(Dw)=(DA)w\in\Z^n$ for
every $w\in\Z^n$, so $\lat A$ contains $D\Z^n$, which has finite index in $\Z^n$.

(b) Write $\iota=\idx A\ge1$ and let $B=A_\R$. Since $A\tr A=I$, also $B\tr B=I$, and therefore
$\sum_i(Bw)_i^2=w\tr B\tr Bw=\sum_jw_j^2$ for every $w\in\R^n$.

Regard each point $x$ of the cube as an element of $\Z^n$ and let $\phi(x)$ be its class in the
quotient $\Z^n/\lat A$, which has $\iota$ elements. The fibres of $\phi$ over the at most $\iota$
classes in its image have sizes summing to $2^n$, so some fibre $\Gamma$ satisfies
$2^n\le\iota\card\Gamma$; in particular $\Gamma\ne\varnothing$. For $x,x'\in\Gamma$ we have
$x'-x\in\lat A$.

For each $x$ let $g(x)\in\Gamma$ be a point nearest to $x$ in Hamming distance,
$Z(x)=d_{\mathrm H}(x,g(x))$ and $\bar Z=2^{-n}\sum_xZ(x)$. As in the common translate of the proof
of \cref{prop:rigidity}, $Z$ changes by at most $1$ with one coordinate and vanishes on $\Gamma$, so
the concentration estimate (iii) of that proof with $t=\bar Z$ gives
$2^n/\iota\le\card\Gamma\le2^n\exp(-2\bar Z^2/n)$, that is $\bar Z\le\sqrt{n\log\iota/2}$.

Fix $x_0\in\Gamma$ and put $y=Bx_0$ and $\xi(x)=B(x-g(x))$. Then
$\sum_jA_{ij}x_j-y_i-\xi_i(x)=(B(g(x)-x_0))_i=(A(g(x)-x_0))_i$, which is an integer since
$g(x)-x_0\in\lat A$. By orthogonality, and since the coordinates of $x-g(x)$ are $0$ or $\pm1$,
\[
\sum_i\xi_i(x)^2=\sum_j(x_j-g(x)_j)^2=d_{\mathrm H}(x,g(x))=Z(x),
\]
and summing over $x$ gives $\sum_x\sum_i\xi_i(x)^2=2^n\bar Z\le2^n\sqrt{n\log\iota/2}$.
\end{proof}

\begin{lemma}\label{lem:signed-rows}
Let $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $\theta\in\R^n$, $y\in\R$, let $\xi(x)\in\R$ for $x$ in the cube, and let $\eta\ge0$ be real
with $2\pi^2\eta\le\frac1{16}$, such that $\theta\cdot x-y-\xi(x)\in\Z$ for every $x$ and
$\sum_x\xi(x)^2\le\eta2^n$. Then
\[
\sum_{j\in\D n}\bigl(\theta_j-\lfloor \theta_j\rceil\bigr)^2\le2\pi^2\eta .
\]
\item Let $\theta\in\R^n$ with $\sum_j\theta_j^2=1$ and $\sum_j(\theta_j-\lfloor \theta_j\rceil)^2\le\frac1{16}$. Then
there is $j_0\in\D n$ with $\lfloor \theta_{j_0}\rceil\in\{1,-1\}$ and $\lfloor \theta_j\rceil=0$ for every
$j\ne j_0$.
\end{enumerate}
\end{lemma}
% Lean: norm_one_add_exp, sum_exp_cube, abs_cos_pi_mul_le, sum_sq_sub_round_le, exists_signed_entry (B0092/Orth/Rows.lean)

\begin{proof}
(a) Since $\theta\cdot x-y-\xi(x)$ is an integer, $e^{2\pi i\,\theta\cdot x}=e^{2\pi iy}e^{2\pi i\xi(x)}$, and
$\cos s\ge1-s^2/2$ gives
$2^n(1-2\pi^2\eta)\le\sum_x\cos(2\pi\xi(x))\le\abs{\sum_xe^{2\pi i\,\theta\cdot x}}$. On the other hand
$\sum_xe^{2\pi i\,\theta\cdot x}=\prod_j(1+e^{2\pi i\theta_j})$ and $\abs{1+e^{2\pi i\theta_j}}=2\abs{\cos(\pi \theta_j)}
\le2\exp(-2\langle \theta_j\rangle^2)$, because $\abs{\cos(\pi \theta_j)}=\cos u$ for
$u=\pi(\theta_j-\lfloor \theta_j\rceil)\in[-\frac\pi2,\frac\pi2]$ and $\cos u\le1-\frac2{\pi^2}u^2\le
\exp(-\frac2{\pi^2}u^2)$ there. Hence $1-v\le\exp(-2\sum_j\langle \theta_j\rangle^2)$ with
$v=2\pi^2\eta\le\frac12$, and $\log(1-v)\ge-2v$ gives $\sum_j\langle \theta_j\rangle^2\le v$, where
$\langle \theta_j\rangle=\abs{\theta_j-\lfloor \theta_j\rceil}$.

(b) Let $m_j=\lfloor \theta_j\rceil$ and $N=\sum_jm_j^2\in\N$. Expanding the hypothesis and using the
Cauchy--Schwarz inequality, $\frac{15}{16}+N\le2\sum_j\theta_jm_j\le2\sqrt N$, that is
$(\sqrt N-1)^2\le\frac1{16}$, so $N=1$: exactly one $m_{j_0}$ is nonzero, and $m_{j_0}\in\{1,-1\}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:signed}]
Let $B=A_\R$. Then $B\tr B=BB\tr=I$, so every row and every column of $B$ has sum of squares $1$.
Let $\iota=\idx A$, which is at least $1$ by \cref{lem:lattice-classes}(a), let
$\lambda=\log\iota\ge0$ and $\eta=(\lambda/(2n))^{1/4}\ge0$, so that $\eta^4=\lambda/(2n)$. For
every $P\in\Mat n\Z$, $\hs{A_\R-P_\R}^2=n^{-1}\sum_{i,j}(B_{ij}-P_{ij})^2$ by
\cref{def:norms}. For a real $b$ and an integer $p$ we use $(b-p)^2\le2b^2+2p^2$.

Suppose first that $\eta>1/(32\pi^2)$, and let $P=I$, a signed permutation matrix. Then
$\sum_{i,j}(B_{ij}-I_{ij})^2\le\sum_i(2\sum_jB_{ij}^2+2)=4n$, while $128\pi^2\eta>4$. Hence
$\hs{A_\R-I}^2\le4<128\pi^2\eta$.

Suppose now that $\eta\le1/(32\pi^2)$. Then $2\pi^2\eta\le\frac1{16}$. By
\cref{lem:lattice-classes}(b) there are $y$ and $\xi$ with $\sum_jB_{ij}x_j-y_i-\xi_i(x)\in\Z$ and
\[
\sum_x\sum_i\xi_i(x)^2\le2^n\sqrt{n\lambda/2}=2^nn\eta^2 ,
\]
since $n\lambda/2=(n\eta^2)^2$. Let $G=\{i\in\D n:\sum_x\xi_i(x)^2\le\eta2^n\}$. For $i\in G$,
\cref{lem:signed-rows}(a) applied to the row $(B_{ij})_j$, to $y_i$ and to $\xi_i$ gives
\[
\sum_j\bigl(B_{ij}-\lfloor B_{ij}\rceil\bigr)^2\le2\pi^2\eta\le\frac1{16},
\]
and \cref{lem:signed-rows}(b) gives $j(i)\in\D n$ with $\lfloor B_{i,j(i)}\rceil=\pm1$ and
$\lfloor B_{ij}\rceil=0$ for $j\ne j(i)$. Since $(B_{i,j(i)}\mp1)^2\le\frac1{16}$, we have
$\abs{B_{i,j(i)}}\ge\frac34$, so $B_{i,j(i)}^2\ge\frac9{16}$. The map $i\mapsto j(i)$ is injective
on $G$: two distinct rows of $G$ with the same column would give that column a sum of squares at
least $\frac98>1$. Extend it to a permutation $\sigma$ of $\D n$ with $\sigma(i)=j(i)$ for $i\in
G$, put $w_i=\lfloor B_{i,\sigma(i)}\rceil$ for $i\in G$ and $w_i=1$ for $i\notin G$, and let
$P_{ij}=w_i$ if $j=\sigma(i)$ and $P_{ij}=0$ otherwise. Every $w_i$ lies in $\{1,-1\}$, so $P$ is
a monomial matrix with entries in $\{0,1,-1\}$, that is a signed permutation matrix.

For $i\in G$ the row $i$ of $P$ is $(\lfloor B_{ij}\rceil)_j$, so
$\sum_j(B_{ij}-P_{ij})^2\le2\pi^2\eta$. For $i\notin G$, $\sum_j(B_{ij}-P_{ij})^2\le
2\sum_jB_{ij}^2+2\sum_jP_{ij}^2=4$. Every $i\notin G$ has $\sum_x\xi_i(x)^2>\eta2^n$. If $\eta=0$,
the total is at most $0$ and no such $i$ exists. If $\eta>0$, the number $k$ of such $i$ satisfies
$k\eta2^n\le2^nn\eta^2$, so $k\le n\eta$. In both cases
\[
\sum_{i,j}(B_{ij}-P_{ij})^2\le n\cdot2\pi^2\eta+4n\eta\le128\pi^2\eta\,n,
\]
because $\pi^2\ge1$. Division by $n$ gives the claim.
\end{proof}
% Lean: isMonomial_of_perm_zero, nine_div_sixteen_le_sq, hsNorm_sq, orthogonal_near_signed_perm (B0092/Orth/Main.lean), R0214 (B0092/Verify.lean), Statements.OrthogonalNearSignedPerm (B0092/Statements/Main.lean)

\section{Uniform couplings and one coordinate permutation}\label{sec:couplings}

This section proves \cref{thm:couplings}. The argument runs parallel to the proof of
\cref{thm:pairing}. The entropy of a set of observed letters takes the place of the rank of a set of
matroid elements; it is monotone and submodular, and the uniformity of the two words gives it
maximal value on each side, so that it defines a pairing distance (\cref{def:pairing-distance}) and
\cref{prop:one-permutation} yields one coordinate permutation for all sets of positions. The second
half of the section constructs, for a fixed alignment $\sigma$, a single law on tables of letter
permutations whose loss is controlled by the conditional entropies of the blocks along $\sigma$
(\cref{lem:tables}). The results on bit strings are used in \cref{sec:kernels}.

Throughout this section $\Omega$ denotes a finite set and $P\colon\Omega\to\R$ a function. We say
that an observable $V\colon\Omega\to C$ \emph{determines} an observable $U\colon\Omega\to B$ if
$V(\omega)=V(\omega')$ implies $U(\omega)=U(\omega')$ for all $\omega,\omega'\in\Omega$. For
observables $U$ and $V$ we write $(U,V)$ for the observable $\omega\mapsto(U(\omega),V(\omega))$.

\subsection{Entropy and uniform couplings}\label{sec:couplings-entropy}

\begin{definition}\label{def:entropy}
Let $\Omega$ be a finite set and $P\colon\Omega\to\R$. A function $\mu\colon\Omega\to\R$ is a
\emph{probability} if $\mu\ge0$ and $\sum_{\omega\in\Omega}\mu(\omega)=1$. For a finite set $B$, a
map $U\colon\Omega\to B$ and a real number $b$, the \emph{entropy to base $b$} of $U$ under $P$ is
\[
H_b(U)=\frac1{\log b}\sum_{u\in B}\nml\Bigl(\sum_{\omega\in\Omega:\ U(\omega)=u}P(\omega)\Bigr),
\]
and for a second map $V\colon\Omega\to C$ to a finite set $C$ the \emph{conditional entropy} is
$H_b(U\mid V)=H_b(U,V)-H_b(V)$, where $(U,V)\colon\Omega\to B\times C$. We write $\ent U=H_2(U)$
and $\cent UV=H_2(U\mid V)$; the law $P$ is always named in the context. We call the maps
$U\colon\Omega\to B$ \emph{observables} and, when $P$ is a probability, \emph{random variables}.
\end{definition}
% Lean: Statements.entropy, Statements.condEntropy, Statements.IsProbability (B0139/Statements/Main.lean)

\begin{definition}\label{def:coupling}
Let $q,n\in\N$ and put $\Wd qn=\D q^{\D n}$, the set of words of length $n$ over the alphabet
$\D q$, and $\Om n=\Wd2n$, the set of bit strings of length $n$, where $\D2$ carries addition
modulo $2$. A \emph{uniform coupling} of two words of length $n$ over $\D q$ is a function
$P\colon\Wd qn\times\Wd qn\to\R$ with $P\ge0$ and
\[
\sum_{y\in\Wd qn}P(x,y)=\frac1{q^n}\quad(x\in\Wd qn),\qquad
\sum_{x\in\Wd qn}P(x,y)=\frac1{q^n}\quad(y\in\Wd qn).
\]
For $\omega=(x,y)\in\Wd qn\times\Wd qn$ put $X(\omega)=x$ and $Y(\omega)=y$, and for
$I\subseteq\D n$ let $X_I(\omega)=(x_i)_{i\in I}$ and $Y_I(\omega)=(y_i)_{i\in I}$, observables
with values in $\D q^I$. For every function $P\colon\Wd qn\times\Wd qn\to\R$ and
$I,J\subseteq\D n$, the \emph{variation of information} under $P$ is
\[
\vi{X_I}{Y_J}=\cent{X_I}{Y_J}+\cent{Y_J}{X_I},
\]
and the \emph{mean minimal variation of information} of $P$ is
\[
\emin P=\frac1{2^n}\sum_{I\subseteq\D n}\ \min_{J\subseteq\D n}\vi{X_I}{Y_J},
\]
where the sum and the minimum run over all subsets of $\D n$, the empty set included, with no
condition on the cardinalities.
\end{definition}
% Lean: Statements.IsUniformCoupling, Statements.variationOfInformation, Statements.meanMinVariationOfInformation (B0139/Statements/Main.lean)

\begin{definition}\label{def:alignment}
Let $n\in\N$, let $P\colon\Om n\times\Om n\to\R$ and let $\sigma\in\Sym{\D n}$. For
$S\subseteq\D n$ let $Y_{\sigma,S}(x,y)=(y_{\sigma(i)})_{i\in S}\in\D2^S$, and put
\[
\hsig\sigma=\frac1{2^n}\sum_{S\subseteq\D n}\cent{Y_{\sigma,S}}{X_S},\qquad
\Zs\sigma(x,y)=(x_i+y_{\sigma(i)})_{i\in\D n}\in\Om n,
\]
the sum in $\Zs\sigma$ being taken in $\D2$, that is modulo $2$.
\end{definition}
% Lean: Statements.UniformCouplingsNearPermutations, Statements.condEntropy, Statements.entropy (B0139/Statements/Main.lean)

\begin{definition}\label{def:tables}
Let $q,n\in\N$. A \emph{table} is an element $\tau=(\tau_i)_{i\in\D n}$ of $\Tab qn$, a letter
permutation for each coordinate. Let $P\colon\Wd qn\times\Wd qn\to\R$, $\pi\in\Sym{\D n}$ and
$Q\colon\Tab qn\to\R$. The \emph{match mass} of $(\pi,Q)$ at $x,y\in\Wd qn$ and the \emph{loss}
of $(\pi,Q)$ are
\[
\mm\pi Q(x,y)=\sum_{\substack{\tau\in\Tab qn\\ \tau_i(x_i)=y_{\pi(i)}\ (i\in\D n)}}Q(\tau),\qquad
\loss\pi Q=\sum_{x,y\in\Wd qn}P(x,y)\bigl(-\logt\mm\pi Q(x,y)\bigr).
\]
The pair $(\pi,Q)$ is \emph{admissible} for $P$ if $Q$ is a probability and $\mm\pi Q(x,y)>0$ for
all $x,y$ with $P(x,y)>0$. The coordinates of a table drawn from $Q$ need not be independent.
\end{definition}
% Lean: Statements.UniformCouplingsNearPermutations, Statements.IsProbability (B0139/Statements/Main.lean)

\begin{definition}\label{def:entropy-nats}
Let $B$ be a finite set and $U\colon\Omega\to B$. The \emph{law} of $U$ under $P$ is
$P_U(u)=\sum_{\omega\in\Omega:\,U(\omega)=u}P(\omega)$ for $u\in B$, so that
$\ent U=\frac1{\log2}\sum_{u\in B}\nml(P_U(u))$. Let $\iota$ and $\alpha$ be finite sets and
$T\colon\Omega\to\alpha^\iota$. For $A\subseteq\iota$ let $T_A(\omega)=(T(\omega)_i)_{i\in A}$, and
put
\[
r_T(A)=\ent{T_A},\qquad D_T(A,A')=2r_T(A\cup A')-r_T(A)-r_T(A')\qquad(A,A'\subseteq\iota).
\]
\end{definition}
% Lean: law, entropyNats (B0139/Entropy/Basic.lean), setEntropy, setDist (B0139/Entropy/Family.lean), entropy_eq (B0139/Coupling/Uniform.lean)

The function $r_T$ plays the role of the rank function of \cref{sec:matroids}, and $D_T$ that of
the distance of \cref{lem:extension}. The following standard properties of entropy are used; part
(c) is the Gibbs inequality and part (e) the submodularity of entropy.

\begin{lemma}\label{lem:gibbs}
Let $B,C,E$ be finite sets and let $U\colon\Omega\to B$, $V\colon\Omega\to C$ and
$W\colon\Omega\to E$.
\begin{enumerate}[label=(\alph*)]
\item $\ent U=\sum_{\omega\in\Omega}P(\omega)\bigl(-\logt P_U(U(\omega))\bigr)$. If $U$ and $V$
  determine each other, then $\ent U=\ent V$; if $\phi\colon B\to C$ is injective, then
  $\ent{\phi\circ U}=\ent U$.
\item If $P\ge0$ and $V$ determines $U$, then $\ent U\le\ent V$.
\end{enumerate}
Suppose from now on that $P$ is a probability.
\begin{enumerate}[label=(\alph*),resume]
\item Let $\mu\colon B\to\R$ satisfy $\mu\ge0$, $\sum_{u\in B}\mu(u)\le1$ and $\mu(U(\omega))>0$ for every
  $\omega$ with $P(\omega)>0$. Then
  $\ent U\le\sum_{\omega\in\Omega}P(\omega)\bigl(-\logt\mu(U(\omega))\bigr)$.
\item $0\le\ent U$, and $\ent U\le\logt\card B$ if $B\ne\varnothing$. If $b\in B$ and
  $U(\omega)=b$ for every $\omega$ with $P(\omega)>0$, then $\ent U=0$. Moreover
  \[
  \ent{U,V,W}+\ent W\le\ent{U,W}+\ent{V,W},\qquad\ent{U,V}\le\ent U+\ent V,
  \]
  and if $B$ carries an addition, then $\ent{U+V}\le\ent U+\ent V$ for $V\colon\Omega\to B$.
\item Let $\iota,\alpha$ be finite sets and $T\colon\Omega\to\alpha^\iota$. Then $r_T(\varnothing)=0$,
  $r_T\ge0$, $r_T(A)\le r_T(A')$ for $A\subseteq A'$, and
  \[
  r_T(A\cup A')+r_T(A\cap A')\le r_T(A)+r_T(A'),\qquad D_T(A,A'')\le D_T(A,A')+D_T(A',A''),
  \]
  and $D_T(A,A')=D_T(A',A)$, for all $A,A',A''\subseteq\iota$.
\end{enumerate}
\end{lemma}
% Lean: entropyNats_eq_sum, entropyNats_congr, entropyNats_le_of_determines, entropyNats_le_gibbs, entropyNats_nonneg, entropyNats_le_log_card, entropyNats_const, entropyNats_triple_le (B0139/Entropy/Basic.lean), entropyNats_comp_injective, entropyNats_eq_zero_of_eq, entropyNats_add_le (B0139/Sofic/Entropy.lean), entropyNats_pair_le (B0139/Coupling/Main.lean), setEntropy_empty, setEntropy_nonneg, setEntropy_mono, setEntropy_union_add_inter, setDist_comm, setDist_triangle (B0139/Entropy/Family.lean)

For entropy the axioms of a pairing distance come from the following lemma. We write
$\D n\sqcup\D n=\D n\times\{1,2\}$ and, for $I,J\subseteq\D n$,
$I\sqcup J=(I\times\{1\})\cup(J\times\{2\})$; then
$(I\sqcup J)\cup(I'\sqcup J')=(I\cup I')\sqcup(J\cup J')$ and likewise for intersections.
For $q,n\in\N$ and $\sigma\in\Sym{\D n}$ let
$T^\sigma\colon\Wd qn\times\Wd qn\to\D q^{\D n\sqcup\D n}$ be given by
$T^\sigma(x,y)_{(i,1)}=x_i$ and $T^\sigma(x,y)_{(i,2)}=y_{\sigma(i)}$; it lists the letters of the
first word and, along $\sigma$, those of the second.

\begin{lemma}\label{lem:entropy-distance}
\begin{enumerate}[label=(\alph*)]
\item Let $P$ be a probability on $\Omega$, $\alpha$ a finite set, $T\colon\Omega\to
  \alpha^{\D n\sqcup\D n}$ and $\ell>0$ a real number with $r_T(I\sqcup\varnothing)=\card I\,\ell$
  and $r_T(\varnothing\sqcup J)=\card J\,\ell$ for all $I,J\subseteq\D n$. Then
  $d(I,J)=D_T(I\sqcup\varnothing,\varnothing\sqcup J)/\ell$ is a pairing distance on $\D n$.
\item Let $P$ be a probability on $\Omega$, $\iota$ and $\alpha\ne\varnothing$ finite sets,
  $T\colon\Omega\to\alpha^\iota$ and $A\subseteq A'\subseteq\iota$. If
  $r_T(A')=\card{A'}\logt\card\alpha$, then $r_T(A)=\card A\logt\card\alpha$.
\item Let $q,n\in\N$ with $q\ge1$, let $P$ be a uniform coupling of two words of length $n$ over
  $\D q$ and let $\sigma\in\Sym{\D n}$. Then $P$ is a probability, and
  \[
  r_{T^\sigma}(I\sqcup\varnothing)=\card I\logt q,\qquad r_{T^\sigma}(\varnothing\sqcup J)=\card J\logt q
  \qquad(I,J\subseteq\D n).
  \]
\item Let $q,n\in\N$ and $P\colon\Wd qn\times\Wd qn\to\R$. Then
  $\vi{X_I}{Y_J}=D_{T^1}(I\sqcup\varnothing,\varnothing\sqcup J)$ for all $I,J\subseteq\D n$.
\end{enumerate}
\end{lemma}
% Lean: entropicPairing, setDist_left, setDist_right, setEntropy_eq_of_le (B0139/Entropy/Pairing.lean), isLaw_of_isUniformCoupling, coupledFamily, law_fst, law_snd_perm, setEntropy_left, setEntropy_right, variationOfInformation_eq (B0139/Coupling/Uniform.lean)

\begin{proof}
(a) Write $\bar d(I,J)=D_T(I\sqcup\varnothing,\varnothing\sqcup J)=2r_T(I\sqcup J)-\card I\ell-\card J\ell$.
Since $\card{J\sd J'}=2\card{J\cup J'}-\card J-\card{J'}$, the hypothesis gives
\[
D_T(\varnothing\sqcup J,\varnothing\sqcup J')=\card{J\sd J'}\ell,\qquad
D_T(I\sqcup\varnothing,I'\sqcup\varnothing)=\card{I\sd I'}\ell .
\]
We verify the homogeneous versions of (P1)--(P6), replacing $d$ by $\bar d$ and each cardinality
by $\ell$ times that cardinality. Division by $\ell>0$ gives the assertions. For (P1), monotonicity
(\cref{lem:gibbs}(e)) gives $r_T(I\sqcup J)\ge\card I\ell$ and $r_T(I\sqcup J)\ge\card J\ell$, so
$\bar d(I,J)\ge(2\max(\card I,\card J)-\card I-\card J)\ell=\Bigl|\card I-\card J\Bigr|\,\ell$.
Axiom~(P2) is $r_T(\varnothing)=0$. For (P3), apply submodularity to $I\sqcup J$ and $I'\sqcup J'$
and subtract $\ell$ times the identity $\card{I\cap I'}+\card{I\cup I'}=\card I+\card{I'}$ and its
analogue for $J,J'$. Axiom~(P4) is the triangle inequality of \cref{lem:gibbs}(e) through
$\varnothing\sqcup J$; axiom~(P5) is the triangle inequality between $\varnothing\sqcup J$ and
$\varnothing\sqcup J'$ through $I\sqcup\varnothing$, together with the symmetry of $D_T$. For
(P6), the triangle inequality gives
$\card{I\sd I'}\ell\le\bar d(I,J)+D_T(\varnothing\sqcup J,I'\sqcup\varnothing)$, and a second
triangle inequality through $\varnothing\sqcup J'$ bounds the last term by
$\card{J\sd J'}\ell+\bar d(I',J')$.

(b) For every $A''\subseteq\iota$, \cref{lem:gibbs}(d) applied to $T_{A''}$, which takes values in
a set of $\card\alpha^{\card{A''}}$ elements, gives $r_T(A'')\le\card{A''}\logt\card\alpha$.
Subadditivity, a consequence of \cref{lem:gibbs}(e), gives
$\card{A'}\logt\card\alpha=r_T(A')\le r_T(A)+r_T(A'\setminus A)\le r_T(A)+(\card{A'}-\card A)\logt\card\alpha$.
Hence $r_T(A)\ge\card A\logt\card\alpha$, and the reverse inequality was shown first.

(c) Summing the row sums of $P$ over the $q^n$ words $x$ gives $\sum P=1$, so $P$ is a
probability. The observables $T^\sigma_{\D n\sqcup\varnothing}$ and $X$ determine each other, and
$P_X(x)=q^{-n}$ for every $x$, so $\ent X=n\logt q$ by \cref{lem:gibbs}(a); part (b) with
$\alpha=\D q$, $A'=\D n\sqcup\varnothing$ and $A=I\sqcup\varnothing$ gives the first identity. For
the second, the law of $T^\sigma_{\varnothing\sqcup\D n}=(y_{\sigma(i)})_{i\in\D n}$ at a word $w$
is the column sum of $P$ at the word $j\mapsto w_{\sigma^{-1}(j)}$, that is $q^{-n}$, and the same
argument applies.

(d) By \cref{def:entropy}, $\vi{X_I}{Y_J}=2\ent{X_I,Y_J}-\ent{X_I}-\ent{Y_J}$, since
$\ent{X_I,Y_J}=\ent{Y_J,X_I}$ by \cref{lem:gibbs}(a). The observables $(X_I,Y_J)$, $X_I$ and $Y_J$
determine and are determined by $T^1_{I\sqcup J}$, $T^1_{I\sqcup\varnothing}$ and
$T^1_{\varnothing\sqcup J}$, and $(I\sqcup\varnothing)\cup(\varnothing\sqcup J)=I\sqcup J$.
\end{proof}

The mean minimal variation of information allows a fresh choice of the right set $J$ for each left
set $I$; one coordinate permutation does almost as well for all $I$ at once.

\begin{corollary}\label{cor:one-permutation-entropy}
Let $q,n\in\N$ with $q\ge2$ and let $P$ be a uniform coupling of two words of length $n$ over
$\D q$. Then there is $\pi\in\Sym{\D n}$ with $\vi{X_I}{Y_{\pi(I)}}\le312\,\emin P$ for every
$I\subseteq\D n$.
\end{corollary}
% Lean: exists_perm_variationOfInformation_le (B0139/Coupling/Uniform.lean), PairingDistance.exists_perm (B0139/Coupling/PairingDistance.lean)

\begin{proof}
By \cref{lem:entropy-distance}(c), $P$ is a probability, and $\ell=\logt q>0$ since $q\ge2$. By
\cref{lem:entropy-distance}(c) and (a), applied to $T=T^1$,
$d_P(I,J)=D_{T^1}(I\sqcup\varnothing,\varnothing\sqcup J)/\ell$ is a pairing distance, and by
\cref{lem:entropy-distance}(d), $\vi{X_I}{Y_J}=\ell\,d_P(I,J)$. Hence
$\emin P=\ell\cdot2^{-n}\sum_I\min_Jd_P(I,J)$, and \cref{prop:one-permutation} applied to $d_P$,
multiplied by $\ell$, gives the claim.
\end{proof}

\subsection{Blocks along an alignment}\label{sec:couplings-blocks}

For the rest of the section fix $q,n\in\N$, a function $P\colon\Wd qn\times\Wd qn\to\R$ and an
alignment $\sigma\in\Sym{\D n}$, which matches the letter $x_i$ of the first word with the letter
$y_{\sigma(i)}$ of the second. For words over $\D q$ we use the notation
$Y_{\sigma,S}(x,y)=(y_{\sigma(i)})_{i\in S}\in\D q^S$ of \cref{def:alignment}.

\begin{definition}\label{def:block}
With $T^\sigma$ as before \cref{lem:entropy-distance} put
$\beta_\sigma(A)=r_{T^\sigma}(A)$ for $A\subseteq\D n\sqcup\D n$, and for $S\subseteq\D n$ and
$i\in\D n$
\[
\Delta_S=\beta_\sigma(S\sqcup S)-\card S\logt q,\qquad
a_{S,i}=2\beta_\sigma(S_i\sqcup S_i)-\beta_\sigma(S_i\sqcup S)-\beta_\sigma(S\sqcup S_i),
\]
where $S_i=S\cup\{i\}$. Thus $\beta_\sigma(S\sqcup S)$ is the entropy of the block
$B_S=(X_i,Y_{\sigma(i)})_{i\in S}$ of aligned letter pairs.
\end{definition}
% Lean: coupledFamily (B0139/Coupling/Uniform.lean), blockEntropy, condEntropyExcess, coordinateTerm (B0139/Coupling/Local.lean), blockValue (B0139/Coupling/Recovery.lean)

When $q\ge1$ and $P$ is a uniform coupling, $\Delta_S$ is the conditional entropy of the right half of
the block given the left half (\cref{lem:block-cost}(b)). For every $P$ and all $S$ and $i$,
\[
a_{S,i}=\cent{Y_{\sigma(i)}}{B_S,X_i}+\cent{X_i}{B_S,Y_{\sigma(i)}} ,
\]
the uncertainty of each of the two aligned letters $X_i$ and $Y_{\sigma(i)}$ given the block $B_S$
and the other one.
% Lean: coordinateTerm_eq_condEntropy (P0031Entropy/Blocks.lean), coordinateTerm, blockEntropy (B0139/Coupling/Local.lean), coupledFamily (B0139/Coupling/Uniform.lean)

The following lemma bounds the averages of $\Delta_S$ and
$a_{S,i}$ over $S$ by the average of $\Delta_S$; part (a) is a general fact on submodular functions.

\begin{lemma}\label{lem:block-cost}
\begin{enumerate}[label=(\alph*)]
\item Let $D$ be a real function on the subsets of $\D n$ with $D(\varnothing)=0$ and
  $D(S\cup S')+D(S\cap S')\le D(S)+D(S')$ for all $S,S'$. Then
  \[
  \sum_{S\subseteq\D n}\ \sum_{i\notin S}\bigl(D(S\cup\{i\})-D(S)\bigr)\le\sum_{S\subseteq\D n}D(S).
  \]
\end{enumerate}
Suppose from now on that $q\ge1$ and that $P$ is a uniform coupling.
\begin{enumerate}[label=(\alph*),resume]
\item For every $S\subseteq\D n$, $\Delta_S=\cent{Y_{\sigma,S}}{X_S}$ and
  $\vi{X_S}{Y_{\sigma(S)}}=2\Delta_S$. Moreover $\Delta_S\ge0$, $\Delta_\varnothing=0$ and
  $\Delta_{S\cup S'}+\Delta_{S\cap S'}\le \Delta_S+\Delta_{S'}$ for all $S,S'$.
\item $\sum_S\sum_{i\notin S}a_{S,i}\le2\sum_S\Delta_S$.
\item $\sum_S\bigl(\beta_\sigma(S\sqcup S)+\beta_\sigma(S^c\sqcup S^c)-\beta_\sigma(\D n\sqcup\D n)\bigr)\le2\sum_S\Delta_S$.
\end{enumerate}
\end{lemma}
% Lean: marginal_antitone, sum_marginal_le, sum_mem_eq_sum_notMem, sum_sum_compl_le, setEntropy_biUnion_sub_le, condEntropyExcess_nonneg, condEntropyExcess_empty, condEntropyExcess_submodular, sum_sum_insert_le, sum_left_le, sum_right_le, sum_coordinateTerm_le, sum_mutualInformation_le (B0139/Coupling/Local.lean), sum_coordinateTerm_le_two, coordinateTerm_eq_condEntropy (P0031Entropy/Blocks.lean), condEntropyExcess_eq, condEntropy_eq_condEntropyExcess, setEntropy_map, variationOfInformation_map_eq (B0139/Coupling/Main.lean)

\begin{proof}
(a) For $A\subseteq B$ and $i\notin B$, submodularity applied to $A\cup\{i\}$ and $B$ gives
$D(B\cup\{i\})-D(B)\le D(A\cup\{i\})-D(A)$. We show
$\sum_{i\in S}(D(S)-D(S\setminus\{i\}))\le D(S)$ by induction on $S$, the case $S=\varnothing$
being trivial. If $a\notin S$, the term of $S\cup\{a\}$ at $a$ is $D(S\cup\{a\})-D(S)$, and for
$i\in S$ the inequality just proved, with $A=S\setminus\{i\}$ and $B=(S\setminus\{i\})\cup\{a\}$,
bounds the term at $i$ by $D(S)-D(S\setminus\{i\})$; the induction hypothesis bounds the sum by
$D(S\cup\{a\})-D(S)+D(S)$. Finally, for fixed $i$ the bijection $S\mapsto S\sd\{i\}$ shows
$\sum_S\sum_{i\in S}(D(S)-D(S\setminus\{i\}))=\sum_S\sum_{i\notin S}(D(S\cup\{i\})-D(S))$.

(b) The observable $(Y_{\sigma,S},X_S)$ determines and is determined by $T^\sigma_{S\sqcup S}$,
and $X_S$ by $T^\sigma_{S\sqcup\varnothing}$, whose entropy is $\card S\logt q$ by
\cref{lem:entropy-distance}(c); this gives the first identity. The observables
$T^1_{I\sqcup\sigma(J)}$ and $T^\sigma_{I\sqcup J}$ determine each other, so
$r_{T^1}(I\sqcup\sigma(J))=\beta_\sigma(I\sqcup J)$, and \cref{lem:entropy-distance}(d),(c) with
$\card{\sigma(S)}=\card S$ give $\vi{X_S}{Y_{\sigma(S)}}=2\beta_\sigma(S\sqcup S)-2\card S\logt q=2\Delta_S$.
Monotonicity (\cref{lem:gibbs}(e)) gives
$\beta_\sigma(S\sqcup S)\ge\beta_\sigma(S\sqcup\varnothing)=\card S\logt q$, that is $\Delta_S\ge0$;
$\Delta_\varnothing=r_{T^\sigma}(\varnothing)=0$; and submodularity of $\beta_\sigma$ at $S\sqcup S$
and $S'\sqcup S'$ with $\card{S\cup S'}+\card{S\cap S'}=\card S+\card{S'}$ gives the last
inequality.

(c) Write $\lambda=\logt q$. The map $(S,i)\mapsto(S\cup\{i\},i)$ is a bijection from the pairs with
$i\notin S$ onto the pairs $(T,i)$ with $i\in T$, and for $T=S\cup\{i\}$
\[
a_{S,i}=\bigl(\beta_\sigma(T\sqcup T)-\beta_\sigma(T\sqcup(T\setminus\{i\}))\bigr)
+\bigl(\beta_\sigma(T\sqcup T)-\beta_\sigma((T\setminus\{i\})\sqcup T)\bigr).
\]
Fix $T$. The function $R\mapsto\beta_\sigma(T\sqcup R)-\beta_\sigma(T\sqcup\varnothing)$ on the
subsets of $\D n$ vanishes at $\varnothing$ and is submodular, as $\beta_\sigma$ is, so the inequality
$\sum_{i\in S}(D(S)-D(S\setminus\{i\}))\le D(S)$ of the proof of (a), at $S=T$, bounds the sum
over $i\in T$ of the first terms by $\beta_\sigma(T\sqcup T)-\beta_\sigma(T\sqcup\varnothing)=\Delta_T$,
where $\beta_\sigma(T\sqcup\varnothing)=\card T\lambda$ by \cref{lem:entropy-distance}(c). In
the same way, with $\beta_\sigma(\varnothing\sqcup T)=\card T\lambda$, the sum of the second terms is
at most $\Delta_T$. Summing over $T$ gives (c).

(d) For each $S$, $\beta_\sigma(\D n\sqcup\D n)\ge\beta_\sigma(\D n\sqcup\varnothing)=n\lambda$ and
$\card S+\card{S^c}=n$ give
$\beta_\sigma(S\sqcup S)+\beta_\sigma(S^c\sqcup S^c)-\beta_\sigma(\D n\sqcup\D n)\le \Delta_S+\Delta_{S^c}$;
sum over $S$ and use the bijection $S\mapsto S^c$.
\end{proof}

\subsection{Tables along an alignment}\label{sec:couplings-tables}

We now construct laws on tables. A letter permutation for a single coordinate is drawn from a law
built from the joint law of the aligned pair and an observed context; the context is then removed
by a mixture, and two complementary blocks are joined. For $L\subseteq\D n$ we write $B_L$ for the
block of \cref{def:block}, an observable with values in $(\D q\times\D q)^L$; for
$w\in(\D q\times\D q)^L$ and $i\in L$ we write $w_i=(w_i',w_i'')$. For a matrix
$r=(r_{uv})_{u,v\in\D q}$ we write $r_{u\cdot}=\sum_vr_{uv}$ and $r_{\cdot v}=\sum_ur_{uv}$.

\begin{lemma}\label{lem:letter-perm}
\begin{enumerate}[label=(\alph*)]
\item Let $r=(r_{uv})_{u,v\in\D q}$ have nonnegative real entries. There is a probability $\nu$ on
  $\Sym{\D q}$ with
  \[
  \frac{r_{uv}}{\max(r_{u\cdot},r_{\cdot v})}\le\nu\bigl(\{\tau:\tau(u)=v\}\bigr)\qquad(u,v\in\D q).
  \]
\item Let $q\ge1$, let $P$ be a uniform coupling and let $K\subseteq\D n$. For a value $t$ of
  $B_{K^c}$ and $i\in\D n$ let $r^{t,i}_{uv}=P_{(B_{K^c},(X_i,Y_{\sigma(i)}))}(t,(u,v))$, fix the
  probabilities $\nu_{t,i}$ supplied by (a) for $r^{t,i}$, and for $w\in(\D q\times\D q)^K$ put
  \[
  G(t,w)=\prod_{i\in K}\nu_{t,i}\bigl(\{\tau:\tau(w_i')=w_i''\}\bigr).
  \]
  Then $G\ge0$, $G(B_{K^c}(\omega),B_K(\omega))>0$ for every $\omega$ with $P(\omega)>0$, and
  \[
  \sum_\omega P(\omega)\bigl(-\logt G(B_{K^c}(\omega),B_K(\omega))\bigr)\le\sum_{i\in K}a_{K^c,i}.
  \]
\end{enumerate}
\end{lemma}
% Lean: sum_div_max_le_one, sum_div_max_le_one', exists_perm_law, sq_div_mul_le_div_max (B0139/Coupling/Tables.lean), exists_perm_law', pairWeight, tableLaw, matchWeight, condWeight, div_max_le_matchWeight, matchWeight_lower, matchWeight_pos, condWeight_pos, sum_neg_log_condWeight_le (B0139/Coupling/Recovery.lean)

\begin{proof}
(a) Let $R^0_{uv}=r_{uv}/\max(r_{u\cdot},r_{\cdot v})\ge0$. A row with $r_{u\cdot}=0$ vanishes, and
otherwise $R^0_{uv}\le r_{uv}/r_{u\cdot}$; so every row sum of $R^0$ is at most $1$, and likewise
every column sum. Put $\alpha_u=1-\sum_vR^0_{uv}\ge0$, $\beta_v=1-\sum_uR^0_{uv}\ge0$ and
$m=\sum_u\alpha_u=\sum_v\beta_v$, both being $q-\sum_{u,v}R^0_{uv}$, and let
$R_{uv}=R^0_{uv}+\alpha_u\beta_v/m$. If $m>0$, the row sums of $R$ are $\sum_vR^0_{uv}+\alpha_u=1$;
if $m=0$, every $\alpha_u$ vanishes and the row sums of $R=R^0$ are already $1$. The columns are
treated in the same way, so $R$ is doubly stochastic. By the Birkhoff--von Neumann theorem, in the
form proved in Mathlib by Mehta~\cite{MehtaMathlibBirkhoff}, there are $\nu(\tau)\ge0$ with
$\sum_\tau\nu(\tau)=1$ and $R_{uv}=\sum_\tau\nu(\tau)\ind{\tau(u)=v}$; thus
$\nu(\{\tau:\tau(u)=v\})=R_{uv}\ge R^0_{uv}$.

(b) The factors of $G$ are values of probabilities, so $G\ge0$. Fix $\omega$ with $P(\omega)>0$
and $i\in K$, write $t=B_{K^c}(\omega)$, $u=X_i(\omega)$, $v=Y_{\sigma(i)}(\omega)$, and let
$A_i$, $B_i'$ and $C_i'$ be the masses at the values of $\omega$ of the laws of
$(B_{K^c},(X_i,Y_{\sigma(i)}))$, $(B_{K^c},X_i)$ and $(B_{K^c},Y_{\sigma(i)})$. Summing
$r^{t,i}$ over the second, respectively the first, letter gives $r^{t,i}_{u\cdot}=B_i'$ and
$r^{t,i}_{\cdot v}=C_i'$, and since the fibre of the first observable lies in those of the other
two, $0<P(\omega)\le A_i\le\min(B_i',C_i')$. If,
say, $B_i'\le C_i'$, then $A_i^2/(B_i'C_i')\le A_i/C_i'$ because $A_i\le B_i'$, and symmetrically
otherwise; with (a),
\[
\frac{A_i^2}{B_i'C_i'}\le\frac{A_i}{\max(B_i',C_i')}\le\nu_{t,i}\bigl(\{\tau:\tau(u)=v\}\bigr).
\]
Hence every factor of $G(t,B_K(\omega))$ is positive, and
$-\logt G(t,B_K(\omega))\le\sum_{i\in K}\bigl(-2\logt A_i+\logt B_i'+\logt C_i'\bigr)$. Multiply by
$P(\omega)$ and sum over $\omega$, the terms with $P(\omega)=0$ being zero. By \cref{lem:gibbs}(a) the three sums are the entropies of the
three observables, which are $\beta_\sigma(S_i\sqcup S_i)$, $\beta_\sigma(S_i\sqcup S)$ and
$\beta_\sigma(S\sqcup S_i)$ with $S=K^c$, since the observables determine each other with the
corresponding restrictions of $T^\sigma$. This gives $\sum_{i\in K}a_{K^c,i}$.
\end{proof}

The context $B_{K^c}$ is removed by averaging $G(t,\cdot)$ over the law of $t$. The cost of this
is a mutual information term.

\begin{lemma}\label{lem:mixture}
Let $P$ be a probability on $\Omega$, let $A,B$ be finite sets, $a\colon\Omega\to A$,
$b\colon\Omega\to B$, and let $G\colon A\times B\to\R$ satisfy $G\ge0$ and
$G(a(\omega),b(\omega))>0$ for every $\omega$ with $P(\omega)>0$. Then
\[
\sum_\omega P(\omega)\Bigl(-\logt\sum_{s\in A}P_a(s)G(s,b(\omega))\Bigr)\le
\ent a+\ent b-\ent{a,b}+\sum_\omega P(\omega)\bigl(-\logt G(a(\omega),b(\omega))\bigr).
\]
\end{lemma}
% Lean: sum_law_pair_snd, sum_law_pair_fst, mixture_le (B0139/Entropy/Mixture.lean)

\begin{proof}
Put $M(w)=\sum_sP_a(s)G(s,w)\ge0$; if $P(\omega)>0$, the summand at $s=a(\omega)$ is positive, so
$M(b(\omega))>0$. Let $\mu(s,w)=P_a(s)P_b(w)G(s,w)/M(w)$. Then $\mu\ge0$,
$\sum_s\mu(s,w)\le P_b(w)$, so $\sum_{s,w}\mu(s,w)\le1$, and $\mu(a(\omega),b(\omega))>0$ on the
support of $P$. \Cref{lem:gibbs}(c) for $(a,b)$ and $\mu$, and \cref{lem:gibbs}(a) for $a$ and
$b$, give
\[
\ent{a,b}\le\ent a+\ent b+\sum_\omega P(\omega)\bigl(-\logt G(a(\omega),b(\omega))\bigr)
-\sum_\omega P(\omega)\bigl(-\logt M(b(\omega))\bigr),
\]
which is the claim.
\end{proof}

In the next proof two complementary blocks $B_S$ and $B_{S^c}$ are joined. A table is drawn by
choosing a context $t_1$ for the coordinates outside $S$ and a context $t_2$ for those in $S$,
each from its own marginal law, independently of each other, and then letter permutations
independently along the coordinates. The independence of the two contexts makes the match mass of
the resulting law the product of the two averaged weights $M^{S^c}$ and $M^S$, so that its
logarithm splits into two terms, each bounded by \cref{lem:mixture} with only its own context
averaged. The price of independence is the mutual information of the two blocks, which appears once in each
factor and is bounded by \cref{lem:block-cost}(d).

\begin{lemma}\label{lem:tables}
Let $q\ge1$ and let $P$ be a uniform coupling of two words of length $n$ over $\D q$. There is a
probability $Q$ on $\Tab qn$ such that $\mm\sigma Q(x,y)>0$ for all $x,y$ with $P(x,y)>0$ and
\[
\loss\sigma Q\le8\cdot\frac1{2^n}\sum_{S\subseteq\D n}\Delta_S .
\]
\end{lemma}
% Lean: exists_table_law_eight (P0031Entropy/Blocks.lean), matchMass, tableFactor, fullTableLaw, fullTableLaw_nonneg, sum_fullTableLaw, matchMass_fullTableLaw, matchMass_fullTableLaw_pos, sum_neg_log_matchMass_le, exists_table_law (B0139/Coupling/Bound.lean), halfMatchWeight, halfMatchWeight_pos, entropyNats_eq_blockEntropy, blockValue_eq_iff, sum_neg_log_halfMatchWeight_le (B0139/Coupling/Recovery.lean), sum_neg_logb_eq (B0139/Coupling/Main.lean)

\begin{proof}
By \cref{lem:entropy-distance}(c), $P$ is a probability. For $K\subseteq\D n$ let $\nu^K_{t,i}$ and
$G^K$ be the probabilities and the function of \cref{lem:letter-perm}(b), and put
$M^K(w)=\sum_tP_{B_{K^c}}(t)\,G^K(t,w)$ for $w\in(\D q\times\D q)^K$.

Removing the context. Let $K\subseteq\D n$. \Cref{lem:mixture} with $a=B_{K^c}$, $b=B_K$ and
$G=G^K$ applies by \cref{lem:letter-perm}(b). The observables $B_{K^c}$, $B_K$ and $(B_{K^c},B_K)$
determine and are determined by $T^\sigma_{K^c\sqcup K^c}$, $T^\sigma_{K\sqcup K}$ and $T^\sigma$,
and \cref{lem:letter-perm}(b) bounds the last term, so
\[
\sum_\omega P(\omega)\bigl(-\logt M^K(B_K(\omega))\bigr)\le\beta_\sigma(K^c\sqcup K^c)+
\beta_\sigma(K\sqcup K)-\beta_\sigma(\D n\sqcup\D n)+\sum_{i\in K}a_{K^c,i},
\]
and $M^K(B_K(\omega))>0$ if $P(\omega)>0$, as the summand at $t=B_{K^c}(\omega)$ is positive.

Joining two blocks. Let $S\subseteq\D n$. For a value $t_1$ of $B_S$, a value $t_2$ of $B_{S^c}$ and
$i\in\D n$ let $\phi_i=\nu^S_{t_2,i}$ if $i\in S$ and $\phi_i=\nu^{S^c}_{t_1,i}$ if $i\notin S$, and
put
\[
Q_S(\tau)=\sum_{t_1,t_2}P_{B_S}(t_1)\,P_{B_{S^c}}(t_2)\prod_{i\in\D n}\phi_i(\tau_i)
\qquad(\tau\in\Tab qn).
\]
For fixed $t_1,t_2$ the product law has total mass $1$, and so have the laws of $B_S$ and
$B_{S^c}$; hence $Q_S$ is a probability. The set of tables $\tau$ with $\tau_i(x_i)=y_{\sigma(i)}$
for all $i$ is the product of the sets $\{p:p(x_i)=y_{\sigma(i)}\}$, so for fixed $t_1,t_2$ the
product law gives it the mass $G^S(t_2,B_S(x,y))\,G^{S^c}(t_1,B_{S^c}(x,y))$, and summing over
$t_1$ and $t_2$ gives $\mm\sigma{Q_S}(x,y)=M^{S^c}(B_{S^c}(x,y))\,M^S(B_S(x,y))$. Both factors are
positive if $P(x,y)>0$, and the bound of the previous step for $K=S^c$ and $K=S$ gives
\[
\loss\sigma{Q_S}\le2\bigl(\beta_\sigma(S\sqcup S)+\beta_\sigma(S^c\sqcup S^c)-
\beta_\sigma(\D n\sqcup\D n)\bigr)+\sum_{i\notin S}a_{S,i}+\sum_{i\in S}a_{S^c,i}.
\]

Averaging. Sum over $S$. By the bijection $S\mapsto S^c$ the last two sums have the same total,
so \cref{lem:block-cost}(c),(d) give $\sum_S\loss\sigma{Q_S}\le(4+2+2)\sum_S\Delta_S$, and $Q=Q_{S_0}$
for an $S_0$ minimising $\loss\sigma{Q_S}$ has the required properties.
\end{proof}

\subsection{The proof of \texorpdfstring{\cref{thm:couplings}}{the theorem on couplings} and couplings of defect zero}\label{sec:couplings-proof}

The loss of a table law bounds every conditional entropy along its alignment from above, and
\cref{lem:tables} bounds the loss by the mean of these conditional entropies.

\begin{proof}[Proof of \cref{thm:couplings}]
We first prove the second assertion of (c). Let $q\ge2$, let $P$ be a uniform coupling of two words of length $n$ over
$\D q$, which is a probability by \cref{lem:entropy-distance}(c), and let $\sigma\in\Sym{\D n}$.
Let $(\sigma,Q)$ be admissible and $S\subseteq\D n$. For $u,v\in\D q^S$ put
$\kappa(v\mid u)=Q(\{\tau:\tau_i(u_i)=v_i\ (i\in S)\})$; for fixed $u$ these sets partition
$\Tab qn$, so $\sum_v\kappa(v\mid u)=1$. A table that matches all coordinates matches those in $S$,
so $\mm\sigma Q(x,y)\le\kappa(Y_{\sigma,S}(x,y)\mid X_S(x,y))$. The function
$\mu(v,u)=\kappa(v\mid u)P_{X_S}(u)$ is nonnegative with total mass $1$ and positive at the values
of $(Y_{\sigma,S},X_S)$ on the support of $P$. \Cref{lem:gibbs}(c) for $(Y_{\sigma,S},X_S)$ and
$\mu$, the bound on $\mm\sigma Q$ and \cref{lem:gibbs}(a) for $X_S$ give
$\ent{Y_{\sigma,S},X_S}\le\loss\sigma Q+\ent{X_S}$, that is
$\cent{Y_{\sigma,S}}{X_S}\le\loss\sigma Q$. The first assertion of (c), for $q\ge1$, is
\cref{lem:tables} together with $\Delta_S=\cent{Y_{\sigma,S}}{X_S}$ (\cref{lem:block-cost}(b)).

A defect bound. If $P$ is a uniform coupling over $\D q$ with $q\ge1$, $\sigma\in\Sym{\D n}$ and
$c$ is a real number with $\Delta_I\le c$ for every $I$, then
$\min_J\vi{X_I}{Y_J}\le\vi{X_I}{Y_{\sigma(I)}}=2\Delta_I\le2c$ by \cref{lem:block-cost}(b), and hence
$\emin P\le2c$.

Next we prove (a). Let $P$ be a uniform coupling of two bit strings of length $n$, a probability by
\cref{lem:entropy-distance}(c), and fix $\sigma\in\Sym{\D n}$. By \cref{lem:block-cost}(b),
$\hsig\sigma=2^{-n}\sum_S\Delta_S$. For $S\subseteq\D n$ let $Z_S=(\Zs\sigma_i)_{i\in S}$. Since
$y_{\sigma(i)}=\Zs\sigma_i(x,y)+x_i$ in $\D2$, the pair $(Z_S,X_S)$ determines
$(Y_{\sigma,S},X_S)$, and $\Zs\sigma$ determines $Z_S$; by \cref{lem:gibbs}(b),(d),
\[
\ent{Y_{\sigma,S},X_S}\le\ent{Z_S,X_S}\le\ent{Z_S}+\ent{X_S}\le\ent{\Zs\sigma}+\ent{X_S},
\]
so $\Delta_S\le\ent{\Zs\sigma}$ for every $S$. Averaging over $S$ gives $\hsig\sigma\le\ent{\Zs\sigma}$,
and the defect bound with $c=\ent{\Zs\sigma}$ gives $\emin P\le2\ent{\Zs\sigma}$. For the upper
bound let $Q$ be given by \cref{lem:tables} and put
$Q'(z)=Q(\{\tau:\tau_i(0)=z_i\ (i\in\D n)\})$ for $z\in\Om n$. A permutation $p$ of $\D2$
satisfies $p(1)=p(0)+1$, hence $p(a)=p(0)+a$, and so $p(a)=b$ if and only if $p(0)=a+b$. Hence
$\mm\sigma Q(x,y)=Q'(\Zs\sigma(x,y))$. The function $Q'$ is a probability on $\Om n$, since the sets
in its definition partition $\Tab2n$, and it is positive at $\Zs\sigma(x,y)$ whenever $P(x,y)>0$.
\Cref{lem:gibbs}(c) gives $\ent{\Zs\sigma}\le\loss\sigma Q\le8\,\hsig\sigma$. Finally let $\pi$ be
given by \cref{cor:one-permutation-entropy}. By \cref{lem:block-cost}(b),
$2\Delta_S=\vi{X_S}{Y_{\pi(S)}}\le312\,\emin P$, so $\hsig\pi\le156\,\emin P$ and
$\ent{\Zs\pi}\le8\cdot156\,\emin P\le1872\,\emin P$.

Finally we prove (b). Let $q\ge2$ and let $P$ be a uniform coupling over $\D q$. If $(\pi,Q)$ is
admissible, then (c) and \cref{lem:block-cost}(b) give $\Delta_I\le\loss\pi Q$ for every $I$, and the
defect bound gives $\emin P\le2\loss\pi Q$. Let $\pi$ be given by \cref{cor:one-permutation-entropy}
and $Q$ by \cref{lem:tables} for $\sigma=\pi$, so that $(\pi,Q)$ is admissible and
$\vi{X_I}{Y_{\pi(I)}}\le312\,\emin P$ for every $I$. By \cref{lem:block-cost}(b),
$2\Delta_S=\vi{X_S}{Y_{\pi(S)}}\le312\,\emin P$, so $2^{-n}\sum_S\Delta_S\le156\,\emin P$ and
$\loss\pi Q\le8\cdot156\,\emin P\le1872\,\emin P$.
\end{proof}

\begin{definition}\label{def:kernels}
Let $n\in\N$. A \emph{kernel} on $\Om n$ is a function $K\colon\Om n\times\Om n\to\R$; it is
\emph{doubly stochastic} if $K\ge0$ and
\[
\sum_{y\in\Om n}K(x,y)=1\quad(x\in\Om n),\qquad\sum_{x\in\Om n}K(x,y)=1\quad(y\in\Om n).
\]
The \emph{identity kernel} is $\Id(x,y)=\ind{y=x}$. For kernels $K,L$ the kernel $\kc KL$, which
runs $L$ first and then $K$, is
\[
(\kc KL)(x,z)=\sum_{y\in\Om n}L(x,y)K(y,z).
\]
The \emph{law} of $K$ is $\klaw K(x,y)=2^{-n}K(x,y)$ on $\Om n\times\Om n$, and the \emph{defect}
of $K$ is $\emin K=\emin{\klaw K}$ (\cref{def:coupling}). A \emph{coupling} of the kernels $K$ and
$L$ is a function $C\colon\Om n\times(\Om n\times\Om n)\to\R$ with $C\ge0$ and
\[
\sum_{y'\in\Om n}C(x;y,y')=K(x,y),\qquad\sum_{y\in\Om n}C(x;y,y')=L(x,y')\qquad(x,y,y'\in\Om n).
\]
For a coupling $C$ let $\ent{Y\xor Y'}_C$ be the entropy to base $2$ of the observable
$(x,y,y')\mapsto y+y'$ under the function $(x,y,y')\mapsto2^{-n}C(x;y,y')$ on
$\Om n\times\Om n\times\Om n$, the sum taken in $\Om n$. The \emph{kernel distance} of $K$ and $L$
is
\[
\kd KL=\frac1n\inf_C\ent{Y\xor Y'}_C,
\]
the infimum running over all couplings $C$ of $K$ and $L$, with the conventions of
\cref{sec:conventions} for an empty infimum and for $n=0$.
\end{definition}
% Lean: Statements.IsDoublyStochasticKernel, Statements.identityKernel, Statements.kernelComp, Statements.kernelLaw, Statements.IsKernelCoupling, Statements.kernelDistance, Statements.meanMinVariationOfInformation (B0139/Statements/Main.lean)

Distinct doubly stochastic kernels can have kernel distance zero; an example follows
\cref{cor:zero-defect}, which describes the couplings with $\emin P=0$.

\begin{corollary}\label{cor:zero-defect}
\begin{enumerate}[label=(\alph*)]
\item Let $q,n\in\N$ with $q\ge2$ and let $P$ be a uniform coupling of two words of length $n$
  over $\D q$. Then $\emin P=0$ if and only if there are $\pi\in\Sym{\D n}$ and $\tau\in\Tab qn$
  with $y_{\pi(i)}=\tau_i(x_i)$ for all $i\in\D n$ and all $x,y\in\Wd qn$ with $P(x,y)>0$.
\item Let $n\in\N$ and let $K$ be a doubly stochastic kernel on $\Om n$. Then $\emin K=0$ if and
  only if there are $\sigma\in\Sym{\D n}$ and $z\in\Om n$ with $K(x,y)=\ind{y=\Tp\sigma x+z}$ for
  all $x,y\in\Om n$, where $(\Tp\sigma x)_j=x_{\sigma^{-1}(j)}$ (\cref{def:coordinates}).
\end{enumerate}
\end{corollary}
% Lean: cor_zero_defect, nonneg_meanMinVariationOfInformation, matchMass_le_one (P0031Entropy/Coupling.lean), perm_fin_two_eq_add, cor_zero_defect_kernel (P0031Entropy/Kernels.lean), perm_fin_two_apply, meanMin_le_of_condEntropyExcess_le (B0139/Coupling/Main.lean), isUniformCoupling_kernelLaw, isDoublyStochasticKernel_deterministicKernel (B0139/Sofic/Kernel.lean)

\begin{proof}
(a) By \cref{lem:entropy-distance}(c), $P$ is a probability. Every conditional entropy $\cent UV$
under $P$ is nonnegative, because $(U,V)$ determines $V$ (\cref{lem:gibbs}(b)); hence
$\emin P\ge0$. For a probability $Q$ on $\Tab qn$, $\mm\pi Q(x,y)\le\sum_\tau Q(\tau)=1$.

Suppose $\emin P=0$, and let $(\pi,Q)$ be the admissible pair of \cref{thm:couplings}(b) with
$\loss\pi Q\le1872\,\emin P=0$. Every term $P(x,y)(-\logt\mm\pi Q(x,y))$ of the loss is
nonnegative, since $0<\mm\pi Q(x,y)\le1$ when $P(x,y)>0$; so every term vanishes, and
$\mm\pi Q(x,y)=1$ whenever $P(x,y)>0$. Choose $\tau$ with $Q(\tau)>0$. If $P(x,y)>0$, the tables
that do not match $(x,y)$ along $\pi$ have total mass $1-\mm\pi Q(x,y)=0$ and $Q\ge0$, so $\tau$
matches $(x,y)$, that is $\tau_i(x_i)=y_{\pi(i)}$ for every $i$. Conversely, given $\pi$ and
$\tau$, the point mass $Q$ at $\tau$ has $\mm\pi Q(x,y)=1$ whenever $P(x,y)>0$, so $(\pi,Q)$ is
admissible with $\loss\pi Q=0$; by \cref{thm:couplings}(c) and \cref{lem:block-cost}(b), $\Delta_I\le0$
for every $I$, and the defect bound in the proof of \cref{thm:couplings} gives $\emin P\le0$.

(b) By \cref{lem:kernel-perm}(a), $\klaw K$ is a uniform coupling of two bit strings, and
$\klaw K(x,y)>0$ if and only if $K(x,y)>0$. Every permutation $p$ of $\D2$ satisfies
$p(a)=a+p(0)$. Suppose $\emin K=0$, let $\pi,\tau$ be given by (a) for $\klaw K$, and put
$z_j=\tau_{\pi^{-1}(j)}(0)$. If $K(x,y)>0$, then $y_{\pi(i)}=x_i+\tau_i(0)$ for every $i$, that is
$y=\Tp\pi x+z$. Thus the row $K(x,\cdot)$, which is nonnegative with sum $1$, vanishes outside
$\Tp\pi x+z$, and $K(x,\Tp\pi x+z)=1$. Conversely, if $K(x,y)=\ind{y=\Tp\sigma x+z}$, let $\tau_i$
be the translation $a\mapsto a+z_{\sigma(i)}$ of $\D2$; if $K(x,y)>0$, then
$y_{\sigma(i)}=x_i+z_{\sigma(i)}=\tau_i(x_i)$ for every $i$, and (a) gives $\emin K=0$.
\end{proof}

For $n>0$ and the word $\mathbf1\in\Om n$ with all letters $1$, the kernel
$F(x,y)=\ind{y=x+\mathbf1}$ is doubly stochastic, differs from $\Id$ and changes every letter of its
input, and yet $\emin F=0$ and $\kd F\Id=0$, while for every $\sigma\in\Sym{\D n}$
\[
2\sum_{x\in\Om n}\card{\{j\in\D n:(x+\mathbf1)_j\ne(\Tp\sigma x)_j\}}
=2^n\bigl(n+\card{\{j\in\D n:\sigma(j)=j\}}\bigr).
\]
Indeed $\emin F=0$ by \cref{cor:zero-defect}(b) with $\sigma=1$ and $z=\mathbf1$, the product
coupling of $F$ and $\Id$ gives positive mass only to triples with $y+y'=\mathbf1$, so that
$\kd F\Id=0$ by \cref{lem:gibbs}(d) and \cref{lem:kernel-perm}(d), and in the count a fixed point
$j$ of $\sigma$ contributes $2\cdot2^n$ while every other $j$ contributes $2^n$, because changing
the letter at $j$ exchanges $\{x:x_j+1\ne x_{\sigma^{-1}(j)}\}$ with its complement.
% Lean: flipKernel, flipKernel_eq, isDoublyStochasticKernel_flipKernel, isDoublyStochasticKernel_identityKernel, fin_two_add_one_ne, fin_two_add_one_add_one, two_mul_card_filter_ne, cor_flip_hamming, cor_flip (P0031Entropy/Kernels.lean)

\section{Rank models of sofic groups}\label{sec:groupmodels}

This section proves \cref{thm:rankmodels}. In one direction a sofic approximation gives
permutation matrices, which have at most $2^n$ nonzero minors and graph height $an$. In the other
direction \cref{thm:minors} replaces the matrices of a rank model by monomial matrices, that is by
weighted permutation matrices, at a cost in rank bounded by the excess of $\logt$ of the number of
minors over the rank and by the rank deficit. \Cref{lem:weighted-perms}(j) keeps the weights by
passing to a finite quotient of the group of weights, and \cref{lem:weighted-perms}(k) turns
permutations with a fixed fraction of moved points into a sofic approximation. The same parts finish
the proof of \cref{thm:orthmodels} in \cref{sec:orthmodels}, where the monomial matrices come from
\cref{thm:signed}.

\begin{definition}\label{def:sofic}
A group $G$ is \emph{sofic} if for every finite set $F\subseteq G$ and every real $\eps>0$ there
are $m\in\N$ with $m>0$ and a map $\sigma\colon G\to\Sym{\D m}$ with $\sigma_1=1$ such that
\[
\card{\{x\in\D m:\sigma_{gh}(x)\ne\sigma_g(\sigma_h(x))\}}\le\eps m\quad(g,h\in F),\qquad
\card{\{x\in\D m:\sigma_g(x)=x\}}\le\eps m\quad(g\in F,\ g\ne1).
\]
\end{definition}
% Lean: Statements.IsSofic (B0092/Statements/Main.lean), Statements.IsSofic (batches/B0139/B0062/Statements/Main.lean)

\begin{definition}\label{def:weighted-perm}
Let $n\in\N$, let $R$ be a semiring, $\tau\in\Sym{\D n}$ and $c\colon\D n\to R$. The \emph{weighted
permutation matrix} $W(\tau,c)\in\Mat nR$, the $n\times n$ matrices over $R$, has the entries
$W(\tau,c)_{ij}=c_j$ if $i=\tau(j)$ and $0$ otherwise, so that $W(\tau,c)e_j=c_je_{\tau(j)}$ for the
coordinate vectors $e_j$. For $X,Y\in\Mat nR$ the set of \emph{differing columns} is
$D(X,Y)=\{j\in\D n:X_{ij}\ne Y_{ij}\text{ for some }i\in\D n\}$; in this section and the next,
$D(X,Y)$ always denotes this set.
\end{definition}
% Lean: monomialMatrix, differingColumns (B0092/Sofic/Monomial.lean)

\begin{lemma}\label{lem:weighted-perms}
Let $n\in\N$, and in (a) to (h) let $\tau,\rho\in\Sym{\D n}$.
\begin{enumerate}[label=(\alph*)]
\item For a semiring $R$ and $a,b\colon\D n\to R$,
  $W(\tau,a)W(\rho,b)=W\bigl(\tau\rho,(a_{\rho(l)}b_l)_{l\in\D n}\bigr)$ and $W(1,(1)_{l})=I$. For a
  homomorphism $f\colon R\to S$ of semirings and $c\colon\D n\to R$, $W(\tau,c)^f=W(\tau,f\circ c)$.
\item Let $K$ be a field. If $c\colon\D n\to K$ has $c_j\ne0$ for every $j$, then $W(\tau,c)$ is
  monomial. Every monomial $P\in\Mat nK$ equals $W(\tau',c)$ for some $\tau'\in\Sym{\D n}$ and
  some $c\colon\D n\to K$ with $c_j\ne0$ for every $j$.
\item Let $K$ be a field, $a,b\colon\D n\to K$ and $l\in\D n$ with $a_l\ne0$. Then
  $l\in D(W(\tau,a),W(\rho,b))$ if and only if it is not the case that $\tau(l)=\rho(l)$ and
  $a_l=b_l$.
\item Let $K$ be a field. For $X,Y\in\Mat nK$, $\rk(X-Y)\le\card{D(X,Y)}$.
\item Let $K$ be a field and let $M$ be a matrix over $K$ with rows indexed by a finite set $m$ and
  columns indexed by a finite set $l$. Let $C\subseteq l$ and $r\colon l\to m$ satisfy
  $M_{r(c),c}\ne0$ for $c\in C$ and $M_{r(c'),c}=0$ for $c,c'\in C$ with $c\ne c'$. Then
  $\card C\le\rk M$.
\item Let $K$ be a field and $a,b\colon\D n\to K$ with $a_j\ne0$ for every $j$. Then
  $\card{D(W(\tau,a),W(\rho,b))}\le2\rk\bigl(W(\tau,a)-W(\rho,b)\bigr)$. For $i,j\in\D n$ with
  $i\ne j$, the transposition $\tau$ of $i$ and $j$, $\rho=1$ and $a=b=(1)_l$, the set
  $D(W(\tau,a),W(\rho,b))$ has $2$ elements and $\rk\bigl(W(\tau,a)-W(\rho,b)\bigr)=1$.
\item For a commutative ring $R$, $c,d\colon\D n\to R$ and $l\in\D n$,
  \[
  \sum_{i\in\D n}\bigl(W(\tau,c)_{il}-W(\rho,d)_{il}\bigr)^2=
  \begin{cases}(c_l-d_l)^2&\text{if }\tau(l)=\rho(l),\\c_l^2+d_l^2&\text{otherwise.}\end{cases}
  \]
\item Let $c,d\colon\D n\to\Q$ take only the values $1$ and $-1$, and put
  $D=D(W(\tau,c),W(\rho,d))$. Then
  $2\card D\le\sum_{i,j\in\D n}\bigl(W(\tau,c)_{ij}-W(\rho,d)_{ij}\bigr)^2\le4\card D$.
\item Let $U$ be a finitely generated commutative group and $T\subseteq U$ a finite set with
  $1\notin T$. There are a finite commutative group $Q$ and a homomorphism $q\colon U\to Q$ with
  $q(t)\ne1$ for every $t\in T$.
\item Let $G$ be a group, $k$ a field, $n>0$ and $S\subseteq G$ finite. Let
  $\tau\colon G\to\Sym{\D n}$ and $c\colon G\to k^{\D n}$ satisfy $c_{x,j}\ne0$ for all $x\in G$
  and $j\in\D n$, $\tau_1=1$ and $c_{1,j}=1$ for every $j$, and put $P_x=W(\tau_x,c_x)$. Then there
  are a finite set $X$ with $\card X>0$ and a map $\phi\colon G\to\Sym X$ with $\phi_1=1$ such that
  \begin{gather*}
  \card{\{x\in X:\phi_{gh}(x)\ne\phi_g(\phi_h(x))\}}\le\frac{\card{D(P_{gh},P_gP_h)}}n\card X
  \quad(g,h\in S),\\
  \frac{\card{D(P_g,I)}}n\card X\le\card{\{x\in X:\phi_g(x)\ne x\}}\quad(g\in S).
  \end{gather*}
\item Let $G$ be a group. Suppose that for every finite $F\subseteq G$ there is a real $\beta>0$
  such that for every real $\alpha>0$ there are a finite set $X$ with $\card X>0$ and a map
  $\phi\colon G\to\Sym X$ with $\phi_1=1$,
  \[
  \card{\{x\in X:\phi_{gh}(x)\ne\phi_g(\phi_h(x))\}}\le\alpha\card X\quad(g,h\in F),\qquad
  \beta\card X\le\card{\{x\in X:\phi_g(x)\ne x\}}\quad(g\in F,\ g\ne1).
  \]
  Then $G$ is sofic.
\end{enumerate}
\end{lemma}
% Lean: monomialMatrix_mul, monomialMatrix_one, monomialMatrix_map, isMonomial_monomialMatrix, exists_monomialMatrix, monomialMatrix_col_eq_iff, mem_differingColumns, mem_differingColumns_monomialMatrix, rank_sub_le_card_differingColumns, card_le_rank_of_pivots, card_differingColumns_le_three_mul_rank (B0092/Sofic/Monomial.lean), card_differingColumns_le_two_mul_rank, card_differingColumns_swap, mulVec_monomialMatrix, exists_cycle_reps, swap_sub_one_apply (P0031Rigidity/Monomial.lean), sum_sq_sub_monomialMatrix_col, differingColumns_bounds (B0092/Sofic/Orthogonal.lean), exists_hom_finite_separating, exists_perm_model (B0092/Sofic/Weights.lean), card_filter_apply_mem, isSofic_of_models (B0092/Sofic/Amplify.lean)

\begin{proof}
(a) Only $j=\rho(l)$ contributes to the entry of $W(\tau,a)W(\rho,b)$ at $(i,l)$, with the term
$a_{\rho(l)}b_l$ if $i=\tau\rho(l)$. The other two identities are read off the entries, using
$f(0)=0$.

(b) Column $j$ of $W(\tau,c)$ has its only nonzero entry $c_j$ in row $\tau(j)$. A monomial $P$ has
$P_{ij}=w_i\ne0$ for $j=\sigma(i)$ and $P_{ij}=0$ otherwise, for a permutation $\sigma$, and then
$P=W(\sigma^{-1},(w_{\sigma^{-1}(j)})_j)$.

(c) Column $l$ of $W(\tau,a)$ has the single nonzero entry $a_l$ in row $\tau(l)$; it equals column
$l$ of $W(\rho,b)$ exactly when $\tau(l)=\rho(l)$ and $a_l=b_l$.

(d) The columns of $X-Y$ outside $D(X,Y)$ vanish. (e) A vanishing combination of the columns in $C$,
read in row $r(c)$, has coefficient $0$ at $c$, so these columns are linearly independent.

(f) Let $W=W(\tau,a)$, invertible by (b), and $\gamma=\tau^{-1}\rho$. Then
$W^{-1}(W-W(\rho,b))=I-W(\gamma,c)$ for some $c\colon\D n\to K$ by (a), with $W^{-1}=W(\tau^{-1},a')$,
$a'_{\tau(j)}=a_j^{-1}$; multiplication by $W^{-1}$ preserves the rank and the set of nonzero
columns, which is $D(W,W(\rho,b))$. Column $j$ of $I-W(\gamma,c)$ is $e_j-c_je_{\gamma(j)}$. The
span of the $e_j$, $j$ in a cycle $Z$ of $\gamma$ of length $l$, is invariant, and the rank of
$I-W(\gamma,c)$ is the sum of the ranks of these blocks. If $l=1$, the block is $1-c_j$, nonzero
exactly when $j$ is a differing column. If $l\ge2$, all $l$ columns differ, and a kernel vector $v$
satisfies $v_{\gamma(j)}=c_jv_j$ for $j\in Z$, so it is determined by one coordinate and the block
has rank at least $l-1\ge l/2$. Summing over the cycles gives the inequality. For the transposition,
$W(\tau,a)-I$ has the nonzero columns $e_j-e_i$ and $e_i-e_j$ at $i$ and $j$ only.

(g) If $\tau(l)=\rho(l)$ only row $\tau(l)$ contributes; otherwise the rows $\tau(l)$ and $\rho(l)$
contribute $c_l^2$ and $d_l^2$. (h) Sum (g) over $l$: by (c) a column outside $D$ contributes $0$,
and a column of $D$ contributes $2$ if $\tau(l)\ne\rho(l)$ and $(c_l-d_l)^2=4$ otherwise.

(i) By the structure theorem for finitely generated commutative groups, $U$ is isomorphic, by some
$f$, to $\Z^a\times Q_0$ with $Q_0$ finite. Let $N$ exceed the absolute values of all free
coordinates of $f(t)$, $t\in T$, and let $q$ be $f$ followed by reduction of the free coordinates
modulo $N$, with values in $(\Z/N\Z)^a\times Q_0$. If $q(t)=1$, the free coordinates of $f(t)$ are
divisible by $N$, hence $0$, and its torsion part is trivial, so $t=1$.

(j) Let $U\le k^\times$ be generated by the weights $c_{x,l}$ with $x\in S\cup\{gh:g,h\in S\}$, and
apply (i) to $U$ and the set $T$ of these weights other than $1$. Extend $q$ to
$\bar q\colon k^\times\to Q$ by $1$ off $U$, let $X=Q\times\D n$ and
$\phi_x(z,l)=(\bar q(c_{x,l})z,\tau_x(l))$, a permutation with $\phi_1=1$. For $g,h\in S$, by (a) and
(c) the set $D(P_{gh},P_gP_h)$ consists of the $l$ for which it is not the case that
$\tau_{gh}(l)=\tau_g\tau_h(l)$ and $c_{gh,l}=c_{g,\tau_h(l)}c_{h,l}$; for the other $l$,
multiplicativity of $\bar q$ on $U$ gives $\phi_{gh}(z,l)=\phi_g(\phi_h(z,l))$ for every $z$, so the
disagreements lie in $Q\times D(P_{gh},P_gP_h)$, a set of $\card{D(P_{gh},P_gP_h)}\card X/n$ points. For $g\in S$ and $l\in D(P_g,I)$, either
$\tau_g(l)\ne l$, or $c_{g,l}\in T$ and $q(c_{g,l})\ne1$; in both cases $\phi_g$ moves every point of
$Q\times\{l\}$.

(k) Let $F$ be finite and $\eps>0$, take $\beta$ for $F$, choose $p\in\N$ with
$(1-\min(\beta,1))^p<\eps$, and take $X$ and $\phi$ for $\alpha=\eps/(p+1)$. Let $\chi_g$ act on
$X^{\D p}$ by $\phi_g$ in every coordinate, transported to $\D m$ with $m=\card X^p$. A tuple is a
disagreement of $\chi_{gh}$ and $\chi_g\chi_h$ only if one of its $p$ coordinates is a disagreement of
$\phi_{gh}$ and $\phi_g\phi_h$, so there are at most $p\alpha m\le\eps m$ of them; a fixed point of
$\chi_g$ has all coordinates fixed by $\phi_g$, so for $g\in F\setminus\{1\}$ there are at most
$(1-\min(\beta,1))^pm\le\eps m$ of them. Thus $\chi$ satisfies \cref{def:sofic} for $F$ and $\eps$.
\end{proof}

Let $G$ be a group and $(F,\eps,s)$ a finite test as in \cref{sec:conventions}.

\begin{definition}\label{def:rank-model}
Let $k$ be a field. An \emph{$(F,\eps,s)$-rank model} of $G$ over $k$ is a pair $(n,A)$ of
$n\in\N$ with $n>0$ and a map $A\colon G\to\Mat nk$ with $A_1=I$ such that
\[
\rk(A_{gh}-A_gA_h)\le\eps n\quad(g,h\in F),\qquad s_gn\le\rk(A_g-I)\quad(g\in F,\ g\ne1).
\]
\end{definition}
% Lean: Statements.SoficRankModels (B0092/Statements/Main.lean)

\begin{proof}[Proof of \cref{thm:rankmodels}]
We show that soficity implies (a) and (c), that (a) implies (b), that (c) implies (d), that (d)
implies (b), and that (b) implies soficity.

We begin with permutation matrices. Let $G$ be sofic, $k$ a field, $F\subseteq G$ finite and $\eps>0$.
Take $n$ and $\sigma$ from \cref{def:sofic} for $F$ and $\min(\eps,1/4)$, and put
$A_g=W(\sigma_g,(1)_l)\in\Mat nk$. Then $A_1=I$ and $A_gA_h=W(\sigma_g\sigma_h,(1)_l)$ by
\cref{lem:weighted-perms}(a), so by \cref{lem:weighted-perms}(c),(d)
$\rk(A_{gh}-A_gA_h)\le\eps n$ for $g,h\in F$. By \cref{lem:weighted-perms}(f) with $\rho=1$, the
number of points moved by $\sigma_g$ is at most $2\rk(A_g-I)$; for $g\in F\setminus\{1\}$ at least
$3n/4$ points are moved, so $\rk(A_g-I)\ge3n/8\ge n/4$. Each $A_g$ is monomial by
\cref{lem:weighted-perms}(b), and the converse part of \cref{thm:minors} with $b=0$ gives
$\mc{A_g}\le2^n$, so $\logt\mc{A_g}\le n$. This proves (a). If $k=K$ is a number field of degree
$d$, every embedding maps $A_g$ to the same permutation matrix over $\C$, whose Gram matrix is $I$, so
$\lgr{A_g^\sigma}=\log\det(2I)=n\log2$; every minor of $A_g$ is the image of an integer, so
$\Mv v{A_g}=1$ at every finite place. Hence $\hgt{A_g}=\frac1d\cdot\frac12dn\log2=\frac n2\log2$ for
every $g\in G$, which proves (c).

Next, (a) implies (b) and (c) implies (d): put $c_g=1/4$ for every $g$ and apply (a), respectively
(c), to a copy of $\Q$ in the universe of the fields, which is a number field; in (d),
$\frac n2\log2=an\le(a+\eps)n$.

To see that (d) implies (b), let $c$ be as in (d), $F$ finite and $\eps>0$, and take a number field $K$
and an $(F,\eps/3,c)$-rank model $(n,A)$ over $K$ with $\hgt{A_g}\le(a+\eps/3)n$ for $g\in F$. Its
product errors are at most $\eps n$. For $g\in F$, \cref{thm:height} gives
$\frac12\log\mc{A_g}\le\hgt{A_g}$, so $\log\mc{A_g}\le(\log2+\frac23\eps)n$, and since
$\log2>\frac23$, $\logt\mc{A_g}\le(1+\eps)n$.

Finally we show that (b) implies soficity. Let $c$ be as in (b); we verify the hypothesis of
\cref{lem:weighted-perms}(k). Let $F_0\subseteq G$ be finite, put
$s=(1+\sum_{g\in F_0\setminus\{1\}}c_g^{-1})^{-1}$, so that $0<s\le c_g$ for
$g\in F_0\setminus\{1\}$, let $\beta=s/2$, let $\alpha>0$ and put $t=\min(s/6244,\alpha/28101)$. Let
$S_0=F_0\cup F_0^{-1}\cup\{1\}$ and $F'=\{ab:a,b\in S_0\}$, which contains $F_0$, the products of
two elements of $F_0$, and the inverses of its elements. Take a field $k$ and an $(F',t,c)$-rank
model $(n,A)$ over $k$ with $\logt\mc{A_x}\le(1+t)n$ for $x\in F'$.

For $x\in F'$ the test at $(x,x^{-1})$ and $A_1=I$ give $\rk(I-A_xA_{x^{-1}})\le tn$, so by
subadditivity of rank $n\le tn+\rk A_x$. Let $P_1=I$, let $P_x$ for $x\in F'\setminus\{1\}$ be a
monomial matrix given by \cref{thm:minors}, with
\[
\rk(A_x-P_x)\le1560(\logt\mc{A_x}-\rk A_x)+2(n-\rk A_x)\le1560\cdot2tn+2tn=3122\,tn,
\]
and let $P_x=I$ for $x\notin F'$. By \cref{lem:weighted-perms}(b),(c) write $P_x=W(\tau_x,c'_x)$ with
nonzero weights, $\tau_1=1$ and $c'_{1,l}=1$, and let $X$ and $\phi$ be given by
\cref{lem:weighted-perms}(j) with $S=F_0$.

Let $g,h\in F_0$. The identity
\[
P_{gh}-P_gP_h=-(A_{gh}-P_{gh})+(A_{gh}-A_gA_h)+(A_g-P_g)A_h+P_g(A_h-P_h)
\]
and $g,h,gh\in F'$ give $\rk(P_{gh}-P_gP_h)\le3\cdot3122\,tn+tn=9367\,tn$, so by
\cref{lem:weighted-perms}(a),(f) $\card{D(P_{gh},P_gP_h)}\le2\cdot9367\,tn\le28101\,tn\le\alpha n$, and
\cref{lem:weighted-perms}(j) bounds the disagreements of $\phi_{gh}$ and $\phi_g\phi_h$ by
$\alpha\card X$. Let $g\in F_0\setminus\{1\}$. By \cref{lem:weighted-perms}(d),
\[
sn\le c_gn\le\rk(A_g-I)\le\rk(A_g-P_g)+\rk(P_g-I)\le3122\,tn+\card{D(P_g,I)},
\]
so $\card{D(P_g,I)}\ge(s-3122t)n\ge\frac s2n$, and \cref{lem:weighted-perms}(j) shows that $\phi_g$
moves at least $\beta\card X$ points. By \cref{lem:weighted-perms}(k), $G$ is sofic.
\end{proof}
% Lean: sofic_iff_few_minors, exists_perm_matrix_models, isSofic_of_rank_models, isMonomial_one, monomialMatrix_eq_one_iff, rank_monomialMatrix_sub_le, card_moved_le_three_mul_rank, minorCount_le_of_isMonomial, logb_minorCount_le_of_isMonomial (B0092/Sofic/Minors.lean), sofic_iff_low_height, minor_map_ringHom, conjTranspose_monomialMatrix_one, graphHeight_monomialMatrix_one, numberField_ulift_rat (B0092/Sofic/Heights.lean), sofic_rank_models (B0092/Main.lean), R0213 (B0092/Verify.lean), Statements.SoficRankModels (B0092/Statements/Main.lean)

\section{Orthogonal models of sofic and hyperlinear groups}\label{sec:orthmodels}

This section proves \cref{thm:orthmodels}. The two equivalences follow the pattern of
\cref{sec:groupmodels}: permutation matrices are rational orthogonal matrices of lattice index one,
and conversely \cref{thm:signed} replaces each matrix of an orthogonal model of small lattice index
by a signed permutation matrix, after which \cref{lem:weighted-perms}(j),(k) produce a sofic
approximation. The rank is replaced by the normalised Hilbert--Schmidt norm, which
\cref{lem:weighted-perms}(h) compares with the number of differing columns. The implication from
hyperlinearity uses the real form of a complex matrix and products of rational reflections.

\begin{definition}\label{def:orth-model}
Let $G$ be a group, $F\subseteq G$ finite, $\eps\in\R$ and $s\colon G\to\R$, with the conventions
of \cref{sec:conventions} for finite tests. An \emph{$(F,\eps,s)$-orthogonal model} of $G$ is a pair $(n,A)$ of $n\in\N$ with $n>0$ and a map
$A\colon G\to\Mat n\Q$ with $A_g\in\Ort n\Q$ for every $g\in G$ such that
\[
\hs{(A_{gh}-A_gA_h)_\R}\le\eps\quad(g,h\in F),\qquad s_g\le\hs{(A_g-I)_\R}\quad(g\in F,\ g\ne1).
\]
The condition $A_1=I$ is not part of this definition.
\end{definition}
% Lean: Statements.SoficRationalOrthogonal, Statements.hsNorm (B0092/Statements/Main.lean)

\begin{definition}\label{def:hyperlinear}
A group $G$ is \emph{hyperlinear} if for every finite set $F\subseteq G$ and every real $\eps>0$
there are $n\in\N$ with $n>0$ and a map $\theta\colon G\to\Mat n\C$ with $\theta_g\in\Un n$ for
every $g\in G$ and $\theta_1=I$ such that
\[
\hs{\theta_{gh}-\theta_g\theta_h}\le\eps\quad(g,h\in F),\qquad
\sqrt2-\eps\le\hs{\theta_g-I}\quad(g\in F,\ g\ne1).
\]
\end{definition}
% Lean: Statements.IsHyperlinear, Statements.hsNormC (B0092/Statements/Main.lean)

\subsection{Orthogonal models of small lattice index}\label{sec:orthmodels-index}

\begin{proof}[Proof of \cref{thm:orthmodels}(a),(b)]
We first record the facts on the norm that are used. For $X\in\Mat n\R$,
$\hs X=\fro X/\sqrt n$ is nonnegative, $\hs{X-Y}=\hs{Y-X}$, and the triangle inequality holds. If
$O\tr O=I$, then $(Ow)\tr(Ow)=w\tr(O\tr O)w=w\tr w$ for $w\in\R^n$, and applied to the columns of
$X$ this gives $\hs{OX}=\hs X$; if $OO\tr=I$, the same applied to $O\tr$ and the rows of $X$ gives
$\hs{XO}=\hs X$. Hence, if $YY\tr=I$ and $U\tr U=I$, the identity $XY-UV=(X-U)Y+U(Y-V)$ gives
\[
\hs{XY-UV}\le\hs{X-U}+\hs{Y-V}.\tag{$\ast$}
\]
The map $M\mapsto M_\R$ respects differences, products and the identity, and for $A\in\Ort n\Q$
we have $A_\R\tr A_\R=A_\R A_\R\tr=I$. If $c\colon\D n\to\Q$ takes only the values $1$ and $-1$,
then $W(\tau,c)\tr=W(\tau^{-1},(c_{\tau^{-1}(j)})_j)$, and \cref{lem:weighted-perms}(a) gives
$W(\tau,c)\tr W(\tau,c)=W(\tau,c)W(\tau,c)\tr=I$.

Soficity implies the condition of (a). Let $F$ be finite and $\eps>0$, take $m$ and $\sigma$ from
\cref{def:sofic} for $F$ and $\min(\eps^2/4,1/2)$, and put $A_g=W(\sigma_g,(1)_l)\in\Mat m\Q$. Then
$A_g\in\Ort m\Q$ and $A_1=I$. By \cref{lem:weighted-perms}(a), $A_g$ is the image of an integral
matrix, which maps $\Z^m$ into $\Z^m$, so $\lat{A_g}=\Z^m$ and $\idx{A_g}=1$. For $g,h\in F$,
$A_gA_h=W(\sigma_g\sigma_h,(1)_l)$, and by \cref{lem:weighted-perms}(c) the columns in which
$A_{gh}$ and $A_gA_h$ differ are the $x$ with $\sigma_{gh}(x)\ne\sigma_g(\sigma_h(x))$, at most
$\eps^2m/4$ of them; \cref{lem:weighted-perms}(h) gives
$m\hs{(A_{gh}-A_gA_h)_\R}^2\le4\cdot\eps^2m/4$, so this norm is at most $\eps$. For
$g\in F\setminus\{1\}$ at least $m/2$ points are moved by $\sigma_g$; these are the columns in
which $A_g$ and $I$ differ, and \cref{lem:weighted-perms}(h) gives
$m\hs{(A_g-I)_\R}^2\ge2\cdot m/2$, so $\hs{(A_g-I)_\R}\ge1$.

The condition of (a) implies that of (b) with $c\equiv1$, since $\log\idx{A_g}=0\le\eps n$.

The condition of (b) implies soficity. Let $c$ be as in (b); we verify the hypothesis of
\cref{lem:weighted-perms}(k). Let $F_0\subseteq G$ be finite, let $s$ be the minimum of $c$ over
$F_0\setminus\{1\}$, or $s=1$ if this set is empty, so that $s>0$ and $s\le c_g$ for $g\in F_0\setminus\{1\}$, and put $\beta=s^2/16$. Let $\alpha>0$ and
\[
b=\min\Bigl(\frac s2,\frac\alpha8,1\Bigr),\qquad r=\frac{(b/2)^2}{128\pi^2},\qquad
t=\min\Bigl(\frac b2,2r^4\Bigr),
\]
so that $128\pi^2(t/2)^{1/4}\le128\pi^2r=(b/2)^2$. Let $F'=F_0\cup\{gh:g,h\in F_0\}\cup\{1\}$ and
take an $(F',t,c)$-orthogonal model $(n,A)$ with $\log\idx{A_x}\le tn$ for $x\in F'$; write
$A^\R_x=(A_x)_\R$. The test at $(1,1)$ and $A^\R_1A^\R_1-A^\R_1=A^\R_1(A^\R_1-I)$ give
$\hs{A^\R_1-I}\le t\le b$. Put $P_x=I$ for $x=1$ and for $x\notin F'$, and for
$x\in F'\setminus\{1\}$ let $P_x\in\Mat n\Q$ be the image of the signed permutation matrix of
\cref{thm:signed} for $A_x$. Since $\idx{A_x}\ge1$ (\cref{lem:lattice-classes}),
$0\le\log\idx{A_x}/(2n)\le t/2$, and \cref{thm:signed} gives
$\hs{A^\R_x-(P_x)_\R}^2\le128\pi^2(t/2)^{1/4}\le(b/2)^2$. Thus $\hs{A^\R_x-(P_x)_\R}\le b$ for
every $x\in F'$. By \cref{lem:weighted-perms}(b), $P_x=W(\tau_x,c'_x)$ with nonzero weights, and
these are $1$ or $-1$, being the entries of $P_x$ in the positions $(\tau_x(j),j)$; from $P_1=I$
and \cref{lem:weighted-perms}(c), $\tau_1=1$ and $c'_{1,l}=1$. Then \cref{lem:weighted-perms}(j) with $S=F_0$ gives a
finite set $X$ with $\card X>0$ and $\phi\colon G\to\Sym X$ with $\phi_1=1$.

Let $g,h\in F_0$, so that $g,h,gh\in F'$. The triangle inequality and \textup{($\ast$)},
with $A^\R_h(A^\R_h)\tr=I$ and $(P_g)_\R\tr(P_g)_\R=I$, give
\[
\hs{(P_{gh}-P_gP_h)_\R}\le\hs{(P_{gh})_\R-A^\R_{gh}}+\hs{A^\R_{gh}-A^\R_gA^\R_h}
+\hs{(P_g)_\R-A^\R_g}+\hs{A^\R_h-(P_h)_\R}\le4b .
\]
As $b\le1$, the square is at most $16b$. The product $P_gP_h$ is again a weighted permutation with
weights $\pm1$ (\cref{lem:weighted-perms}(a)), so \cref{lem:weighted-perms}(h) gives
$2\card{D(P_{gh},P_gP_h)}\le16bn$, that is $\card{D(P_{gh},P_gP_h)}\le8bn\le\alpha n$, and
\cref{lem:weighted-perms}(j) bounds the disagreements of $\phi_{gh}$ and $\phi_g\phi_h$ by
$\alpha\card X$. Let $g\in F_0\setminus\{1\}$. Then
$\hs{(P_g-I)_\R}\ge\hs{A^\R_g-I}-\hs{A^\R_g-(P_g)_\R}\ge c_g-b\ge s/2$, and
\cref{lem:weighted-perms}(h) with $\rho=1$ gives $ns^2/4\le4\card{D(P_g,I)}$, so
$\card{D(P_g,I)}\ge\beta n$ and $\phi_g$ moves at least $\beta\card X$ points by
\cref{lem:weighted-perms}(j). By \cref{lem:weighted-perms}(k), $G$ is sofic.
\end{proof}

\begin{proof}[Proof of \cref{thm:orthmodels}(c)]
We use two constructions.

For $M\in\Mat n\C$ the real form $T(M)\in\Mat{2n}\R$ is the block matrix with first block row
$(\re M,-\im M)$ and second block row $(\im M,\re M)$, the two copies of $\D n$ being placed at
$i$ and at $n+i$. The identities $\re(MN)=\re M\re N-\im M\im N$ and
$\im(MN)=\re M\im N+\im M\re N$ give $T(MN)=T(M)T(N)$; clearly $T(I)=I$ and
$T(M-N)=T(M)-T(N)$. The blocks of $T(M)\tr$ are $(\re M)\tr$, $(\im M)\tr$, $-(\im M)\tr$ and
$(\re M)\tr$, which are the blocks of $T(M\adj)$, so $T(M)\tr=T(M\adj)$. Each entry $M_{ij}$
occurs in $T(M)$ as $\re M_{ij}$ twice and as $\pm\im M_{ij}$ twice, so
$\sum_{a,b}T(M)_{ab}^2=2\sum_{i,j}\abs{M_{ij}}^2$ and $\hs{T(M)}=\hs M$; for $n=0$ both norms
vanish. For $M\in\Un n$ it follows that $T(M)\tr T(M)=T(M\adj M)=I$.

For a field $K$ and $v\in K^m$ let $H(v)=I-\frac2{v\tr v}vv\tr$, with $2/0=0$ as in
\cref{sec:conventions}. Then $H(v)\tr=H(v)$, and $H(v)H(v)=I$: this is clear if $v\tr v=0$, and
otherwise $(vv\tr)(vv\tr)=(v\tr v)vv\tr$ gives $H(v)H(v)=I-2\lambda vv\tr+2\lambda vv\tr$ with
$\lambda=2/(v\tr v)$. Hence every product of matrices $H(q)$ with $q\in\Q^m$ lies in $\Ort m\Q$, and
$H(q)_\R=H(q_\R)$. Every $O\in\Mat m\R$ with $O\tr O=I$ is a product of matrices $H(v)$; we argue by
induction on the number of $j$ with $Oe_j\ne e_j$. If $O=I$, we take the empty product. Otherwise
choose $j$ with $w=Oe_j\ne e_j$ and put $v=w-e_j$. As $w$ is a unit vector different from $e_j$,
$w_j\ne1$, so $v\tr v=2-2w_j\ne0$ and $v\tr w=1-w_j$, and $H(v)w=w-v=e_j$; for $k\ne j$ with
$Oe_k=e_k$ we have $v\tr e_k=(Oe_k)\tr(Oe_j)=0$, so $H(v)e_k=e_k$. Thus $H(v)O$ satisfies the
hypothesis with fewer such columns, and $O=H(v)\bigl(H(v)O\bigr)$. For $a\ne0$ the map
$x\mapsto H(x)$ is continuous at $a$ and $\Q^m$ is dense in $\R^m$, so $\hs{H(q)_\R-H(a)}$ is
arbitrarily small for suitable $q\in\Q^m$. By induction on the length of a product, using
\textup{($\ast$)} of the proof of \cref{thm:orthmodels}(a),(b) with $X=H(q)_\R$, $U=H(a)$ and $Y$ the
image of a rational orthogonal product, we obtain: for every $O\in\Mat m\R$ with $O\tr O=I$ and
every real $\eta>0$ there is $B\in\Ort m\Q$ with $\hs{B_\R-O}<\eta$.

Now let $G$ be hyperlinear, $F\subseteq G$ finite and $\eps>0$. Take $n>0$ and $\theta$ from
\cref{def:hyperlinear} for $F$ and $\eps/3$, and put $R_g=T(\theta_g)$, so that
$R_g\tr R_g=R_gR_g\tr=I$. Let $A_1=I$, which is exact since $R_1=T(I)=I$, and for $g\ne1$ choose
$A_g\in\Ort{2n}\Q$ with $\hs{(A_g)_\R-R_g}\le\eps/9$. For $g,h\in F$,
$R_{gh}-R_gR_h=T(\theta_{gh}-\theta_g\theta_h)$ has norm at most $\eps/3$, and the triangle
inequality with \textup{($\ast$)} gives
\[
\hs{(A_{gh}-A_gA_h)_\R}\le\hs{(A_{gh})_\R-R_{gh}}+\hs{R_{gh}-R_gR_h}+\hs{R_g-(A_g)_\R}
+\hs{R_h-(A_h)_\R}\le\frac\eps9+\frac\eps3+\frac\eps9+\frac\eps9\le\eps .
\]
For $g\in F\setminus\{1\}$, $\hs{R_g-I}=\hs{T(\theta_g-I)}=\hs{\theta_g-I}\ge\sqrt2-\eps/3$, so
$\hs{(A_g-I)_\R}\ge\sqrt2-\eps/3-\eps/9\ge\sqrt2-\eps$. Thus $(2n,A)$ is an
$(F,\eps,\sqrt2-\eps)$-orthogonal model with $A_1=I$.
\end{proof}

\section{Kernel models of sofic groups}\label{sec:kernels}

This section proves \cref{thm:kernels}. The kernels of a model are compared with coordinate
permutations of bit strings: by \cref{thm:couplings} a doubly stochastic kernel $K$ with small
defect $\emin K$ is close, in the entropy of the coordinatewise sum, to some coordinate permutation
$\Tp\alpha$, and the kernel distance of two such kernels is then controlled by the number of
coordinates on which the two permutations disagree. A kernel model therefore yields an approximate
action by permutations of $\D n$, with the separation preserved, and \cref{lem:weighted-perms}(k)
turns it into a sofic approximation. The converse uses the kernels $\Pd\sigma$ of the permutations
of a sofic approximation.

Throughout this section $n\in\N$, all kernels are kernels on $\Om n$, and on $\Om n$ the
coordinatewise sum modulo $2$ is written $+$; every word is its own negative.

\subsection{Coordinate permutations}\label{sec:kernels-perms}

\begin{definition}\label{def:coordinates}
Let $n\in\N$ and $\sigma\in\Sym{\D n}$. The \emph{coordinate permutation} $\Tp\sigma\colon\Om
n\to\Om n$ is $(\Tp\sigma x)_j=x_{\sigma^{-1}(j)}$, so that the letter at position $i$ moves to
position $\sigma(i)$ and $\Tp{\sigma\tau}=\Tp\sigma\Tp\tau$ for $\sigma,\tau\in\Sym{\D n}$. Its
kernel is $\Pd\sigma(x,y)=\ind{y=\Tp\sigma x}$.
\end{definition}
% Lean: permuteCoords, permuteCoords_mul (B0139/Sofic/Entropy.lean), deterministicKernel (B0139/Sofic/Kernel.lean)

Thus $\Tp\sigma(x+x')=\Tp\sigma x+\Tp\sigma x'$, and $\Tp\sigma$ is a bijection of $\Om n$ with
inverse $\Tp{\sigma^{-1}}$.

\begin{definition}\label{def:perm-entropy}
Let $u_n(x)=2^{-n}$ for $x\in\Om n$ be the uniform law, and let $X$ be the identity observable
of $\Om n$. For $\alpha,\beta\in\Sym{\D n}$ put
\[
p(\alpha,\beta)=\ent{\Tp\alpha X+\Tp\beta X},\qquad
m(\alpha,\beta)=\card{\{i\in\D n:\alpha(i)\ne\beta(i)\}},
\]
the entropy being taken under $u_n$.
\end{definition}
% Lean: uniformLaw, permEntropy (B0139/Sofic/Entropy.lean)

\begin{lemma}\label{lem:disagreements}
Let $\alpha,\beta\in\Sym{\D n}$, and let $c$ be the number of cycles of $\beta^{-1}\alpha$, fixed
points counted as cycles.
\begin{enumerate}[label=(\alph*)]
\item $p(\alpha,\beta)=\ent{\Tp{\beta^{-1}\alpha}X+X}=n-c$.
\item $p(\alpha,\beta)\le m(\alpha,\beta)\le2\,p(\alpha,\beta)$.
\end{enumerate}
\end{lemma}
% Lean: permEntropy_eq_cycles, card_le_two_mul_permEntropy (P0031Entropy/Cycles.lean), entropyNats_uniformLaw, permEntropy_eq, filter_mul_ne_eq, permEntropy_le (B0139/Sofic/Entropy.lean)

\begin{proof}
(a) Since $\Tp{\beta^{-1}}$ is injective, \cref{lem:gibbs}(a) gives
$p(\alpha,\beta)=\ent{\Tp\gamma X+X}$ with $\gamma=\beta^{-1}\alpha$. The map $x\mapsto\Tp\gamma x+x$
is linear over $\mathbb F_2=\D2$, and its kernel consists of the words that are constant on every
cycle of $\gamma$, so it has dimension $c$ and the image has $2^{n-c}$ elements. The image of the
uniform $X$ is uniform on the image, because all fibres are translates of the kernel, so its
entropy is $n-c$.

(b) The set $M$ of indices moved by $\gamma$ has $m(\alpha,\beta)$ elements. A cycle of length $l$
contributes $l-1$ to $n-c$, and $l$ to $\card M$ if $l\ge2$; as $l-1\le l\le2(l-1)$ for $l\ge2$,
summing over the cycles gives $n-c\le\card M\le2(n-c)$.
\end{proof}

\subsection{Replacing a kernel by a coordinate permutation}\label{sec:kernels-replace}

\begin{definition}\label{def:deviation}
Let $K$ and $L$ be kernels and $\alpha\in\Sym{\D n}$. The \emph{deviation} of $K$ from $\alpha$
is $b(K,\alpha)=\ent{Y+\Tp\alpha X}$, the entropy under $\klaw K$ of the observable
$(x,y)\mapsto y+\Tp\alpha x$. The \emph{chain law} of $K$ and $L$ and the \emph{product coupling}
of $K$ and $L$ are
\[
\chi_{K,L}(x,y,z)=2^{-n}L(x,y)K(y,z),\qquad C_{K,L}(x;y,y')=K(x,y)L(x,y')
\qquad(x,y,y',z\in\Om n).
\]
For a coupling $C$ of $K$ and $L$ we write $\ent{Y\xor Y'}_C$ as in \cref{def:kernels}; it is the
entropy of $(x,y,y')\mapsto y+y'$ under the function $\mu_C(x,y,y')=2^{-n}C(x;y,y')$.
\end{definition}
% Lean: kernelDeviation, chainLaw, productCoupling, couplingLaw, couplingEntropy, kernelDistance_eq (B0139/Sofic/Kernel.lean)

The chain law describes running $L$ and then $K$ from a uniform input, so that its outer marginal
is $\klaw{\kc KL}$. The next lemma is the analogue for kernels of \cref{lem:weighted-perms}: the
deviations are subadditive under composition, and up to the deviations the kernel distance of two
kernels is the entropy $p$ of \cref{def:perm-entropy}.

\begin{lemma}\label{lem:kernel-perm}
Let $K$ and $L$ be doubly stochastic kernels and $\alpha,\beta,\sigma,\tau\in\Sym{\D n}$.
\begin{enumerate}[label=(\alph*)]
\item $\klaw K$ is a probability and a uniform coupling of two bit strings of length $n$, and
  $\kc KL$ is doubly stochastic. The kernel $\Pd\sigma$ is doubly stochastic,
  $\kc{\Pd\sigma}{\Pd\tau}=\Pd{\sigma\tau}$ and $\Id=\Pd1$. The product coupling $C_{K,L}$ is a
  coupling of $K$ and $L$, and $\mu_C$ is a probability for every coupling $C$ of $K$ and $L$.
\item There is $\alpha\in\Sym{\D n}$ with $b(K,\alpha)\le1872\,\emin K$.
\item $b(\kc KL,\alpha\beta)\le b(K,\alpha)+b(L,\beta)$.
\item $\kd KL\ge0$. If $n>0$, then $n\kd KL\le\ent{Y\xor Y'}_C$ for every coupling $C$ of $K$ and
  $L$, and
  \[
  p(\alpha,\beta)-b(K,\alpha)-b(L,\beta)\le n\kd KL\le b(K,\alpha)+p(\alpha,\beta)+b(L,\beta),
  \qquad b(L,\alpha)-b(K,\alpha)\le n\kd KL .
  \]
\item $b(\Pd\sigma,\sigma)=0$ and $\emin{\Pd\sigma}=0$.
\item If $n>0$, then $\kd{\Pd\alpha}{\Pd\beta}\,n\le m(\alpha,\beta)\le2\,n\kd{\Pd\alpha}{\Pd\beta}$.
\end{enumerate}
\end{lemma}
% Lean: isLaw_kernelLaw, isUniformCoupling_kernelLaw, isDoublyStochasticKernel_kernelComp, deterministicKernel, isDoublyStochasticKernel_deterministicKernel, isDoublyStochasticKernel_permuteCoords, kernelComp_deterministicKernel, kernelComp_permuteCoords, identityKernel_eq, isKernelCoupling_productCoupling, isLaw_couplingLaw, law_couplingLaw_fst, law_couplingLaw_left, law_couplingLaw_right, law_chainLaw_outer, law_chainLaw_first, law_chainLaw_second, isLaw_chainLaw, exists_kernelDeviation_le, kernelDeviation_kernelComp_le, permEntropy_le_coupling, couplingEntropy_le, kernelDeviation_le_coupling, couplingEntropy_nonneg, mul_kernelDistance_eq, mul_kernelDistance_le, le_mul_kernelDistance, mul_kernelDistance_le_permEntropy, permEntropy_le_mul_kernelDistance, kernelDeviation_le_mul_kernelDistance, kernelDistance_nonneg, kernelDeviation_permuteCoords, meanMinVariationOfInformation_nonneg, meanMinVariationOfInformation_permuteCoords (B0139/Sofic/Kernel.lean), entropyNats_comp_eq (B0139/Sofic/Entropy.lean), kernelDistance_permuteCoords_le, card_le_kernelDistance_permuteCoords (B0139/Sofic/Main.lean), card_le_two_mul_kernelDistance_permuteCoords (P0031Entropy/Cycles.lean)

\begin{proof}
(a) The row and column sums of $\klaw K$ are $2^{-n}$ and those of $\kc KL$ are $1$, because those
of $K$ and $L$ are $1$. The kernel $\Pd\sigma$ has a single entry $1$ in each row and each column,
$(\kc{\Pd\sigma}{\Pd\tau})(x,z)=\sum_y\ind{y=\Tp\tau x}\ind{z=\Tp\sigma y}=\ind{z=\Tp{\sigma\tau}x}$,
and $\Tp1$ is the identity. The marginal conditions for $C_{K,L}$ are the row sums of $L$ and of
$K$, and $\mu_C$ has total mass $2^{-n}\sum_x\sum_yK(x,y)=1$. The entropy of an observable of some
coordinates of a triple depends only on their law; by the marginal conditions and the row and
column sums of $K$ and $L$, the laws of $x$, $(x,y)$ and $(x,y')$ under $\mu_C$ are $u_n$,
$\klaw K$ and $\klaw L$, and those of $(x,z)$, $(y,z)$ and $(x,y)$ under $\chi_{K,L}$ are
$\klaw{\kc KL}$, $\klaw K$ and $\klaw L$. These facts are used in (c) and (d).

(b) By (a), \cref{thm:couplings}(a) applies to $\klaw K$ and gives $\alpha$ with
$\ent{\Zs\alpha}\le1872\,\emin K$. Since
$(y+\Tp\alpha x)_{\alpha(i)}=y_{\alpha(i)}+x_i=\Zs\alpha_i(x,y)$, the observable $Y+\Tp\alpha X$ is
the image of $\Zs\alpha$ under the bijection $\Tp\alpha$, and \cref{lem:gibbs}(a) gives
$b(K,\alpha)=\ent{\Zs\alpha}$.

(c) Under $\chi_{K,L}$, $z+\Tp{\alpha\beta}x=(z+\Tp\alpha y)+\Tp\alpha(y+\Tp\beta x)$. By
\cref{lem:gibbs}(d),(a), the entropy of the left-hand side, which is $b(\kc KL,\alpha\beta)$, is at
most the sum of the entropies of $z+\Tp\alpha y$ and $y+\Tp\beta x$, which are $b(K,\alpha)$ and
$b(L,\beta)$.

(d) Let $C$ be a coupling of $K$ and $L$. Under $\mu_C$,
\[
\begin{aligned}
\Tp\alpha x+\Tp\beta x&=\bigl((y+\Tp\alpha x)+(y+y')\bigr)+(y'+\Tp\beta x),\\
y+y'&=\bigl((y+\Tp\alpha x)+(\Tp\alpha x+\Tp\beta x)\bigr)+(y'+\Tp\beta x),\\
y'+\Tp\alpha x&=(y+y')+(y+\Tp\alpha x),
\end{aligned}
\]
and subadditivity (\cref{lem:gibbs}(d)) gives
$p(\alpha,\beta)\le b(K,\alpha)+\ent{Y\xor Y'}_C+b(L,\beta)$,
$\ent{Y\xor Y'}_C\le b(K,\alpha)+p(\alpha,\beta)+b(L,\beta)$ and
$b(L,\alpha)\le\ent{Y\xor Y'}_C+b(K,\alpha)$. The couplings form a nonempty set, containing
$C_{K,L}$ by (a), on which $\ent{Y\xor Y'}_C\ge0$ by (a) and \cref{lem:gibbs}(d). So for $n>0$,
$n\kd KL$ is the infimum of a nonempty set bounded below by $0$; hence $\kd KL\ge0$,
$n\kd KL\le\ent{Y\xor Y'}_C$ for every $C$, and $n\kd KL$ is at least every common lower bound of
the $\ent{Y\xor Y'}_C$. For $n=0$, $\kd KL=0$. The first and third inequalities give the lower
bounds, and the second with $C=C_{K,L}$ gives the upper bound.

(e) Under $\klaw{\Pd\sigma}$ every pair of positive mass has $y=\Tp\sigma x$, so
$y+\Tp\sigma x=0$ and $\Zs\sigma=0$ there; \cref{lem:gibbs}(d) gives $b(\Pd\sigma,\sigma)=0$, and
\cref{thm:couplings}(a) gives $\emin{\Pd\sigma}\le2\ent{\Zs\sigma}=0$, while
$\emin{\Pd\sigma}\ge0$ because every conditional entropy is nonnegative (\cref{lem:gibbs}(b)).

(f) By (e), the deviations of $\Pd\alpha$ from $\alpha$ and of $\Pd\beta$ from $\beta$ vanish.
The upper bound of (d) and \cref{lem:disagreements}(b) give
$n\kd{\Pd\alpha}{\Pd\beta}\le p(\alpha,\beta)\le m(\alpha,\beta)$, and the lower bound of (d) and
\cref{lem:disagreements}(b) give $m(\alpha,\beta)\le2p(\alpha,\beta)\le2n\kd{\Pd\alpha}{\Pd\beta}$.
\end{proof}

\subsection{Finite tests and the first two equivalences}\label{sec:kernels-two}

\begin{definition}\label{def:kernel-model}
Let $G$ be a group, $F\subseteq G$ finite, $\eps\in\R$ and $s\colon G\to\R$, with the conventions
of \cref{sec:conventions} for finite tests. An \emph{$(F,\eps,s)$-kernel model}
of $G$ is a pair $(n,K)$ of $n\in\N$ with $n>0$ and a map $g\mapsto K_g$ from $G$ to the doubly
stochastic kernels on $\Om n$ with $K_1=\Id$ such that
\[
\kd{\kc{K_g}{K_h}}{K_{gh}}\le\eps\quad(g,h\in F),\qquad s_g\le\kd{K_g}{\Id}\quad(g\in F,\ g\ne1).
\]
\end{definition}
% Lean: Statements.SoficIffDoublyStochasticKernelModels, Statements.kernelDistance, Statements.kernelComp, Statements.identityKernel (B0139/Statements/Main.lean)

We prove \cref{thm:kernels}(a),(b). Let $G$ be a group.

Step 1: from a sofic approximation to kernels. Let $G$ be sofic, $F\subseteq G$ finite and
$\eps>0$. By \cref{def:sofic} for $F$ and $\min(\eps,1/4)$ there are $n>0$ and
$\sigma\colon G\to\Sym{\D n}$ with $\sigma_1=1$, at most $\min(\eps,1/4)\,n$ points $x$ with
$\sigma_{gh}(x)\ne\sigma_g(\sigma_h(x))$ for $g,h\in F$, and at most $\min(\eps,1/4)\,n$ fixed
points of $\sigma_g$ for $g\in F\setminus\{1\}$. Put $K_g=\Pd{\sigma_g}$. By
\cref{lem:kernel-perm}(a),(e), every $K_g$ is doubly stochastic, $K_1=\Id$ and $\emin{K_g}=0$ for
every $g\in G$. For $g,h\in F$, $\kc{K_g}{K_h}=\Pd{\sigma_g\sigma_h}$, and
\cref{lem:kernel-perm}(f) gives
$n\kd{\kc{K_g}{K_h}}{K_{gh}}\le m(\sigma_g\sigma_h,\sigma_{gh})\le\eps n$. For
$g\in F\setminus\{1\}$, $m(\sigma_g,1)\ge3n/4$, and \cref{lem:kernel-perm}(f) gives
$3n/4\le2n\kd{K_g}\Id$, so $\kd{K_g}\Id\ge3/8\ge1/4$. This is the condition of (a).

Step 2: the condition of (a) implies that of (b), with $c\equiv1/4$, since
$\emin{K_g}=0\le\eps n$.

Step 3: two estimates. Let $n>0$, let $K_g,K_h,K_{gh}$ be doubly stochastic kernels with
$\kd{\kc{K_g}{K_h}}{K_{gh}}\le\eps$, and let $\rho,\rho',\rho''\in\Sym{\D n}$ and $t\in\R$ satisfy
$b(K_g,\rho)\le tn$, $b(K_h,\rho')\le tn$ and $b(K_{gh},\rho'')\le tn$. By
\cref{lem:disagreements}(b), \cref{lem:kernel-perm}(d) for $\kc{K_g}{K_h}$ and $K_{gh}$, and
\cref{lem:kernel-perm}(c),
\[
m(\rho\rho',\rho'')\le2p(\rho\rho',\rho'')\le2\bigl(n\eps+b(\kc{K_g}{K_h},\rho\rho')+b(K_{gh},\rho'')\bigr)
\le2(\eps+3t)\,n .
\]
If moreover $s\in\R$ satisfies $s\le\kd{K_g}\Id$, then the upper bound of
\cref{lem:kernel-perm}(d) for $K_g$ and $\Id=\Pd1$, with $b(\Pd1,1)=0$, and
\cref{lem:disagreements}(b) give $sn\le n\kd{K_g}\Id\le tn+p(\rho,1)\le tn+m(\rho,1)$, that is
$(s-t)n\le m(\rho,1)$.

Step 4: the condition of (b) implies soficity. Let $c$ be as in (b); we verify the hypothesis of
\cref{lem:weighted-perms}(k). Let $F_0\subseteq G$ be finite, and let $c_0>0$ be the minimum of $c$
over $F_0\setminus\{1\}$, or $c_0=1$ if this set is empty. Let $\alpha>0$, put
\[
\eta=\min\Bigl(\frac\alpha{16851},\frac{c_0}{3744}\Bigr)>0,\qquad F'=F_0\cup\{gh:g,h\in F_0\},
\]
and let $(n,K)$ be an $(F',\eta,c)$-kernel model with $\emin{K_g}\le\eta n$ for $g\in F'$. Let
$\sigma_1=1$, and for $x\ne1$ let $\sigma_x$ satisfy $b(K_x,\sigma_x)\le1872\,\emin{K_x}$
(\cref{lem:kernel-perm}(b)). Then $b(K_x,\sigma_x)\le1872\eta n$ for every $x\in F'$, for $x=1$
because $K_1=\Pd1$ and $b(\Pd1,1)=0$. For $g,h\in F_0$, Step~3 with $t=1872\eta$ gives
\[
\card{\{x\in\D n:\sigma_{gh}(x)\ne\sigma_g(\sigma_h(x))\}}=m(\sigma_g\sigma_h,\sigma_{gh})
\le2(\eta+3\cdot1872\eta)\,n\le16851\,\eta n\le\alpha n,
\]
and for $g\in F_0\setminus\{1\}$, Step~3 with $s=c_g\ge c_0$ and $1872\eta\le c_0/2$ gives
$\card{\{x:\sigma_g(x)\ne x\}}=m(\sigma_g,1)\ge c_0n/2$. As $\sigma_1=1$ and $n>0$, the hypothesis of
\cref{lem:weighted-perms}(k) holds with $\beta=c_0/2$ and the set $\D n$, and $G$ is sofic.

Steps 1, 2 and 4 prove (a) and (b).

For a countable group $G$ the finite tests can be replaced by one sequence of kernel models: $G$
is sofic if and only if there are $n_k\in\N$ with $n_k>0$ and maps $g\mapsto K_{k,g}$ from $G$ to
the doubly stochastic kernels on $\Om{n_k}$, for $k\in\N$, such that $K_{k,1}=\Id$ for every $k$,
$\kd{\kc{K_{k,g}}{K_{k,h}}}{K_{k,gh}}\to0$ as $k\to\infty$ for all $g,h\in G$, for every $g\ne1$
there is $c>0$ with $c\le\kd{K_{k,g}}\Id$ for all sufficiently large $k$, and
$\emin{K_{k,g}}/n_k\to0$ as $k\to\infty$ for every $g\in G$. Indeed, if $G$ is sofic, Step~1 for
$F_k=\{g_0,\dots,g_k\}$, where $k\mapsto g_k$ is a surjection of $\N$ onto $G$, and $\eps=1/(k+1)$
gives such kernels, with vanishing defects, product errors that are nonnegative
(\cref{lem:kernel-perm}(d)) and at most $1/(k+1)$ for $k\ge\max(i,j)$ at $(g_i,g_j)$, and
separation $1/4$ at $g_i\ne1$ for $k\ge i$. Conversely, with $c_g$ as in the hypothesis for
$g\ne1$, a finite $F$ and $\eps>0$, for all large $k$ the product errors on $F\times F$ are at most
$\eps$, $c_g\le\kd{K_{k,g}}\Id$ for $g\in F\setminus\{1\}$, and $\emin{K_{k,g}}/n_k<\eps$, and
therefore $\emin{K_{k,g}}\le\eps n_k$, for $g\in F$; so the condition of (b) holds and $G$ is
sofic by Step~4.
% Lean: cor_countable (P0031Entropy/Sofic.lean), SoficIffDoublyStochasticKernelSequences, soficIffDoublyStochasticKernelSequences, kernels_of_isSofic, isSofic_of_kernels (B0139/Sofic/Main.lean)

\subsection{Testing only generators}\label{sec:kernels-generators}

We prove \cref{thm:kernels}(c). Let $G$ be a group and $S\subseteq G$ a finite set that generates
$G$ as a monoid. The permutations attached to elements outside $S$ are products along words in
$S$, and the following estimate controls their deviations.

Step 1: words. Let $n>0$, let $g\mapsto K_g$ be a map from $G$ to the doubly stochastic kernels
with $K_1=\Id$, let $\tau\colon G\to\Sym{\D n}$, let $F'\subseteq G$ be finite with $S\subseteq F'$,
and let $\eta,t\in\R$ satisfy $\kd{\kc{K_g}{K_h}}{K_{gh}}\le\eta$ for $g,h\in F'$ and
$b(K_s,\tau_s)\le tn$ for $s\in S$. If $s_1,\dots,s_k\in S$ and every prefix product
$s_1\cdots s_j$, $0\le j\le k$, lies in $F'$, then
\[
b(K_{s_1\cdots s_k},\tau_{s_1}\cdots\tau_{s_k})\le k(\eta+t)\,n .
\]
For $k=0$ the left-hand side is $b(\Pd1,1)=0$ (\cref{lem:kernel-perm}(e)). For the inductive step
let $g=s_1\cdots s_k$, $\rho=\tau_{s_1}\cdots\tau_{s_k}$ and $s=s_{k+1}$; then $g,s\in F'$, and the
last inequality of \cref{lem:kernel-perm}(d) for $\kc{K_g}{K_s}$ and $K_{gs}$, followed by
\cref{lem:kernel-perm}(c), gives
\[
b(K_{gs},\rho\tau_s)\le b(\kc{K_g}{K_s},\rho\tau_s)+n\kd{\kc{K_g}{K_s}}{K_{gs}}
\le b(K_g,\rho)+b(K_s,\tau_s)+\eta n\le(k+1)(\eta+t)n .
\]

Step 2: the equivalence. If $G$ is sofic, Step~1 of \cref{sec:kernels-two} with $c\equiv1/4$ gives
the condition of (c), since the defects vanish. Conversely let $c$ be as in (c); we verify the
hypothesis of \cref{lem:weighted-perms}(k). Let $F_0\subseteq G$ be finite and $c_0$ as in Step~4
of \cref{sec:kernels-two}. Choose for every $g\in G$ a finite sequence $w_g$ of elements of $S$
with product $g$. Let $F''=F_0\cup\{gh:g,h\in F_0\}$, let $F'$ be the union of $S$ and of all
prefix products of the $w_g$, $g\in F''$, the empty and the full prefix included, so that
$F''\subseteq F'$, and let $R$ be the largest length of the $w_g$, $g\in F''$, or $R=0$ if $F''$ is
empty. Let $\alpha>0$ and put
\[
t_0=1873(R+1),\qquad\eta=\min\Bigl(\frac\alpha{3(1+3t_0)},\frac{c_0}{2t_0}\Bigr)>0 .
\]
Let $(n,K)$ be an $(F',\eta,c)$-kernel model with $\emin{K_s}\le\eta n$ for $s\in S$. For $s\in G$
let $\tau_s$ be given by \cref{lem:kernel-perm}(b) for $K_s$, so that $b(K_s,\tau_s)\le1872\eta n$
for $s\in S$. Let $\sigma_1=1$ and, for $g\ne1$, let $\sigma_g$ be the product of the $\tau_s$
along $w_g$. For $g\in F''$, $b(K_g,\sigma_g)\le t_0\eta n$: for $g=1$ the left-hand side is $0$,
and otherwise Step~1 with $t=1872\eta$ gives at most $1873R\eta n$. For $g,h\in F_0$, Step~3 of
\cref{sec:kernels-two} with $t=t_0\eta$ gives
$m(\sigma_g\sigma_h,\sigma_{gh})\le2(\eta+3t_0\eta)n\le\alpha n$, and for $g\in F_0\setminus\{1\}$
it gives $m(\sigma_g,1)\ge(c_g-t_0\eta)n\ge c_0n/2$. As in Step~4 of \cref{sec:kernels-two},
\cref{lem:weighted-perms}(k) shows that $G$ is sofic.

A finite set $A$ that generates $G$ as a group yields the monoid generating set $A\cup A^{-1}$, so
by (c), $G$ is sofic if and only if there is a separation function $c$ such that for every finite
$F\subseteq G$ and every real $\eps>0$ there is an $(F,\eps,c)$-kernel model $(n,K)$ of $G$ with
$\emin{K_s}\le\eps n$ for all $s\in A\cup A^{-1}$.
% Lean: cor_group_generators (P0031Entropy/Sofic.lean), soficIffDoublyStochasticKernelsGenerators (B0139/Sofic/Main.lean)

Batch \texttt{B0062} of~\cite{clarelab2026math} proves in Lean that the groups
$\mathrm{EL}_4(\Z[V])$ and $\mathrm{EL}_4(\mathbb F_\ell[V])$, $\ell$ prime, of Li recalled in
\cref{sec:intro-groups} are not sofic, for the following group $V$. Let $e_0,e_1,e_2$ be the
standard basis of $\Z[1/2]^3$, and let $H$ be the group of triples $(v,t,z)$ with
$v\in\Z[1/2]^3$, $t\in\Z[1/2]$ and $z\in\Z[1/2]^3/\Z e_0$, with product
$(v,t,z)(v',t',z')=(v+v',t+t',z+z'+[t'v])$, where $[w]$ is the class of $w$. Let $U=H\rtimes\Z$,
the generator of $\Z$ acting by $(v,t,z)\mapsto(2v,t/2,z)$, and $V=U\rtimes F_4$, the $i$-th free
generator fixing $\Z$ and acting on $H$ by $(v,t,z)\mapsto(A_iv,t,A_iz)$, where
$A_1,\dots,A_4\in\Mat3{\Z[1/2]}$ fix $e_0$ and send $(e_1,e_2)$ to $(e_1-e_2,e_2)$, $(e_1,e_2-e_1)$,
$(e_1/2,2e_2)$ and $(e_1+e_0/2,e_2)$. For a ring $R$, $\mathrm{EL}_4(R)$ is the subgroup of the
invertible $4\times4$ matrices over $R$ generated by the matrices $I+rE_{ij}$ with $i\ne j$ and
$r\in R$, $E_{ij}$ being the matrix unit. Since these groups are not sofic, \cref{thm:kernels}
shows that none of its three conditions holds for $\mathrm{EL}_4(\Z[V])$ or for any
$\mathrm{EL}_4(\mathbb F_\ell[V])$, $\ell$ prime, the third for every finite set $S$ that generates
the group as a monoid.
% Lean: HasExactKernelModels, HasKernelModels, HasKernelModelsAt, no_kernel_models_of_not_isSofic, cor_no_kernel_models_int, cor_no_kernel_models_zmod (P0031Entropy/Sofic.lean), linearSoficNotSofic, linearSoficNotSoficFiniteField (batches/B0139/B0062/Main.lean), Statements.V, Statements.EL (batches/B0139/B0062/Statements/Main.lean)

\section{An open question}\label{sec:open}

Let $n,t\in\N$ with $2t\le n$. Over every field the matrix $S$ of \cref{prop:shear} has
$5^t2^{n-2t}$ nonzero minors and satisfies $\rk(S-P)\ge t$ for every monomial matrix $P$. Does
every invertible matrix $A\in\Mat n{\mathbb F_2}$ with $\rk(A-P)\ge t$ for every monomial matrix
$P\in\Mat n{\mathbb F_2}$ satisfy $\mc A\ge5^t2^{n-2t}$? Over $\mathbb F_3$ the matrix $A$ of
\cref{prop:ternary}(b), with $n=4$ and $t=2$, has $24<5^2$ nonzero minors.
% Lean: cor_shear_minorCount (P0031/Count.lean), cor_shear_rank_distance (P0031/Shear.lean), cor_ternary (P0031/Ternary.lean)

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to a numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. The main theorems
\cref{thm:pairing,thm:height} and the result \texttt{R0077} contained in \cref{thm:minors} are of
batch \texttt{B0034}, \cref{thm:rigidity,thm:rankmodels,thm:signed,thm:orthmodels} are of batch
\texttt{B0092}, and \cref{thm:kernels} and the result \texttt{R0337} contained in
\cref{thm:couplings} are of batch \texttt{B0139} of \cite{clarelab2026math}, each also stated in
the Lake project of \cite{li2026math} built on that batch; the other clauses of
\cref{thm:minors,thm:couplings} are proved in the projects named in their rows. The declarations of every
other statement are those of the batches and projects named in its row; the row of
\cref{prop:one-permutation} names declarations of batches \texttt{B0139} and \texttt{B0034}.

A path such as \texttt{B0034/Comb/RankFn.lean} denotes the file
\path{batches/B0034/B0034/Comb/RankFn.lean} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, the commit of the tag \texttt{B0034}, and the names in it are relative
to the namespace \texttt{B0034}. A path such as \texttt{B0092/Rigidity/Main.lean} denotes the file
\path{batches/B0092/B0092/Rigidity/Main.lean} at commit \texttt{\StrLeft{\revB}{8}}, the commit of
the tag \texttt{B0092}, with names relative to \texttt{B0092}, and a path such as
\texttt{B0139/Coupling/Main.lean} the file \path{batches/B0139/B0139/Coupling/Main.lean} at commit
\texttt{\StrLeft{\revC}{8}}, the commit of the tag \texttt{B0139}, with names relative to
\texttt{B0139}. A path such as \path{batches/B0139/B0062/Statements/Main.lean} denotes that file of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revC}{8}}, with names relative to
\texttt{B0062}. The paths beginning with \texttt{P0031/}, \texttt{P0031Rigidity/} and
\texttt{P0031Entropy/} denote the files of the same names in the directories
\path{papers/P0031/lean/P0031}, \path{papers/P0031/lean-rigidity/P0031Rigidity} and
\path{papers/P0031/lean-entropy/P0031Entropy} of \cite{li2026math}, with names relative to the
namespaces \texttt{P0031}, \texttt{P0031Rigidity} and \texttt{P0031}, respectively. A path such as
\path{Mathlib/Analysis/Convex/Birkhoff.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in the files \path{lake-manifest.json} of the three batches.

Batch \texttt{B0092} contains, in the directory \texttt{batches/B0092/B0034}, copies with the same
mathematical declarations of the files of batch \texttt{B0034} that its proofs import directly or
indirectly, and batch \texttt{B0139} contains, in the directories \texttt{batches/B0139/B0034},
\texttt{batches/B0139/B0061} and \texttt{batches/B0139/B0062}, copies with the same mathematical
declarations of the files of batches \texttt{B0034}, \texttt{B0061} and \texttt{B0062} that its
files import; the batch also contains further libraries, described in its file \path{NOTICE}. Of
these copies and libraries, the declarations of batch \texttt{B0139} and of
\path{papers/P0031/lean-entropy} listed below, other than those of the consequence on
$\mathrm{EL}_4(\Z[V])$ and $\mathrm{EL}_4(\mathbb F_\ell[V])$ at the end of \cref{sec:kernels},
use only the copies of the files in \path{batches/B0139/B0034/Comb} and of the files
\path{Statements/Main.lean} of batches \texttt{B0034}, \texttt{B0061} and \texttt{B0062}. The
declarations of batch \texttt{B0034} that these copies contain are listed at their original files
in batch \texttt{B0034}. The definition of soficity in
\path{batches/B0139/B0062/Statements/Main.lean} agrees line for line with that of
\texttt{B0092/Statements/Main.lean}.

The groups, the fields and the ambient set of the matroid in the statements range over arbitrary
universes, the fields of the rank models of \cref{thm:rankmodels} over a universe independent of
that of the group, and no countability is assumed; the number fields in
\cref{prop:no-uniform-modulus}(b),(c) are taken in \texttt{Type}. The auxiliary entropy quantities
in \texttt{B0139} are in nats. Their printed counterparts are obtained by division by $\log2$,
except for ratios in which the conversion cancels.

\input{leanmap}

\end{document}